\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,margin=1in,top=.96in,bottom=.96in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink]{hyperref}
\hypersetup{pdftitle={Borsuk partitions, diameter chords and images of projective spaces},pdfauthor={Alexander Kolpakov}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Var}{Var}
\newcommand{\C}{\mathbb C}
\newcommand{\tr}{\operatorname{tr}}
\title{\bfseries Borsuk partitions, diameter chords\\and images of projective spaces}
\author{Alexander Kolpakov}
\date{}
\begin{document}
\maketitle
\vspace{-2.0em}
\begin{abstract}
We study partitions of bounded Euclidean sets into pieces of strictly
smaller diameter. The rank-one projectors onto lines in real four-space
need at least eleven pieces in their nine-dimensional affine span.
We prove that every orthogonal projection to a proper subspace of
positive dimension $d$ needs at most $d+1$ pieces, measured at the
new diameter. In dimension eight the answer is always nine.
For the complex projective plane in its projector embedding, every
affine image of positive dimension $d$ admits $d+1$ pieces. In
dimensions six through eight equality holds precisely for orthogonal
projections followed by similarities.

The proofs reduce the partition problem to points with several
diameter neighbors. We also give bounds for arbitrary bounded sets.
Sign patterns give $80$ pieces in dimension nine. Sampling directions
at both ends of diameter chords gives $1{,}585$ in dimension fourteen
and $8{,}688$ in dimension twenty. A choice of pole determined by the
contact directions gives an upper bound of $(1.18468+o(1))^d$ both for
partitions and for illumination of bodies of constant width.
In dimension four we show that at most eight distinct points can
have a diameter pair in every triple, and that eight is attainable.
\end{abstract}

\paragraph{How to read the paper.}
Parts I and II give two ways to get bounds that work for every set.
The first constructs a partition from the signs of coordinates.
The second samples directions and estimates the cost of covering
the diameter pairs they miss. Readers interested in the exact
results for projective spaces can start with the last two sections
of Part III. They need only the elementary contraction inequality
\eqref{eq:contraction} from Part II. Part IV applies those reductions
first to orthogonal projections and then to affine maps. The
four-dimensional radius tests in the appendix are independent of
these arguments.

\clearpage
\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2em}}
\makeatother
\tableofcontents
\endgroup
\clearpage
\section{Results}
For a bounded set $X\subset\R^d$ its diameter is the supremum of
$\|x-y\|$ over $x,y\in X$. Write $b(d)$ for the least number of parts
sufficient for every bounded set of positive diameter in $\R^d$, when
each part is required to have diameter strictly below $\diam X$.
A finite cover gives a partition by assigning each point to the first
set containing it. No regularity is required of the parts.

Write $b(X)$ for the number needed for a particular set.
Taking closures of finitely many pieces shows that $b(X)=b(\overline X)$.
A regular simplex gives $b(d)\ge d+1$. When can we attain this
bound, and what can we say when it fails? Both questions lead to the
same relation on a compact set. Join two points if they realize its
diameter. A compact piece has smaller diameter exactly when it
contains no such pair.

\paragraph{A reduction for arbitrary bounded sets.}
In the closure of the set, retain the points that are at the
diameter from at least two distinct points, then take their closure.
Theorem~\ref{thm:branch} shows that if more than $d+1$ pieces were
needed, this operation preserves the exact number. The original
diameter $D$ is used throughout. For a body $X$ of constant width
$D$, writing $E$ for the retained set and $b_{s,D}$ for the
minimum size of an $s$-fold cover by sets of diameter below $D$,
we obtain the identity
\[
 b_{s,D}(X)=\max\{2s+d-1,b_{s,D}(E)\}.
\]

For a compact semialgebraic set, Corollary~\ref{cor:independent}
gives the $d+1$ bound if the vectors joining each point to its
diameter neighbors are linearly independent. This includes all
such sets with at most two diameter neighbors per point.
The proof estimates the dimension of the set of neighbor tuples
on which several color choices can tie simultaneously.

\paragraph{A class of constant-width bodies in each dimension from four to eight.}
For $d=4,5$ let $V$ be the space of traceless real symmetric matrices
of order three. For $d=6,7,8$ take the traceless complex Hermitian
matrices of order three. The inner product is $\operatorname{tr}(AB)$.
Choose \emph{any} $d$-dimensional linear subspace $W$ of $V$ and write
$\pi_W$ for orthogonal projection. For unit column vectors over the
corresponding field let
\[
 C_W=\{\pi_W(qq^*-I/3):\|q\|=1\},\qquad
 K_W=\bigcap_{p\in C_W}\overline B_W(p,\sqrt2).
\]
Then $K_W$ has constant width $\sqrt2$ and every set $S$ with
\[
 C_W\subseteq S\subseteq K_W
\]
requires exactly $d+1$ parts. Equivalently, once $C_W$ is present,
one may add arbitrary points in $W$ preserving its diameter.
See Corollary~\ref{cor:complex-body}. The unprojected complex
projector set itself was treated by Kang \cite{Kang} and Li \cite{Li}.

\paragraph{Projecting a counterexample.}
For real rank-one projectors of order four, $b(X)\ge11$ in dimension
nine \cite{OpenAI}. Pullagurla \cite{PullProj} proved that any
hyperplane projection admits nine pieces. We prove equality, including
after any partial shortening of one direction
(Theorem~\ref{thm:trace} and Corollary~\ref{cor:partial}). More generally,
Theorems~\ref{thm:proper} and~\ref{thm:many} give the following
upper bounds for orthogonal projections, with the diameter measured
after projection.
\[
\begin{array}{l|rrrrr}
 d&4&5&6&7&8\\ \hline
 \text{Every projection}&5&6&7&8&9\\
 \text{Almost every projection}&2&3&4&8&9
\end{array}
\]
The five-piece bound in dimension four holds for every nonconstant
affine image into $\R^4$ (Theorem~\ref{thm:affine-four}).

For complex rank-one projectors of order three, every affine image of
dimension $d>0$ admits $d+1$ pieces (Theorem~\ref{thm:affine-cp}).
For $6\le d\le8$ we characterize equality in
Corollary~\ref{cor:affine-cp-equality}. For $2\le d\le5$ orthogonal
projections alone exhibit both $d$ and $d+1$, and almost every
projection gives $d$ (Theorem~\ref{thm:all}).
Section~\ref{sec:projector-multiple} also treats multiple covers.
For example, when an affine map has linear part $T$ and the image
diameter is strictly less than $\sqrt2\,\|T\|_{\rm op}$, the number
of pieces for an $s$-fold cover of this image is between $2s$ and
$2s+4$. The upper bound occurs for a map onto the four-sphere.
The general problem of whether $b(d)=d+1$ remains open for
$4\le d\le8$.

\paragraph{Bounds in general.}
For arbitrary bounded sets the starting point is a spherical cover.
The following estimate applies without any finiteness assumption.

\begin{theorem}\label{thm:main}
For every integer $d\ge9$,
\[
 b(d)\le 2^{d-3}+2d-2 .
\]
In particular $b(9)\le80$, $b(10)\le146$ and $b(11)\le276$.
\end{theorem}

Let $N_n$ denote the least number of closed sets covering $S^{n-1}$
such that $x\cdot y\ge0$ for every pair in each set. We shall prove
Theorem~\ref{thm:main} by combining our spherical construction with
the following result of Chen \cite[Lemma 3]{Chen}.
\begin{proposition}[Chen]\label{prop:chen}
For $d\ge4$,
\begin{equation}\label{eq:chen}
 b(d)\le N_{d-2}+2 .
\end{equation}
\end{proposition}
We give a self-contained proof in Section~\ref{sec:reduction}.
In particular, equality of an inner product to zero on the sphere
is compatible with a \emph{strict} diameter decrease in Euclidean space.

The counts $N_7\le88$ and $N_8\le156$ of Tolmachev
\cite[Proposition 6.2]{Tol} give $90$ and $158$ pieces by
\eqref{eq:chen}. Our bounds use $78$ and $144$ spherical regions,
respectively. The choice between a signed axis and a parity class
is related to Tolmachev's half-cube configurations
\cite[Proposition 5.2]{Tol} and the six-coordinate constructions
of NerimoZ \cite[Section 5]{Neri} and Chen \cite[Lemma 7]{Chen}.
A count of 78 regions also occurs in the relaxed angular covering
in \cite[Section 4]{Tan}. Here every region has nonnegative internal
products.

Theorem~\ref{thm:omit} saves one more piece for $d\ge12$, and
Table~\ref{tab:counts} includes the counts from coupling several
blocks of coordinates. Starting at $d=14$ we obtain smaller bounds
by handling both ends of each diameter chord together
(Theorem~\ref{thm:bounds}). For instance,
this reduces the count in dimension twenty from $68{,}706$ to
$8{,}688$. The same estimates give multiple covers and illumination
bounds in Theorem~\ref{thm:apps}. For growing $d$,
Theorem~\ref{thm:rate} gives exponential base $1.18468$.
The proof uses a different pole for each contact set and needs
no numerical search.

Section~\ref{sec:finite} gives a direct route to $d+1$ parts
for finite sets. Instead of choosing one end of each diameter chord,
we pair points whose distance is strictly smaller. The criterion
in Theorem~\ref{thm:finite} permits one exceptional point in each
component of the graph of such pairs, or a bound on a sum over triples.
Section~\ref{sec:four} gives the exact size bound of eight in
dimension four when every triple contains a diameter pair.
These two sections can be read independently of the covering estimates.

For arbitrary sets in dimension four the appendix gives five parts
when the ratio of squared circumradius to squared diameter is at most
$0.3092204$ or at least $0.36626$. The proof uses the geometric
reductions of Xiang \cite{XiangRadii} and two finite certificates.

\clearpage
\part{Spherical covers and sign patterns}
\section{Circular caps and a single parity constraint}
\begin{theorem}\label{thm:axis}
For every $n\ge7$,
\[
 N_n\le 2^{n-1}+2n .
\]
\end{theorem}
\begin{proof}
Use the $2n$ closed caps of angular radius $\pi/4$ about the signed
coordinate axes. Within one cap any two directions make an angle at
most $\pi/2$. For a remaining vector $x$ put $T_x=\sum_j |x_j|$
and let $m_x=\min_j|x_j|$. We claim that for every coordinate $i$
and every $0\le m\le m_x$,
\begin{equation}\label{eq:outside}
 2|x_i|\le T_x-\frac n2 m .
\end{equation}
In fact, let $R=\sum_{j\ne i}(|x_j|-m)$. Outside the caps,
\[
 |x_i|^2\le\sum_{j\ne i}|x_j|^2
 \le(n-1)m^2+2mR+R^2
 \le\big((n/2-1)m+R\big)^2.
\]
The last step uses $(n/2-1)^2\ge n-1$ and $n/2-1\ge1$,
which hold from seven coordinates on. The square root gives
\eqref{eq:outside}.

Read the signs of $x$, assigning either sign to zeros. If their product
is $-1$, reverse one sign at an index of magnitude $m_x$.
Use the resulting sign string as the label. There are $2^{n-1}$
strings of product $+1$, called even strings. A string of product $-1$ is odd.

Suppose $x,y$ have the same label. Write $u_x=m_x$ if a sign was
reversed and $u_x=0$ otherwise, and similarly for $y$. With
$L_x=\max_i|x_i|$, multiplying out the nonnegative residuals
$(|x_i|-u_x)(|y_i|-u_y)$ gives
\begin{align*}
 x\cdot y
 &\ge\sum_i|x_i||y_i|-2u_yL_x-2u_xL_y\\
 &\ge u_y\big(T_x-2L_x-nu_x/2\big)
       +u_x\big(T_y-2L_y-nu_y/2\big)\ge0 .
\end{align*}
The first inequality subtracts the loss from each reversal.
Coincident reversals only make this lower bound weaker.
The last inequality follows from \eqref{eq:outside}. Closing each class
on the sphere preserves the inner product bound by continuity.
\end{proof}

Putting $n=d-2$ in Theorem~\ref{thm:axis} and applying
Proposition~\ref{prop:chen} proves Theorem~\ref{thm:main}.
In dimension nine the count is $14+64+2=80$.

\section{Omitting one signed axis}\label{sec:omit}

One can save a region by distinguishing a single coordinate.
All the even sign classes on the other coordinates will contain the
positive ray of this distinguished axis. Only the negative ray needs
a separate region.

\begin{theorem}\label{thm:omit}
For every integer $n\ge10$,
\[
 N_n\le 2^{n-1}+2n-1.
\]
\end{theorem}

\begin{proof}
Put $k=n-1\ge9$. Write points as $(t,z)\in\R\times\R^k$ with
inner product $2tt'+z\cdot z'$. The map $(t,z)\mapsto(\sqrt2\,t,z)$
is an isometry to ordinary Euclidean space. Call $t$ the height and set
\[
 \beta=\frac{k-1}{2},\qquad
 a=\frac{\beta}{2},\qquad h=\beta-1,\qquad p=\beta-\frac34 .
\]
In particular $1<p<\beta<k-1$.

\paragraph{The cones.}
Write $E=e_1$, $D=e_1+e_2$ in the standard basis of $\R^k$, and put
\[
 \begin{aligned}
 u&=(1,1,\ldots,1),& u_c&=(c,1,\ldots,1),\\
 v&=(-1,1,\ldots,1),& v_c&=(c,-1,1,\ldots,1).
 \end{aligned}
\]
Take all nonnegative linear combinations of the generators specified
for each cone. All permutations and sign choices below act only on $z$.
A sign string is even or odd according as its product is $+1$ or $-1$.

\begin{itemize}
\item For a single cone $A$ use
\[
 (-a,u),\qquad (-1,D),\qquad (-h,u_p).
\]
Allow all permutations and all even sign changes. In particular the two
nonzero entries of $D$ can have arbitrary signs, since a sign change
on a zero entry can restore parity.

\item For each even string $\sigma$ form $P_\sigma$ from
\[
 (1,0),\quad (\tfrac12,E),\quad (0,D),\quad
 (0,u),\quad (0,u_p),\quad (1,v),\quad (1,v_\beta).
\]
Use every permutation of each displayed pattern, followed by
coordinatewise multiplication by the fixed string $\sigma$.

\item For each odd string $\sigma$ form $M_\sigma$ by the same rule from
\[
 (-a,v),\quad (-1,D),\quad (-h,v_p),\quad (0,D),\quad
 (0,v),\quad (0,v_p),\quad (1,u),\quad (1,u_\beta).
\]

\item For each $i\in\{1,\ldots,k\}$ and $\eta\in\{1,-1\}$ form
$Z_{i,\eta}$. The generators supported on at most two positions of $z$ are
\[
 (-1,\eta e_i\pm e_j),\qquad (0,\eta e_i\pm e_j),\qquad
 (\tfrac12,\eta e_i)\qquad (j\ne i).
\]
For the other generators take $z_i=\eta c$ and $|z_j|=1$ for $j\ne i$.
Use $(t,c)=(-h,p)$ or $(0,p)$ with every even sign string of $z$
having the specified sign at $i$. Use $(t,c)=(1,\beta)$ with every
odd string having that sign at $i$.
\end{itemize}
The number of cones is $1+2^{k-1}+2^{k-1}+2k=2^{n-1}+2n-1$.

\paragraph{Products of generators.}
Call a generator dense if all $k$ entries of $z$ are nonzero, and
sparse otherwise. By bilinearity it suffices to check pairs of
generators in each cone. In $P_\sigma$ and $M_\sigma$ the common
multiplication by $\sigma$ cancels in the product.

In $P_\sigma$ two dense generators of height zero have positive
product. With one height zero and one height one the product is at
least $k-1-p$, since there is just one negative term and its magnitude
is at most $p$. With both heights one at most two terms are negative,
each at least $-\beta$, and the height contribution is two. This gives
at least $k-2\beta=1$. Sparse generators pair nonnegatively with one
another. The generator $(1,0)$ pairs nonnegatively with everything.
The generator $(\tfrac12,E)$ and its permutations can meet a negative
entry only at height one, when the height contribution cancels it.
Any two entries of each dense pattern have nonnegative sum, which
takes care of $(0,D)$.

In $M_\sigma$ two dense generators of nonpositive heights give at
least $k-2-2p=1/2$ by the same bound on the number of negative terms.
Two dense generators of height one have positive product. Against one
of height one, the dense patterns $v$ and $v_p$ at nonpositive heights
give respectively at least
\[
 k-1-\beta-2a=0,\qquad k-2+p-\beta-2h=\tfrac14 .
\]
For the second bound the entry $p$ contributes at least $p$, while
the negative entry loses at most $\beta$. Two sparse generators have
nonnegative product. A sparse generator meets two entries of a dense
one whose sum is at least zero at nonpositive height and at least two
at height one, enough to offset the height contribution.

For $A$ and $Z_{i,\eta}$ put $\epsilon=2$ if $k$ is odd and
$\epsilon=0$ otherwise. In $A$ two dense sign strings are even, so
for odd $k$ there must be at least one sign agreement. This adds at
least two to the lower bound obtained by negating every product of
magnitudes. For two patterns $u_p$ the sum of the magnitude products
is at most $p^2+k-1$, by Cauchy--Schwarz. Thus the three dense pairs
in $A$, in the order $u,u$ then $u,u_p$ then $u_p,u_p$, give at least
\[
 2a^2-k+\epsilon,\qquad
 2ah-p-k+1+\epsilon,\qquad
 2h^2-p^2-k+1+\epsilon.
\]
Two sparse generators have product at least $2-2=0$. The products
of a sparse generator with the two dense types are at least $2a-2$
and $2h-p-1$, both nonnegative.

In $Z_{i,\eta}$ the principal entries at $i$ always have the same sign.
Two dense generators of nonpositive heights have product at least
$p^2-(k-1)$, and two of height one give at least $2+\beta^2-(k-1)$.
Both bounds are positive for $\beta\ge4$, since $k-1=2\beta$.
In a mixed pair the two sign strings off $i$ have opposite parity.
When $k$ is odd there are an even number of positions off $i$, so at
least one sign agrees. The mixed product is therefore at least
\[
 p\beta-2h-(k-1)+\epsilon .
\]
Two sparse generators on pairs of positions gain one at $i$ and lose
at most one elsewhere, with nonnegative height contribution. The
sparse generator supported on $i$ alone has positive square and gains
one at $i$ against a pair, offsetting any height loss. Against dense
generators a sparse pair gives at least $p-1$ at nonpositive dense
height and at least $\beta-1-2$ at positive dense height. The sparse
generator supported on $i$ gives at least $p-h=1/4$ against every
dense generator.

For completeness, the four bounds involving $\epsilon$, in their order
of appearance, are
\[
 (1,11/4,23/16,1)\quad\text{at }k=9,\qquad
 (1/8,3,23/16,7/8)\quad\text{at }k=10.
\]
With $\epsilon$ omitted each is a quadratic in $k$ with positive
leading coefficient. Each increases from $9$ to $10$ after subtracting
two from the first tuple, so its successive differences remain positive.
This proves nonnegativity for every $k\ge9$.

\paragraph{Decomposing the magnitudes.}
We prove coverage one line at a time by fixing $z$ and varying $t$.
It suffices to take $z$ with nonzero entries of distinct magnitudes.
Write $\sigma$ for its sign string, $i$ for the position of its
largest magnitude, $f$ for that of its smallest, and $m=|z_f|$.
In the rest of the proof $u_c$ has its exceptional position at $i$.
Whenever a vector of magnitudes is used for the $z$ coordinates, give
it the original signs $\sigma$.

Call a nonnegative vector balanced if each entry is at most the sum
of the others. Such a vector is a nonnegative combination of pairs
$e_j+e_\ell$ with $j\ne\ell$. Indeed, for a nonzero vector scale
the sum to two. All entries then lie in $[0,1]$. If there are fractional
entries there are at least two. Increase one and decrease the other
by equal amounts until one hits a boundary, and do the reverse as
well. The original point is a convex combination of the two resulting
points, each with fewer fractional entries. Induction reduces to the
vectors with two ones. The total weight of the pairs is half the
original sum, and they avoid every zero position.

Write $|z|$ for the vector of magnitudes. We can now write
\[
 |z|=m u_q+R,\qquad q\ge1,
\]
where $R$ is a nonnegative combination of pairs avoiding $f$.
Indeed, if $|z|-mu$ is balanced, take $q=1$. Otherwise its entry
at $i$ exceeds the sum of the others by some $w>0$. Remove $w e_i$
and set $q=1+w/m$. The new remainder is balanced, with its entry
at $i$ equal to the sum of the others. In this case every pair in
$R$ uses $i$, since any pair avoiding $i$ would make that sum strictly
larger. Write $S$ for the sum of the pair weights in $R$.

Let $\sigma'$ be $\sigma$ with the sign at $f$ reversed. Use $P$ and
$M$ with the even and odd labels among $\sigma,\sigma'$, respectively,
and put $Z=Z_{i,\sigma_i}$. In the cone labelled by $\sigma'$ a signed
$u_q$ is represented before multiplication by the label by a pattern
with a single negative entry at $f$. The pairs of $R$ are unchanged
by the label reversal because they avoid $f$.

For fixed $z$, a cone attains height $t$ if it contains $(t,z)$.
Convexity fills any interval between two attained heights. The cone
$A$ contains $(-1,0)$ by averaging opposite choices of the signs on
a pair, so it extends downwards from every attained height. Likewise
$P$ extends upwards by $(1,0)$. Both $A$ and $Z$ contain
$(-1,\sigma_i e_i)$ by averaging over the sign at the other end of a
pair incident with $i$. We will exhibit shared heights that join $A$
to $P$ through $M$ or $Z$ or both.

\paragraph{Even original signs.}
Here $P$ has label $\sigma$ and $M$ has label $\sigma'$.

If $1\le q\le p$, write $q=(1-\lambda)+\lambda p$ with
$0\le\lambda\le1$. The cones $A$ and $M$ both attain
\[
 -m\big((1-\lambda)a+\lambda h\big)-S .
\]
Indeed, interpolate the dense generators of heights $-a,-h$,
multiply by $m$, and use the pairs of $R$ at height $-1$ per unit
weight. In $M$ the dense patterns before multiplication by the label
are $v,v_p$ with negative position $f$. At height zero the same
decomposition works in $M$ and $P$, using their height-zero
generators. These shared heights cover the line.

If $q>p$, put $w=m(q-p)$ and split $|z|=m u_p+w e_i+R$.
Every pair in $R$ uses $i$. Thus $A$ and $Z$ both attain $-mh-w-S$
by the dense term of height $-h$, the signed unit vector at height
$-1$ and the pairs at height $-1$. The cones $Z$ and $P$ both attain
$w/2$ by taking the dense term and the pairs at height zero and the
signed unit vector at height $1/2$. This again covers the line.

\paragraph{Odd original signs.}
Here $M$ has label $\sigma$ and $P$ has label $\sigma'$.

For $1\le q\le k-1$ the vector $u_q$ is balanced, so $|z|$ is also
balanced. Using only pairs, now allowed to meet $f$, the cones $A$
and $M$ both attain $-\sum_j|z_j|/2$.

If $1\le q\le\beta$, interpolate $u$ and $u_\beta$ with their original
signs. The corresponding generators have height one in both $M$ and
$P$, since in $P$ the patterns before multiplication by the label are
$v,v_\beta$ with negative position $f$. Multiplying by $m$ and adding
$R$ at height zero shows that $M$ and $P$ both attain $m$. Together
with the preceding shared height this covers the line.

For all $q\ge\beta$ the cones $Z$ and $P$ both attain
\[
 m+\tfrac12 m(q-\beta).
\]
Use $m u_\beta$ at height one per unit weight, $m(q-\beta)e_i$
at height $1/2$ per unit weight and $R$ at height zero. The dense
term has the required odd signs in $Z$ and all pairs in $R$ use $i$.

If $\beta\le q\le k-1$, write
\[
 u_q=\lambda u_\beta+(1-\lambda)u_{k-1},\qquad
 \lambda=\frac{k-1-q}{k-1-\beta}.
\]
Since $u_{k-1}=\sum_{j\ne i}(e_i+e_j)$, the cones $M$ and $Z$ both
attain $m\lambda$ by using the dense term at height one and all pairs
at height zero. The shared heights of $A,M$, then $M,Z$, then $Z,P$
give coverage.

Finally, if $q\ge k-1$, split $u_q=u_{k-1}+(q-k+1)e_i$.
This expresses $|z|$ entirely in pairs incident with $i$ and a
nonnegative multiple of $e_i$. Their weights sum to $|z_i|$.
Consequently $A$ and $Z$ both attain $-|z_i|$ by taking each at
height $-1$. The shared height of $Z$ and $P$ again completes the line.

The union of the cones thus contains a dense subset of the space.
Taking their closures preserves all product inequalities by continuity,
and the union of these finitely many closed cones covers the space.
Applying the isometry and intersecting with the unit sphere proves
the theorem.
\end{proof}

Putting $n=d-2$ in Theorem~\ref{thm:omit} and applying
Proposition~\ref{prop:chen} gives
\[
 b(d)\le 2^{d-3}+2d-3\qquad(d\ge12).
\]
In particular $b(12)\le533$ and $b(13)\le1{,}047$.

\paragraph{Sharpness within this family.}
The threshold $n=10$ cannot be lowered by varying the shared generators.
Keep the metric, signs and permutations above, with $k=n-1\ge3$.
Allow arbitrary $a,h>0$ and $p,\beta\ge1$. Replace the heights
$-1$ on $D$, $1/2$ on $E$ and $1$ on the dense patterns with
principal magnitude $\beta$ by $-r,c,x$, respectively, with $r,c,x>0$.
Independently replace the patterns $(0,u_p),(0,v_p)$ by
$(t,u_q),(t,v_q)$ with $q\ge1$, making the same changes in $Z_{i,\eta}$.

Suppose all internal products are nonnegative. Opposite tail vectors
$(-r,D),(-r,-D)$ in $A$, the sparse pair against the single coordinate
in $Z_{i,\eta}$, and the single coordinate against the negative entry
of $v_\beta$ in $P_\sigma$ give
$r\ge1$, $2rc\le1$ and $2cx\ge1$. Thus $x\ge1$.
The positive height ray in $P_\sigma$ forces $t\ge0$.
With $\epsilon$ as above, the dense pairs in $A$ force
$2a^2\ge k-\epsilon$ and $2h^2\ge p^2+k-1-\epsilon$.
Here and in $Z_{i,\eta}$ one can oppose all available signs except
one unit entry whenever parity requires agreement.
In $M_\sigma$, matching the negative entry of $v$ to $\beta$ in
$u_\beta$, then exchanging the principal and negative positions
between $v_p$ and $v_q$, gives
\[
 \beta+2ax\le k-1,\qquad p+q+2ht\le k-2 .
\]
In $Z_{i,\eta}$ two patterns at height $t$ and a pair at heights
$-h,x$ give $q^2+2t^2\ge k-3+\epsilon$ and
$p\beta\ge k-1-\epsilon+2hx$. Since $2h\ge\sqrt2\,p\ge\sqrt2$,
we have $q+2ht\ge \sqrt{q^2+2t^2}$. Using $x\ge1$ now gives
\[
 p\le k-2-\sqrt{k-3+\epsilon},\quad
 \beta\le k-1-\sqrt{2(k-\epsilon)},\quad
 p(\beta-\sqrt2)\ge k-1-\epsilon .
\]
For $k=3,4$ the second bound gives $\beta<1$.
For $k=5,6$ we have $p<3$ and $\beta<2$, so the last product is below two.
For $k=7$ it is below $(8/3)(3/2)=4$, and for $k=8$ below
$4(7/4)=7$. Each contradicts the required lower bound.
This excludes only the indicated generator family.

\section{Coupling several groups of coordinates}
A second construction requires equal sign parity in all blocks. Keeping
the parity choice flexible saves labels when some block has a coordinate
near zero. The price is an extra family of labels for points where a
single coordinate dominates two blocks.

\begin{theorem}\label{thm:multi}
Partition the coordinates into $s\ge3$ blocks of sizes at least four.
Write $i=|I|$ and $j=|J|$ for the sizes of two distinct blocks. Then
\begin{equation}\label{eq:many}
 N_n\le 2^{n-s+1}
       +\sum_{I\ne J}2i\,\gamma_i N_{n-i-j},
 \qquad
 \gamma_i=\begin{cases}2&4\le i\le6,\\1&i\ge7.\end{cases}
\end{equation}
The sum uses ordered pairs of blocks. If $s=3$ and $k=n-i-j$, one may
replace $\gamma_i N_k$ separately in each summand by
$\min(\gamma_i N_k,2^k)$.
\end{theorem}

\begin{proof}
It suffices to label points with no zero coordinates. A finite union
of closures covering this dense subset covers the sphere.
In each block $I$ write $m_I,L_I,T_I$ for the minimum, maximum and sum
of the absolute coordinates. The parity is the product of the original coordinate signs.
Choose a common parity that minimizes the sum of $m_I$ over blocks
that must change parity. In each such block flip the sign at one
minimum coordinate and put $f_I=1$. Else put $f_I=0$.

Pick weights $0\le u_I\le m_I$ satisfying
\[
 u_I=m_I\quad(f_I=1),\qquad
 \sum_{f_I=1}u_I=\sum_{f_I=0}u_I.
\]
The minimizing choice ensures sufficient capacity on the right.
Put $A_I=T_I-iu_I/2$. Give a point its corrected sign string as label
when
\begin{equation}\label{eq:test}
 2L_I\le A_I+A_J\qquad\text{for every ordered pair } I\ne J.
\end{equation}
There are at most $2\prod_I 2^{i-1}=2^{n-s+1}$ such labels.

\paragraph{Corrected signs.}
Reflect two points $x,y$ of the same label so that their common label
becomes all positive. In each block,
\[
 x_I\cdot y_I\ge
 u_I^y(A_I^x-2f_I^y L_I^x)+u_I^x(A_I^y-2f_I^x L_I^y).
\]
Indeed, multiply the nonnegative residuals $|x_a|-u_I^x$ and
$|y_a|-u_I^y$ and sum over $a\in I$. The displayed subtractions pay for
both possible sign changes, since a flipped entry has magnitude $u_I$.

By balance, the first terms can be summed by pairing equal weights from
flipped blocks $I$ of $y$ and unflipped blocks $J$ of $y$. For common
total $t>0$ use weights $u_I^yu_J^y/t$. Each pair gives a nonnegative
contribution by $A_I^x-2L_I^x+A_J^x\ge0$. For $t=0$ the terms vanish.
Interchanging $x,y$ proves that the total inner product is nonnegative.

\paragraph{Failed tests.}
Choose an ordered pair $(I,J)$ failing \eqref{eq:test}, and record the
position $a\in I$ and sign of a coordinate attaining $L_I$. There are
$2i$ choices. Reflect that coordinate to be positive. Write $e=e_a$,
$c=i/2-1$, $h=j/2$, and let $v,w$ give the signs on
$I\setminus\{a\}$ and $J$ respectively, padded with zeros.
Put
\[
 E=\sum_{b\in I\setminus\{a\}}(|x_b|-m_I)
   +\sum_{b\in J}(|x_b|-m_J).
\]
Failure gives
\begin{equation}\label{eq:fail}
 L_I>E+(i-1)m_I+jm_J-iu_I/2-ju_J/2
 \ \ge E+cm_I+hm_J.
\end{equation}
Thus on $I\cup J$ the point is a nonnegative combination of
\[
 e,\qquad e\pm e_b\ (b\in(I\cup J)\setminus\{a\}),\qquad
 ce+v,\qquad he+w .
\]
Use the excesses in $E$ on the two-coordinate vectors, $m_I,m_J$
on the last two types and the remaining principal amount on $e$.
The first two types pair nonnegatively with all types. The last two
pair with each other with product $ch$, and two of type $he+w$ give
at least $h^2-j\ge0$. For $i\ge7$ we have $c^2\ge i-1$. For $4\le i\le6$
record one further sign at a fixed position in $I\setminus\{a\}$, giving
$c^2+v\cdot v'\ge c^2+3-i\ge0$ for any pair. Label the remaining
coordinates by an $N_{n-i-j}$ cover after normalizing them. This proves
\eqref{eq:many}.

\paragraph{Three blocks.}
Alternatively record just the $2^k$ possible sign strings on the last block
$K$ in addition to $(I,J)$ and the signed position $a$. Let $z$ give this
sign string on $K$, zero elsewhere. Set
\[
 t=\min(u_I,m_J),\qquad r=u_I-t.
\]
Balance gives $u_I\le u_J+u_K$, hence $r\le m_K$. Replace the last two
terms of the decomposition by
\begin{align*}
 &t\big((c+h)e+v+w\big) + (m_I-u_I)\big((i-1)e+v\big)\\
 &\qquad{}+(m_J-t)(he+w)+r(ce+v+z).
\end{align*}
Their principal cost is $(i-1)m_I-iu_I/2+hm_J$, allowed by
\eqref{eq:fail}. The remaining coordinates on $K$ are nonnegative
multiples of its signed coordinate vectors. These pair nonnegatively
with everything above.

For clarity, two generators of the last type give at least
$c^2-(i-1)+k\ge0$. Its product with the mixed type is at least
$c(c+h)-(i-1)\ge0$ since $c\ge1$, $h\ge2$ and $i-1=2c+1$.
Two mixed types give at least $(c+h)^2-(i-1)-j\ge0$. A generator with
principal coefficient $i-1$ can lose at most $i-1$ off that coordinate.
The remaining checks follow from $h^2\ge j$ and principal coefficients
at least one. Taking closures concludes the proof.
\end{proof}

\section{Fewer labels in the third block}
The following refinement is useful, for example, with three blocks of
size six. Retain the notation of the last part of the proof.

\begin{lemma}\label{lem:save}
For $s=3$, $i\in\{4,6\}$ and $k\ge6$ we may also minimize the
factor replacing $\gamma_iN_k$ against
\[
  2^{k-1}+2k\lambda,\qquad
  \lambda=\begin{cases}2&(i,k)=(4,6),\\1&\text{otherwise}.\end{cases}
\]
\end{lemma}
\begin{proof}
Fix $(I,J)$ and the signed position $a$. Put $\delta=i-1-c^2$, equal to
$2$ or $1$ as $i=4$ or $6$. Omitting $z$ from the last generator in the
preceding proof shows
\[
 x_{I\cup J}\cdot y_{I\cup J}\ge -\delta r_x r_y .
\]
For equal original parities on $K$ this improves to zero. Indeed, when
$r>0$ the original parities on $I$ and $K$ must differ. Otherwise the
balance would give $u_I\le u_J\le m_J$. So when $r_x r_y>0$, $v,v'$
have equal parity on $i-1$ positions, an odd number. Hence
$v\cdot v'\ge3-i$ and $c^2+3-i\ge0$.

Write $m,L,T$ for the minimum, maximum and sum of magnitudes on $K$.
Use its corrected even sign pattern as in Theorem~\ref{thm:axis}
provided
\[
 T-2L\ge\begin{cases}\delta r&\text{original parity even},\\
 km/2&\text{original parity odd}.\end{cases}
\]
For two even points the inner product on $K$ is nonnegative. For two
odd points the block estimate in the corrected-sign argument of
Theorem~\ref{thm:multi} gives the same with $u=m$ and $f=1$ on $K$.
For $x$ even and $y$ odd, reflection to their common label gives
$x_K\cdot y_K\ge m^y(T^x-2L^x)\ge\delta r_xr_y$.

If the test fails, use the signed maximum coordinate on $K$ and, only
when $\lambda=2$, also record the original parity on $K$. Reflect
this axis to be positive and denote its unit vector by $f$. Write $w_0$
for the other $k-1$ signs, extended by zero on the axis. Pay all
off-axis excesses above $m$ with $f\pm e_b$ as before. The principal
amount left exceeds $m d_0$ for odd parity and is at least $mD_0$ for
even parity, where
\[
 d_0=k/2-1,\qquad D_0=k-1-\delta .
\]
Thus besides $f$ and the two-coordinate vectors the only generators are
$d_0f+w_0$ or $D_0f+w_0$, with coefficient $m$. For $k\ge7$ both squared
principal coefficients are at least $k-1$. For $k=6$ the off-axis
product is at least $-3$ at equal parity, and both coefficients are at
least two. Opposite parities sharing a label give
$d_0D_0-(k-1)\ge\delta$, by substitution for $k=6,i=6$ and by
$(k/2-1)(k-3)-(k-1)\ge4$ for $k\ge7$. Hence the product on $K$ covers
the possible deficit $\delta r_xr_y$ in every case.
\end{proof}

\section{Counts from spherical covers}\label{sec:table}
The product of two closed cones with nonnegative internal products
has the same property in the orthogonal direct sum. Form the cones
over the covering sets, including zero in each, take their products,
and intersect with the unit sphere. This proves $N_{a+b}\le N_aN_b$.
For the counts below the coordinate orthants give $N_5\le32$. We
include the two other small constructions needed for the table.

\begin{lemma}[NerimoZ and Chen]\label{lem:six}
$N_6\le44$.
\end{lemma}
\begin{proof}
We give the parity argument from \cite[Section 5]{Neri} and
\cite[Lemma 7]{Chen}. Use $T,L,m$ for the sum, maximum and minimum
of the magnitudes of the six coordinates. As in the proof of
Theorem~\ref{thm:axis}, set $u=0$ for even sign parity, $u=m$
for odd sign parity. Use the corrected even label if $T-2L\ge3u$.
The same residual product estimate proves nonnegativity.

Otherwise record the signed maximum coordinate. Reflect it to the
positive axis $e$. For even parity $L>T-L$, so $e$ and $e\pm e_b$
for the other coordinate unit vectors $e_b$ generate the point by nonnegative
combinations. For odd parity subtract $m(2e+v)$ first, with $v$ the
five off-axis signs, zero on the axis. Indeed,
$L>2m+\sum_{b\ne a}(|x_b|-m)$ for principal index $a$.
The other generators pair nonnegatively with $2e+v$. Two odd
points with the given principal sign have the same parity on five
positions, so they differ on at most four. Thus
$(2e+v)\cdot(2e+v')\ge4-3>0$. Taking closures gives $32+12$ regions.
\end{proof}

\begin{lemma}[Chen]\label{lem:four}
$N_4\le15$.
\end{lemma}
\begin{proof}
We use the triangle directions of \cite[Lemma 5]{Chen} and give a
direct verification of coverage. In each of two perpendicular planes
take three equally spaced positive unit directions and call the three
opposite directions negative. Adjacent positive and negative
directions differ by $60^\circ$. In the lists below each cone consists
of all nonnegative combinations of its generators. We may take the
closure at the end.

\begin{itemize}
\item For a positive direction $u$ in the first plane and a positive
direction $v$ in the second, form $P(u,v)$. Include the pure unit
directions in either plane within $30^\circ$ of its chosen direction.
Also include pairs of unit directions whose respective deviations
from $u,v$ are at most $(30^\circ,60^\circ)$ or $(60^\circ,30^\circ)$.
\item For a negative direction $E$ of the first plane form $A(E)$.
Include pure first-plane unit directions $w$ within $30^\circ$ of $E$,
pairs $(w,D)$ for any negative direction $D$ of the second plane,
and pairs $(E,z)$ where $z$ is within $30^\circ$ of any such $D$.
All direction vectors have unit length in their own planes.
\item Form $B(D)$ by interchanging the planes.
\end{itemize}

In $P$ two generators supported in both planes have product at least
$\cos60^\circ+\cos120^\circ=0$ for the same type, and at least
$2\cos90^\circ=0$ for opposite types. In $A$, two generators
$(w,D)$ have the first of these bounds and two of type $(E,z)$ have
product at least $1-1=0$. For a mixed pair the lower bound is
$\cos30^\circ+\cos150^\circ=0$. Products involving a pure direction
are nonnegative in each list. Bilinearity proves the assertion
for each cone.

Given a vector $(x,y)$, bracket the direction of $x$ between adjacent
$u,E$ and that of $y$ between adjacent $v,D$. Let $M,N$ be the
corresponding unit angular bisectors. At a zero component choose either
sector and use coefficients zero. If both components are within $30^\circ$ of their respective
positive rays, use $P(u,v)$.

Suppose only $x$ is within that angle. Write $x$ as a nonnegative
combination of the two unit bisectors flanking $u$, with total
coefficient $a$, and write $y=cN+dD$ for $c,d\ge0$. Such
decompositions exist because the directions lie in the indicated
planar sectors. Pair $\min(a,d)$ units of first-plane bisectors with
the same amount of $D$, splitting coefficients if needed. Each pair
belongs to both $P(u,v)$ and $B(D)$. For $a\ge d$ all remaining
pure directions are in $P(u,v)$, and for $a\le d$ they are in $B(D)$.
The case in which only $y$ is within that angle follows by symmetry.

Finally let $x=aM+bE$, $y=cN+dD$, all coefficients nonnegative.
Pair $M$ with $D$ and $E$ with $N$ as far as possible. These paired
directions belong to $P(u,v),A(E),B(D)$. The possible leftovers
$M,N$ belong to $P$, $M,E$ to $A$, and $D,N$ to $B$.
If $E,D$ remain, pair them as far as possible, since $(E,D)$ is
in both $A$ and $B$, and use the cone containing the last pure ray.
Thus $9+3+3$ cones suffice.
\end{proof}

Table~\ref{tab:counts} follows by substituting the indicated block
sizes in Theorems~\ref{thm:axis}, \ref{thm:omit} and~\ref{thm:multi} and
Lemma~\ref{lem:save}, then adding two by Proposition~\ref{prop:chen}.

\begin{table}[htbp]
\caption{Upper bounds for the sphere and for Borsuk partitions. A tuple
means equal parity across those blocks.}\label{tab:counts}
\begin{center}
\small
\begin{tabular}{rrrl}
\toprule
$d$ & $N_{d-2}$ at most & $b(d)$ at most & Construction in dimension $d-2$\\
\midrule
9&78&80& One block\\
10&144&146& One block\\
11&274&276& One block\\
12&531&533& Omit one signed axis\\
13&1,045&1,047& Omit one signed axis\\
\midrule
14&1,792&1,794& $4,4,4$\\
15&3,136&3,138& $4,4,5$\\
16&5,568&5,570& $4,5,5$\\
17&10,112&10,114& $5,5,5$\\
18&18,720&18,722& $4,6,6$\\
19&35,794&35,796& $4,6,7$\\
20&68,704&68,706& $6,6,6$\\
21&135,232&135,234& $6,6,7$\\
\midrule
22&244,608&244,610& Product $7+13$\\
\bottomrule
\end{tabular}
\end{center}
\end{table}

For example, at $d=20$ the count on the sphere is
\mbox{$2^{16}+6\cdot12(2^5+12)=68{,}704$}.
The row for $d=22$ uses $N_{20}\le N_7N_{13}\le78\cdot3136$.

\section{From directions to smaller diameters}\label{sec:reduction}
We now prove Proposition~\ref{prop:chen}, following Chen
\cite[Lemmas 1--3]{Chen}. We include the argument for compact sets
because a partition of a dense finite sample need not preserve a
strict diameter bound in the limit.

Take the closure of the given set and rescale to a compact set
$K\subset\R^d$ of diameter one. We write $p\sim q$ when $p,q\in K$
and $\|p-q\|=1$. The set of such pairs is nonempty and compact.
A compact subset of $K$ has diameter less than one precisely when it
contains no such pair. A compact piece of diameter $a<1$ may be
enlarged to its closed $\epsilon$-neighborhood in $K$ for
$0<2\epsilon<1-a$ and still have diameter less than one. The empty
piece can always be dropped.

\subsection{Choosing the center}
A vector $v$ is an outward normal at $p\in K$ if
$v\cdot(X-p)\le0$ for every $X\in C=\conv K$.
For instance, $p\sim Y$ implies
\begin{equation}\label{eq:outward}
 2(p-Y)\cdot(X-p)\le-\|X-p\|^2\qquad(X\in C)
\end{equation}
because the closed unit ball about $Y$ contains $C$.

\begin{lemma}\label{lem:center}
There is a point $O$ with $\max_{X\in K}\|X-O\|<1/\sqrt2$ having the
following property. Whenever $p$ has a unit neighbor and
\begin{equation}\label{eq:balance}
 \max_{Y\sim p}\|Y-O\|=\|p-O\|,
\end{equation}
the vectors $p-Y$ for $Y\sim p$ span a proper subspace of $\R^d$,
and $p-O$ is not an outward normal at $p$.
\end{lemma}

\begin{proof}
First minimize the maximum distance to $K$ over all centers. This
continuous function tends to infinity at infinity. Let the minimum
radius be $R$ at center $c$. The convex hull of any compact set in
$\R^d$ is compact. Indeed, in a convex combination of more than $d+1$
points with positive weights one can add a multiple of a nonzero
affine dependence until one weight vanishes and all stay nonnegative.
The result follows by taking the continuous image of the product of
$d+1$ copies of the set with the compact simplex of weights.

The center belongs to the convex hull of the points at distance $R$.
Otherwise the vector $v$ from $c$ to the nearest point of that hull
satisfies $v\cdot(X-c)\ge\|v\|^2$ at every contact point, by minimizing
along each segment in the hull. Moving $c$ a small positive distance
along $v$ strictly decreases the distance on the region where
$v\cdot(X-c)>\|v\|^2/2$. Its compact complement in $K$ already has a
uniform margin below $R$. This contradicts minimality. Expressing
$c=\sum_i\lambda_i p_i$ using contact points gives
\[
 R^2=\frac12\sum_{i,j}\lambda_i\lambda_j\|p_i-p_j\|^2
 \le\frac12\Big(1-\sum_i\lambda_i^2\Big)<\frac12 .
\]
The possible centers therefore include a nonempty open set.

For a fixed $p$ with a unit neighbor, write $O=p-ta$ with $\|a\|=1$
and $t>0$. The case $O=p$ cannot satisfy \eqref{eq:balance}.
Squaring shows that \eqref{eq:balance} is equivalent to
\begin{equation}\label{eq:radial}
 2t \min_{Y\sim p} a\cdot(p-Y)=1.
\end{equation}
Thus at most one value of $t$ is excluded for each $a$. In the
admissible ball range we have $t<1$.

Here are elementary details of the null-set argument we will use.
The graph of a Borel function into $[0,1]$ on a Borel subset of a
bounded $(d-1)$-dimensional box has $d$-dimensional volume zero.
Split the range into $M$ disjoint intervals of length $1/M$ and take
each inverse image times its interval. The volumes sum to at most
the volume of the box divided by $M$. A Lipschitz map into $\R^d$
takes null subsets of $\R^d$ to null sets, by covering the original
set with cubes of arbitrarily small total volume and enclosing their
images in cubes with side lengths increased by a fixed factor.
The unit sphere has finitely many Lipschitz parametrizations on
bounded boxes, obtained by normalizing the faces of a centered cube.

At a point where the neighbor vectors span $\R^d$, strictly positive
linear combinations of $d$ independent ones fill an open cone. It
contains a rational vector. By \eqref{eq:outward} this vector exposes
$p$ uniquely on $C$, so there are only countably many such points.
For each one, the minimum in \eqref{eq:radial} is continuous in $a$.
The exceptional centers lie in the Lipschitz image, under
$(a,t)\mapsto p-ta$, of the graph given by \eqref{eq:radial} in the
sphere charts. Hence their union is null.

It remains to vary $p$ with $a$ a unit outward normal.
Let $P(s)$ denote the nearest point to $s$ in $C$. Existence follows
by compactness and uniqueness by strict convexity of squared distance.
Minimizing on segments gives $(s-P(s))\cdot(X-P(s))\le0$ for $X\in C$.
Applying this twice to two projections and adding shows that
$\|P(s)-P(s')\|\le\|s-s'\|$. If $a$ is a unit outward normal at $p$,
then $s=p+a$ has $P(s)=p$ and lies on the boundary of the convex body
$C+\overline B(0,1)$, since the points $p+(1+\epsilon)a$ lie outside.

This boundary also has finitely many Lipschitz parametrizations.
Translate an interior point to zero and denote the translated body by
$L$. If $\overline B(0,\rho)\subset L\subset\overline B(0,R_0)$, its
gauge $g(x)=\inf\{t>0:x\in tL\}$ is subadditive by convexity, so
$|g(x)-g(y)|\le\|x-y\|/\rho$. On the unit sphere $g\ge1/R_0$ and
$u\mapsto u/g(u)$ parametrizes the boundary by a Lipschitz map.

In these charts the centers in question are images under the Lipschitz
map $(s,t)\mapsto P(s)-t(s-P(s))$. Restrict $s$ to those with
$p=P(s)\in K$ having a unit neighbor. This is a compact condition by
projection of a compact relation. With $a=s-p$ the minimum $M(s)$
in \eqref{eq:radial} is lower semicontinuous on this domain. Indeed,
from a converging sequence one may pass to a subsequence of minimizing
neighbors converging to a neighbor at the limit. The exceptional
parameters lie on the Borel graph $t=1/\max(1,2M(s))$. They therefore
give another null set. A nonempty open set cannot be covered by these
two null sets.
\end{proof}

\subsection{Avoiding orthogonal pairs}

\begin{lemma}\label{lem:rotate}
Let $k\ge2$ and let $U,V\subset S^{k-1}$ satisfy $u\cdot v\ge0$
for all $u\in U$, $v\in V$. Given finitely many closed subsets of
the sphere with nonnegative inner products within each set, one can
apply a common orthogonal transformation so that no transformed set
contains both members of an orthogonal pair in $U\times V$.
The transformation can be chosen in any prescribed nonempty open
part of the orthogonal group, simultaneously for finitely many
such pairs of families.
\end{lemma}
\begin{proof}
Take closures of $U,V$. Write $W=\{(u,v)\in U\times V:u\cdot v=0\}$,
using the maximum of the two Euclidean distances as its metric.
An $\epsilon$-net is a set whose closed $\epsilon$-balls cover the
space. We first show that $W$ has an $\epsilon$-net of size
$O(\epsilon^{-(k-2)})$ as $\epsilon\downarrow0$.

For $(u,v)\in W$ and $\pi/6\le\theta\le\pi/3$ the vector
$\cos\theta\,u-\sin\theta\,v$ has norm one. The squared distance
between two such vectors is at least
\[
 \|\cos\theta\,u-\cos\theta'\,u'\|^2+
 \|\sin\theta\,v-\sin\theta'\,v'\|^2 ,
\]
by the two mixed sign inequalities. Since
$\|au-bu'\|^2=(a-b)^2+ab\|u-u'\|^2$ and both coefficients here
are at least $1/2$, the displayed sum bounds a positive constant
times $\|u-u'\|^2+\|v-v'\|^2+|\theta-\theta'|^2$.
Take a maximal $\epsilon$-separated subset of $W$ and a grid with
spacing $\epsilon$ in the angle interval. The grid multiplies the
number of vectors by order $1/\epsilon$. Their separation is at
least a constant times $\epsilon$. Disjoint balls of comparable
radius around them lie in a shell of volume $O(\epsilon)$, so their
total number is $O(\epsilon^{1-k})$. This gives the claimed net.
It also applies to orthogonal pairs in any one covering set by taking
that set for both $U$ and $V$.

For completeness we count transformations by nets as well.
Use operator norm on $O(k)$. Its covering number at radius $\epsilon$
is $O(\epsilon^{-k(k-1)/2})$. To see this, approximate the first column
by a sphere net of size $O(\epsilon^{1-k})$ as above. A rotation in
the plane of two nearby unit vectors takes one to the other with
operator distance from the identity equal to their distance.
After correcting the first column, the choices for the rest form
a copy of $O(k-1)$. Induction, starting at the two points of $O(1)$
and using half the allowed error at each step, proves the bound.
Conversely, a nonempty open subset requires at least a constant
times $\epsilon^{-k(k-1)/2}$ balls. After translation it contains
a neighborhood of the identity. The map $A\mapsto(I-A)(I+A)^{-1}$
on a small cube in the $k(k-1)/2$ independent entries of skew-symmetric
matrices takes values in that neighborhood. Direct multiplication
shows orthogonality and the inverse has the same formula. Both maps
are Lipschitz there by bounded derivatives. The lower bound now
follows from ordinary volume in the cube.

For each net pair in a covering set and each net pair in $W$, the
transformations matching the two ordered pairs exactly form a copy
of $O(k-2)$, with $O(0)$ a singleton. A transformation witnessing
a forbidden coincidence is within $O(\epsilon)$ of one of these
copies. Correct the first vector by a small rotation and then the
second in its perpendicular space. Hence the excluded transformations
can be covered by
\[
 O\big(\epsilon^{-2(k-2)-(k-2)(k-3)/2}\big)
 =O\big(\epsilon^{1-k(k-1)/2}\big)
\]
balls of radius $O(\epsilon)$. The same estimate holds for a finite
union. This cannot exhaust an open subset.
\end{proof}

\subsection{A chord and two coordinates}
Translate the center from Lemma~\ref{lem:center} to zero and set
\[
 r=\max_{p\sim q}\min\{\|p\|^2,\|q\|^2\},\qquad
 A=\{X\in K:\|X\|^2\le r\}.
\]
Every unit chord meets $A$. It suffices to cover $A$ by $N_{d-2}+1$
compact pieces of diameter less than one. Enlarge these slightly in
$K$ as described above and take the complement of the union of their
relative interiors. That complement is compact, misses $A$, and so
can be the one remaining piece.

Choose a maximizing chord $p\sim q$, with
$\|p\|^2=r\le\|q\|^2$, preferring unequal norms whenever possible.
Write
\[
 n=q-p,\qquad m=(p+q)/2=\beta e+h n,\qquad
 e\perp n,\quad \|e\|=1,\quad h,\beta\ge0 .
\]
Here $n$ is a unit vector. The component of $m$ perpendicular to $n$
determines $e$ unless it vanishes, when any choice will do. Averaging
the squared norms shows that $\beta^2+h^2+1/4<1/2$, so $2\beta<1$.
Identify $W=\{n,e\}^{\perp}$ isometrically with $\R^{d-2}$.
Use the cones $D_1,\ldots,D_N$ over the members of a closed spherical
cover for $N=N_{d-2}$, adjoining zero to each cone. These cones are
closed, cover $W$ and have nonnegative internal products. We are free
to rotate them all together.

For $X\in A$ use coordinates
\[
 X=m-\xi e+zn+w,\qquad w\in W,\qquad u=\tfrac12-|z|.
\]
Expanding the distances to $p,q$ gives
$\|X-m\|^2\le3/4-|z|$. In particular $0\le u\le1/2$ and $u=0$
occurs only at $p,q$. Expanding $\|X\|^2\le\|p\|^2$ gives a second
bound, so
\begin{equation}\label{eq:radii}
 \|X-m\|^2\le\tfrac14+\min\{u,\,2\beta\xi-2h(z+1/2)\}.
\end{equation}
For $Y\in A$ use $\eta,z',w',v$ in place of $\xi,z,w,u$.
Put $a=\min(u,2\beta\xi)$ and $b=\min(v,2\beta\eta)$.
Since $zz'\ge-|z||z'|$, expansion yields
\begin{equation}\label{eq:master}
 1-\|X-Y\|^2\ge u+v-2uv-a-b+2\xi\eta+2w\cdot w' .
\end{equation}
If $\xi,\eta\ge0$, the function $u+v-2uv$ is nondecreasing in
each variable on $[0,1/2]^2$, so it is at least $a+b-2ab$. Thus
\begin{equation}\label{eq:gap}
 1-\|X-Y\|^2\ge 2(1-4\beta^2)\xi\eta+2w\cdot w' .
\end{equation}

When $h>0$, the part of $A$ with $\xi\le0$ lies in the closed
ball of radius $1/2$ about $m$, by \eqref{eq:radii}. Equality in
the radius requires $z=-1/2$, hence $X=p$. This piece contains no
unit chord. By compactness the same holds with $\xi\le\epsilon$ for
some $\epsilon>0$, since otherwise a sequence of unit chords would
converge along a subsequence to one in $\xi\le0$. On $\xi\ge\epsilon$
use the $N$ closed pieces $w\in D_i$. Equation~\eqref{eq:gap} makes
each diameter strictly below one. This settles the unequal case.

\subsection{Equal endpoint norms}
Now $h=0$ and every maximizing chord has equal endpoint norms.
Every unit neighbor of $p$ is in $A$, since a larger norm would
give an unequal maximizing chord. In particular \eqref{eq:balance}
holds, with $q$ realizing the maximum. Lemma~\ref{lem:center} implies
$\beta>0$, since otherwise $p=(p-q)/2$ would be an outward normal.
Put
\[
 F=\{X\in A:\xi\le0\},\qquad H=\{X\in A:\xi\ge0\},\qquad
 T=\{Y\in A:Y\sim p,\ w'=0\}.
\]
The set $T$ is compact and contains $q$. For any $Y\sim p$ write
$Y-p=\alpha n-\eta e+w'$ with $\alpha=z'+1/2$.
The inequalities $\|Y-q\|^2\le1$ and $\|Y\|^2\le r$ say
$\alpha\ge1/2$ and $2\beta\eta\ge1-\alpha$. Since $\alpha\le1$,
we have $\eta\ge0$. On $T$ we have, more precisely,
\begin{equation}\label{eq:arc}
 \alpha^2+\eta^2=1,\qquad \eta<2\beta\alpha .
\end{equation}
Otherwise $\eta>0$ and
$p=(\beta/\eta)(p-Y)+(1/2-\beta\alpha/\eta)(p-q)$
would be an outward normal. Thus $\alpha>1/\sqrt2$ on $T$ and $T$
lies on a unit circular arc of angle at most $\pi/4$. In particular
$\diam T<1$.

For $X\in F$ let $s=-\xi$ and $\ell=z+1/2$, so
$X-p=se+\ell n+w$. From \eqref{eq:radii},
$\|X-p\|^2\le\ell-2\beta s$. For any $Y\in A$, again writing
$\alpha=z'+1/2$, we have $\|Y-p\|\le1$. Hence for $w\cdot w'\ge0$,
\begin{equation}\label{eq:near}
 1-\|X-Y\|^2\ge(2\alpha-1)\ell+2(\beta-\eta)s .
\end{equation}
For $X\ne p$ we have $\ell>0$ and $0\le2\beta s/\ell\le1$.
Dividing the right side by $\ell$ gives a weighted average of
$2\alpha-1$ and $2\alpha-\eta/\beta$ with weight $2\beta s/\ell$
on the latter. By \eqref{eq:arc} both quantities are positive on
a neighborhood of $T$ in $A$. Consequently a point in $F$ at unit
distance from some member of $T$ must be $p$.

\paragraph{Choice of orientation.}
Reserve one cone, say $D_1$, for $p$. We first arrange that it
contains no nonzero transverse component of a unit neighbor of $p$.
Indeed, by Lemma~\ref{lem:center} some nonzero $a_e e+a_W$
is perpendicular to every $Y-p$ for $Y\sim p$. Its component along
$n$ vanishes since $p\sim q$. Thus $a_W\cdot w'=a_e\eta$.
If $a_W=0$ then $\eta=0$ and $Y=q$. Otherwise the nonzero transverse
neighbor directions lie in a closed hemisphere. Every nonempty closed
direction set in our cover lies in some open hemisphere. To see this,
sum a basis of its span selected from the set. Every member has
positive product with the sum, since it cannot be perpendicular
to the entire span. Compactness gives a positive margin. Rotating
$D_1$ into the opposite open hemisphere works, and all orientations
in a nonempty open neighborhood still work.

Within this neighborhood apply Lemma~\ref{lem:rotate} to two families.
In each application a direction of a nonzero vector means the vector
divided by its norm.

\begin{enumerate}
\item Consider a unit chord of $H$ disjoint from $\{p,q\}$ with both
transverse vectors in one cone. By \eqref{eq:gap} one of $\xi,\eta$
vanishes, say $\xi=0$, and $w\cdot w'=0$. The right side of
\eqref{eq:master} is now $u(1-2v)+(v-b)$. Since $u>0$, equality
forces $v=1/2$ and $b=v$. Both radius estimates used in
\eqref{eq:master} must be tight. Thus $X,Y$ lie respectively in
\[
 P_1=\{X\in H\setminus\{p,q\}:\xi=0,\ \|X-m\|^2=1/4\},
 \qquad
 P_2=\{Y\in H:z'=0,\ \|Y-m\|^2=3/4\}.
\]
On $P_1$ the transverse vector is nonzero since $|z|<1/2$.
Every point in $P_2$ is a unit neighbor of both $p$ and $q$.
A zero transverse vector there would contradict \eqref{eq:arc}
at $\alpha=1/2$. For \emph{all} cross-pairs between $P_1$ and $P_2$,
$\|X-Y\|^2=1-2w\cdot w'\le1$. The two families of transverse
directions therefore satisfy Lemma~\ref{lem:rotate}. We exclude any
orthogonal cross-pair in a common cone.

\item Take all limits in $W$ of unit directions of $X_j-p$, where
$p\ne X_j\in A$ and $X_j\to p$. Pair them with all directions of
nonzero transverse components of unit neighbors $Y$ of $p$.
The bound $\|X_j-Y\|\le1$ gives
$(X_j-p)\cdot(Y-p)\ge\|X_j-p\|^2/2$. Divide by $\|X_j-p\|$ and
pass to the limit to get nonnegative cross-products. Again exclude
orthogonal pairs in a common cone.
\end{enumerate}
Fix this orientation. Say two points share a cone if their transverse
components belong to a common $D_i$.

\paragraph{Separating the last piece.}
We claim that some closed relative neighborhood $Q$ of $T$ in $A$
has diameter less than one, omits $p$, and satisfies the following
condition. If $X\in F\setminus\{p\}$ has a unit neighbor in $Q$, it
has no unit neighbor in $A$ sharing a cone with it.

To prove the claim, take the neighborhoods of radius $1/j$ about $T$.
The first two requirements hold eventually. If the last fails for
arbitrarily large $j$, take $X_j\in F\setminus\{p\}$ with unit
neighbors $Y_j,Z_j\in A$, where $\dist(Y_j,T)\to0$ and $X_j,Z_j$
share a cone. Pass to convergent subsequences with that cone fixed.
Write $Y_j\to Y\in T$ and $Z_j\to Z$. By \eqref{eq:near} the limit
of $X_j$ is $p$. Put $\Delta_j=X_j-p$ and pass to another subsequence
with $\Delta_j/\|\Delta_j\|\to v_0$.

For $W_j=Y_j$ or $Z_j$, put $W_*=\lim W_j$. The unit distances
$\|X_j-W_j\|=\|p-W_*\|=1$ and the two other distances at most one
give
\[
 2\Delta_j\cdot(W_j-p)\le\|\Delta_j\|^2
 \le 2\Delta_j\cdot(W_*-p).
\]
Hence $v_0$ is perpendicular to both $Y-p$ and $Z-p$. Let $L,S$
be its components along $n,e$ respectively. The inequality for
$\|X_j-p\|^2$ preceding \eqref{eq:near} gives $L\ge2\beta S\ge0$,
and $Y\in T$ gives $\alpha L=\eta S$. By \eqref{eq:arc} we have
$S=L=0$. Thus $v_0\in W$. If $Z\in T$, then eventually
\eqref{eq:near} rules out the chord $X_j\sim Z_j$ in a common cone.
Otherwise $Z\sim p$ has nonzero transverse component perpendicular
to $v_0$. Both vectors are in the same closed cone by passage to
the limit, contradicting the second orientation condition. The claim
follows.

Now put
\[
 B=\{X\in F:\text{some }Y\in Q\text{ satisfies }X\sim Y\},\qquad
 M=(H\setminus\operatorname{int}_A Q)\cup B .
\]
These sets are compact, by compactness of the neighbor relation.
We have $p\in B$ since $q\in Q$, and $M$ misses $T$ since $\diam Q<1$.
In particular $q\notin M$. The claim and the first orientation condition
exclude unit chords of $M$ sharing a cone unless one endpoint is $p$.
Write $M_i=\{X\in M:w\in D_i\}$. The reserved $M_1$ contains $p$ and
none of its unit neighbors, so $\diam M_1<1$. Choose $\epsilon>0$
with $\diam M_1+2\epsilon<1$. Add $M\cap\overline B(p,\epsilon)$ to
$M_1$ and remove the open ball $B(p,\epsilon)$ from the other $M_i$.
These $N$ compact sets cover $M$, each with diameter below one.

Thicken them slightly in $A$ and denote the union of the relative
interiors by $U$. We have $M\subset U$. The last compact piece is
$Q\cup(F\setminus U)$. It covers $A\setminus U$ since
$H\setminus U\subset Q$. A unit chord crossing from $Q$ to
$F\setminus U$ would meet $B\subset U$ at its latter endpoint.
A unit chord within $F\setminus U$ would have both endpoints on the
boundary of the ball of radius $1/2$ about $m$, by \eqref{eq:radii}.
As $\beta>0$ this forces $\xi=0$ at both, so both lie in
$H\setminus U\subset Q$, again impossible. Thus the last piece also
has diameter below one. Adding the compact remainder in $K$ and
restricting to the original set proves Proposition~\ref{prop:chen}.
\hfill$\square$

\clearpage
\part{Bounds from diameter chords}
\section{Sampling directions at both ends of a chord}\label{sec:chords}
The reduction in Section~\ref{sec:reduction} uses a single distinguished
chord to lower the dimension. We now keep all the chords in the original
dimension. The gain comes from a choice available separately at each
chord. Either endpoint can be used to exclude that chord from the final
piece.

\begin{theorem}\label{thm:bounds}
The last column of Table~\ref{tab:bounds} gives upper bounds on $b(d)$.
In particular,
\[
 b(14)\le1585,\quad b(15)\le2142,\quad
 b(20)\le8688,\quad b(24)\le24490.
\]
\end{theorem}

For comparison, the explicit counts in Pullagurla's Theorem~1
\cite{Pull} for the same four dimensions are $4067$, $5671$, $26146$
and $80285$. His Section~7 reports separate computations giving
$4063$, $5666$, $26117$ and $80257$.
The block construction in Table~\ref{tab:counts} gives $1794$ and $3138$ in
dimensions fourteen and fifteen. The present argument addresses
explicit finite-dimensional bounds. We make no claim about the optimal
exponential rate.

We use the positive polars of contact directions, as in Schramm's
illumination method \cite{Schramm} and its direct application to
Borsuk partitions in \cite{Prymak}. The idea of keeping the last part
free of diameter pairs occurs in Chen's reduction \cite{Chen}.
We work with the entire space of diameter chords and use a random
direction to select either of two patches of endpoints. The two events
are disjoint. Moreover the two patches cannot both be wide in a given
direction. We strengthen the resulting mean-width bound by estimating
the variation of the support function.
\begin{table}[htbp]
\centering
\caption{Bounds for arbitrary bounded sets. The angular radius is $\arcsin r$. We use $N$ sampled directions, at most $L$ further pieces
for the remaining chords and one last piece.}\label{tab:bounds}
\small
\begin{tabular}{rrrrr}
\toprule
$d$&$10^8 r$&$N$&$L$& $b(d)$ at most\\
\midrule
14&1950000&1,549&35&1,585\\
15&1719261&2,099&42&2,142\\
16&1584287&2,819&51&2,871\\
17&1466466&3,756&62&3,819\\
18&1362890&4,973&76&5,050\\
19&1271261&6,547&91&6,639\\
\midrule
20&1189736&8,576&111&8,688\\
21&1116821&11,184&134&11,319\\
22&1051298&14,525&163&14,689\\
23&992158&18,798&198&18,997\\
24&938564&24,249&240&24,490\\
\midrule
25&889814&31,187&293&31,481\\
26&845317&40,004&355&40,360\\
27&804569&51,188&431&51,620\\
28&767142&65,351&523&65,875\\
29&732668&83,261&635&83,897\\
30&700829&105,875&771&106,647\\
31&671350&134,393&937&135,331\\
\midrule
40&458537&1,066,531&5,268&1,071,800\\
50&352008&8,783,540&32,798&8,816,339\\
62&273114&100,713,989&288,506&101,002,496\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Covering diameter chords}
As in Section~\ref{sec:reduction}, take the closure and rescale to a
compact set $X\subset\R^d$ of diameter one. Write $x\sim y$ for
$\|x-y\|=1$ in $X$. Suppose a finite family of compact pieces of
diameter below one meets every such pair. Enlarge the pieces slightly
as before. The complement of the union of their relative interiors
is compact and contains no unit pair. Thus just one more piece suffices.

Write $T=\{x-y:x\sim y\}\subset S^{d-1}$. This is compact and antipodal.
For $u=x-y$ and $v=x'-y'$ in $T$,
\[
 2(x-x')\cdot(y-y')=\|x-y'\|^2+\|x'-y\|^2-2\le0.
\]
Consequently
\begin{equation}\label{eq:contraction}
 \|x-x'\|^2+\|y-y'\|^2\le\|u-v\|^2,\qquad
 \|(x+y)-(x'+y')\|\le\|u-v\|.
\end{equation}
In particular the endpoints $x(u),y(u)$ are well-defined and continuous.
Changing $u$ to $-u$ interchanges them.

\subsection{Selection and repair}
For $0<r<1/4$ put $\theta=\arcsin r$. For a center $e\in S^{d-1}$
take the closed patch $T_e=\{u\in T:u\cdot e\ge\cos\theta\}$ and
write $E_e=x(T_e)$, $F_e=y(T_e)$. A direction $w$ selects $x\in X$
if $w\cdot(x-z)>0$ for every $z\sim x$. A piece all of whose
points are selected by $w$ contains no unit pair. Call $e$ good if
one of the sampled directions selects all of $E_e$ or all of $F_e$.
Empty patches are good.

Let $I_s(a,b)$ denote the integral of $x^{a-1}(1-x)^{b-1}$ over
$[0,s]$ divided by the integral over $[0,1]$, denoted by $B(a,b)$.
The normalized area of two opposite caps of angular radius $\theta$ is
\[
 C=I_{r^2}(m/2,1/2),\qquad m=d-1,
\]
by polar coordinates and the substitution $x=\sin^2\theta$ in the
area integral with density proportional to $\sin^{d-2}\theta$.

\begin{proposition}\label{prop:selection}
Suppose for every compact $X$ of diameter one each nonempty patch
is good for a single uniform random
direction with probability at least $P$. For $N$ independent trials put
\[
 B_0=\left\lfloor (1-P)^N/C\right\rfloor,\quad
 a=(1-4r)^2,\quad \delta=\frac{(1-a)^2}{4a}.
\]
When $d\delta<1$, set $D=\lfloor(d+1)/(2(1-d\delta))\rfloor$. Then
\[
 b(d)\le N+1+\min\{B_0,\lfloor(B_0+D)/2\rfloor\}.
\]
Without the condition on $\delta$ the bound $N+1+B_0$ holds.
\end{proposition}
\begin{proof}
The set of bad centers is closed, also jointly in the sampled directions.
Failure to select an endpoint patch is witnessed by a chord in the patch
and a unit neighbor with nonpositive scalar product. These are closed
conditions on compact sets. The expected normalized area of bad centers
is at most $(1-P)^N$ by integration. Fix a sample with at most that area.

Let $Y$ be the set of chord directions outside the union of the open
$\theta$-caps about good centers. It is compact and antipodal. Take
a maximal list from $Y$ with mutual angles greater than $2\theta$
even after reversing either direction. This list is finite by compactness.
The opposite open cap pairs of radius $\theta$ about the listed directions
are disjoint and consist of bad centers, so the list has length at most
$B_0$. Its closed opposite cap pairs of radius $2\theta$ cover $Y$.

Pair off listed chords while an endpoint of one is within distance
strictly less than $1-4r$ of an endpoint of the other. If any chords
remain, write $l$ for twice their number. Their $l$ endpoints are
distinct, with all squared distances between distinct points in $[a,1]$.
Let $B$ be their squared distance matrix, $\mu$ its off-diagonal mean,
$J$ the all-ones matrix, $Q=I-J/l$ and $R=B-\mu(J-I)$.
The matrix $-QBQ=\mu Q-QRQ$ is twice the Gram matrix of the centered
points, by expanding the squared distances. It has rank at most $d$
and trace $\mu(l-1)$ since $\operatorname{tr}(QR)=0$.
The off-diagonal variance is at most $(1-\mu)(\mu-a)$ by averaging
$(1-x)(x-a)\ge0$. Thus
\[
 \|QBQ\|_F^2\le\mu^2(l-1)+\|R\|_F^2
 \le \mu^2(l-1)+l(l-1)(1-\mu)(\mu-a).
\]
Cauchy--Schwarz on the nonzero eigenvalues gives
\[
 l-1\le d\left(1+l\frac{(1-\mu)(\mu-a)}{\mu^2}\right)
 \le d(1+l\delta),
\]
where the last step follows by maximizing the quadratic in $1/\mu$.
Hence at most $D$ chords remain unpaired.

Orient each pair so that the two close endpoints are on the first side.
Take this side for both caps. Inside each oriented cap of radius
$2\theta$ the corresponding endpoints are within $2r$ of that side's
center endpoint. Their union therefore has diameter less than one.
This one piece meets all chords of both opposite cap pairs, since
reversing a chord preserves its endpoints as an unordered pair.
A single listed direction costs one piece by the same radius bound.

Enlarge the angular radius $2\theta$ slightly for the finite list.
All strict estimates persist by continuity of the radius bound.
Use closed caps at this larger radius for the pieces. What remains
of $T$ outside the corresponding open caps is compact and disjoint
from $Y$. It has a finite subcover by open caps at good centers.
At each such center choose a successful sample and the selected side
of the closed patch. For each sample the union of its finitely many
chosen sides is compact and contains no unit pair. These pieces and
the preceding ones meet all chords. Adding the last piece as above
proves the assertion.
\end{proof}

\section{Geometry of the endpoint patches}\label{sec:patch}
Fix a nonempty patch. Write $E,F$ for the two endpoint sets and define
\[
 A=\{x-z:x\in E,\ z\sim x\},\qquad
 B=\{z-y:y\in F,\ z\sim y\}.
\]
Both are compact and contain every chord direction in the patch.
For a set $A$ of unit vectors let $A^+$ be the set of unit $w$ with
$w\cdot a>0$ for all $a\in A$. The two success events
$w\in A^+$ and $w\in -B^+$ are disjoint by any common chord.
We shall bound the sum of their measures.

Each direction in the patch is within $r$ of $e\cos\theta$.
Thus both endpoint sets have diameter at most $2r$.
Further, any probability distribution on one endpoint set has variance
at most $r^2$. For finitely supported distributions lift each point to a
chord and use \eqref{eq:contraction} in the identity
$\Var(Z)=\E\|Z-\E Z\|^2=\tfrac12\E\|Z-Z'\|^2$
for independent copies. The chord variance is at most $r^2$.
Approximation by finite distributions gives the assertion in general.

For the rest of the chord argument require $1+2r<\sqrt2$ and take
\begin{equation}\label{eq:q}
 c=1-(1+2r)^2/2>0,\qquad
 0<q\le\sqrt{1-\big(r+\sqrt{(d-1)/(2d)}\big)^2}.
\end{equation}
Within either contact set the diameter is at most $1+2r$, so all
internal products are at least $c$. In particular the convex hull
misses zero. Its nearest point to zero, for $A$ say, is $a_0 p$ with
$p$ a unit vector and $a_0>0$. Then $a\cdot p\ge a_0$ for all $a\in A$,
by minimization on segments. We have $a_0\ge q$. Indeed the nearest
point is a convex combination of at most $d$ contacts in the supporting
hyperplane. To see this, eliminate an affine dependence among any larger
number of points by varying the coefficients until one vanishes.
The same argument in the ambient space gives compactness of the convex
hull since $d+1$ points suffice. For the distribution on the chosen
contacts $x-z$, the variance of $x$ is at most $r^2$ and that of $z$
is at most $(1-1/d)/2$ by the independent-copy identity, as the diagonal
has mass at least $1/d$. The triangle inequality for the centered
vectors in $L^2$ gives $1-a_0^2\le(r+\sqrt{(d-1)/(2d)})^2$ as claimed.
Use the same argument for $B$ and write $p'$ for its pole.

\subsection{A joint width bound}
For a compact set $K$ put $h_K(s)=\max_{x\in K}s\cdot x$ and
$w_K(s)=h_K(s)+h_K(-s)$. By the second inequality of
\eqref{eq:contraction}, for $u,v$ in the patch and $z_0=e\cos\theta$,
\[
 2\|x(u)-y(v)-z_0\|
 \le \|u+v-2z_0\|+\|u-v\|\le2\sqrt2\,r
\]
by the parallelogram identity. Thus $w_E+w_F=w_{E-F}\le2\sqrt2\,r$
on the unit sphere.

Write $\E_p$ for the uniform average over the unit sphere of $p^\perp$
and $\E_*$ for that on the full sphere. For every compact $K$,
\[
 \E_p w_K\le\rho_d\E_*w_K,\quad
 \rho_d=\frac{\Gamma((d+1)/2)\Gamma((d-1)/2)}{\Gamma(d/2)^2}.
\]
Indeed split a standard Gaussian into its tangent and normal components.
Adding the independent centered normal component increases expected
width by convexity. Use homogeneity and independence of Gaussian length
and direction. The ratio of mean lengths in dimensions $d$ and $d-1$
is $\rho_d$, since radial integration of the density proportional to
$s^{j-1}\exp(-s^2/2)$ gives mean
$\sqrt2\,\Gamma((j+1)/2)/\Gamma(j/2)$ in dimension $j$.
Here $\Gamma(x)=\int_0^\infty z^{x-1}e^{-z}\,dz$.
As $A\subset E-X$ and $B\subset X-F$, using $w_X\le1$ gives
\begin{equation}\label{eq:width}
 \frac{\E_p h_A+\E_{p'} h_B}{2}
 \le\tfrac12+\rho_d r/\sqrt2\le H\le M=\tfrac12+r,
\end{equation}
where $H$ is chosen within this range. Each contact set separately
has half-width at most $M$.

\section{Averaging support points over rotations}\label{sec:spectral}

We use probability surface measure on the unit sphere
\(S^{m-1}\subset\R^m\). For a scalar or vector field \(f\) on the
sphere write \(\Var(f)=\E\|f(U)-\E f(U)\|^2\), where \(U\) is uniform.

\begin{lemma}\label{lem:spectral}
Suppose \(m\ge13\), \(t>0\), and
\[
  \frac13\le t^2\le\frac25,\qquad 4t^4+(3m-6)t^2\le m .
\]
Given \(U\), take \(V\) uniformly on the subsphere
\(\{w\in S^{m-1}:U\cdot w=-t\}\).
For a nonempty compact set \(K\subset\R^m\), put
\(h(u)=\max_{z\in K}u\cdot z\) and let \(v(u)\in K\) attain the maximum.
The maximizer is unique almost everywhere and
\begin{equation}\label{eq:spectral-support}
  \E[v(U)\cdot v(V)]\le -t(\E h(U))^2+m\Var(h).
\end{equation}
For every square-integrable field \(x\) on the sphere with values
in any Euclidean space,
\begin{equation}\label{eq:spectral-field}
  \E\|x(U)-x(V)\|^2\le 2(1+t)\Var(x).
\end{equation}
\end{lemma}

\begin{proof}
Both marginals are uniform by rotation invariance. Thus the operator
\(Tf(u)=\E[f(V)\mid U=u]\) is a contraction in \(L^2\) by conditional
Jensen's inequality. We compute its action on polynomials, then account for the
extra structure of the field \(v\).

\smallskip
\noindent\emph{Orthogonal decomposition.}
A spherical harmonic of degree \(j\) is the restriction of a homogeneous
polynomial \(H\) of degree \(j\) satisfying \(\Delta H=0\).
For coordinates \(z_1,\ldots,z_m\) put
\(D_{i\ell}=z_i\partial_\ell-z_\ell\partial_i\).
These operators differentiate along rotations of the sphere. Each
preserves every harmonic degree, since rotations do, and is skew-adjoint
on smooth functions by rotation invariance of the measure.
Expanding the squares gives
\[
  \Delta_S=\sum_{i<\ell}D_{i\ell}^2
    =\|z\|^2\Delta-(z\cdot\nabla)^2-(m-2)z\cdot\nabla .
\]
Thus \(\Delta_S H=-j(j+m-2)H\) for the polynomials above.
The eigenvalues are distinct, so symmetry of \(\Delta_S\) gives
orthogonality of different degrees.

To see completeness, use an auxiliary inner product in which
the monomials \(z^\alpha\) are orthogonal with squared norms \(\alpha!\).
On monomials one checks that multiplication by \(\|z\|^2\) is adjoint
to \(\Delta\). Thus every homogeneous polynomial of degree \(j\)
is the sum of a harmonic one and \(\|z\|^2\) times a polynomial of
degree \(j-2\). Iteration shows that the harmonic restrictions span
all polynomial restrictions. To approximate a continuous function
uniformly, average it in \(w\) against the normalized polynomial
kernel \((1+u\cdot w)^N\). The normalizing constant is independent
of \(u\). For \(0<\epsilon<1\), the mass on \(u\cdot w\le1-\epsilon\)
tends uniformly to zero by retaining the cap \(u\cdot w>1-\epsilon/2\)
in the denominator. Uniform continuity gives the approximation.
Since continuous functions are dense in \(L^2\) of surface measure,
the orthogonal decomposition is complete.

\smallskip
\noindent\emph{Eigenvalues of the averaging operator.}
Put \(a=t^2\). Given \(U=u\), write
\(V=-tu+\sqrt{1-a}\,W\), where \(W\) is uniform on the unit sphere
of \(u^\perp\). Let \(Y\) denote one coordinate of a uniform point
of \(S^{m-2}\subset\R^{m-1}\). We claim that on degree \(j\),
\(T\) acts by the real scalar
\begin{equation}\label{eq:spectral-eigenvalue}
  \eta_j=\E(-t+\mathrm{i}\sqrt{1-a}\,Y)^j,\qquad \mathrm{i}^2=-1.
\end{equation}
Indeed, write \(H(z)=A(z,\ldots,z)\) with \(A\) a symmetric
\(j\)-linear form. Harmonicity means that tracing any two slots
of \(A\) gives zero, by differentiating twice. All odd moments of
\(W\) vanish. Its moment tensor of order \(2b\) equals \(\E Y^{2b}\)
times the average over pairings of the \(2b\) slots, with
\(I-uu^{\mathsf T}\) placed in each pair. To verify this identity,
evaluate both sides on \(2b\) copies of a vector \(z\). Both give
\((\E Y^{2b})(\|z\|^2-(u\cdot z)^2)^b\), and a symmetric tensor
is determined by such values by comparison of coefficients.
In the expansion of \(\E[H(V)\mid U=u]\), each identity matrix in
a paired term gives a zero trace. Each surviving pair supplies two
copies of \(u\) and a minus sign. The binomial expansion now gives
\eqref{eq:spectral-eigenvalue} times \(H(u)\).

Set \(Z=a+(1-a)Y^2\). Since \(0\le Z\le1\) and \(\E Y^2=1/(m-1)\),
\[
  |\eta_j|\le \E Z^{j/2}\le \E Z
  \le \frac25+\frac{3}{5(m-1)}<t \qquad(j\ge2).
\]
Also \(\eta_0=1\) and \(\eta_1=-t\). Applying the orthogonal
decomposition componentwise to \(x-\E x(U)\), we obtain
\(\E[x(U)\cdot x(V)]\ge\|\E x(U)\|^2-t\Var(x)\).
The contraction property justifies passage to the \(L^2\) limit.
Expanding the squared distance gives \eqref{eq:spectral-field}.

\smallskip
\noindent\emph{Differentiating the support function.}
Let \(L=\max_{z\in K}\|z\|\). The function \(h\) is \(L\)-Lipschitz.
Along a coordinate rotation orbit \(u(\theta)\), the function
\(h(u(\theta))+L\theta^2/2\) is convex. Indeed, each function
\(u(\theta)\cdot z+L\theta^2/2\) in this maximum has nonnegative
second derivative. A convex function of one variable is differentiable
except at countably many points, since its one-sided derivatives are
monotone. Fubini and rotation invariance thus give simultaneous
existence of all \(D_{i\ell}h\) almost everywhere on the sphere.
These derivatives are bounded by \(L\). Bounded difference quotients
and invariance give
\(\int (D_{i\ell}h)g=-\int h D_{i\ell}g\) for every smooth \(g\).

At such a point \(u\), every maximizing \(z\) satisfies
\(D_{i\ell}h=u_i z_\ell-u_\ell z_i\), since the difference between
\(h\) and the linear function with coefficient \(z\) has a minimum
there. Together with \(u\cdot z=h(u)\), these equations determine
\(z\) uniquely. In fact
\[
  v(u)=u h(u)+\nabla_S h(u),\qquad
  (\nabla_S h)_\ell=\sum_i u_i D_{i\ell}h .
\]
This also gives a measurable representative. For smooth functions
the same formula for \(\nabla_S\) is the tangential gradient.

Write \(h=\sum_{k\ge0} h_k\) for the harmonic decomposition, and let
\(\Pi_N\) be orthogonal projection onto degrees through \(N\).
Testing against harmonics in these degrees, skew-adjointness and
degree preservation show that
\(D_{i\ell}\Pi_N h=\Pi_N D_{i\ell}h\).
In particular the derivatives converge in \(L^2\) as do the functions.
It follows that
\[
 v=\sum_{k\ge0}v_k\quad\text{in vector-valued }L^2,\qquad
 v_k=u h_k+\nabla_S h_k .
\]
The fields \(v_k\) are mutually orthogonal. Their radial and tangential
parts are pointwise perpendicular, and for smooth \(f,g\) expansion gives
\(\nabla_S f\cdot\nabla_S g=\sum_{i<\ell}D_{i\ell}f\,D_{i\ell}g\).
Integration by parts with \(\Delta_S\) thus yields
\[
  \|v_k\|_2^2=C_k\|h_k\|_2^2,\qquad C_k=1+k(k+m-2).
\]

\smallskip
\noindent\emph{Degrees of the vector field.}
For \(k\ge1\), write \(h_k=H_k|_{S^{m-1}}\) with \(H_k\) harmonic
and homogeneous of degree \(k\). Euler's identity gives
\(v_k(u)=\nabla H_k(u)-(k-1)u h_k(u)\).
The derivatives of \(H_k\) are harmonic of degree \(k-1\), and
direct application of \(\Delta\) shows that
\[
  z_i H_k(z)-\frac{\|z\|^2}{2k+m-2}\partial_iH_k(z)
\]
is harmonic of degree \(k+1\). Thus \(v_k\) has only degrees
\(k-1,k+1\), with degree \(k-1\) component
\((k+m-1)\nabla H_k/(2k+m-2)\). Also \(v_0=u h_0\) is purely linear.
Two distinct fields \(v_k,v_\ell\) share at most one degree, so
orthogonality of the fields forces orthogonality of their components
in that degree. Hence \(\langle v_k,Tv_\ell\rangle_{L^2}=0\) for
\(k\ne\ell\).

The radial and tangential parts of \(\nabla H_k\) give
\(\|\nabla H_k\|_2^2=(k^2+k(k+m-2))\|h_k\|_2^2\).
Using the degree \(k-1\) component above and subtracting its squared
norm from the total for degree \(k+1\), we get
\begin{align*}
 \E[v(U)\cdot v(V)]&=-t(\E h(U))^2+\sum_{k\ge1}R_k\|h_k\|_2^2,\\
 R_k&=\frac{k(k+m-1)^2\eta_{k-1}+(k-1)^2(k+m-2)\eta_{k+1}}
              {2k+m-2}.
\end{align*}
In particular \(R_k\le C_k\max(\eta_{k-1},\eta_{k+1})\).

\smallskip
\noindent\emph{Bounding the coefficients.}
We prove \(R_k\le m\) for all \(k\ge1\). We will use
\begin{equation}\label{eq:spectral-coordinate}
 (m-2)\E[Y\phi(Y)]=\E[(1-Y^2)\phi'(Y)] .
\end{equation}
This follows by applying \(-\Delta_S\) to a coordinate on
\(S^{m-2}\) and integrating by parts against \(\phi\) of that
coordinate. Its tangential gradient has squared norm \(1-Y^2\).
Taking \(\phi(Y)=Y^3,Y^5\) gives
\[
 \E Y^4=\frac{3}{(m-1)(m+1)},\qquad
 \E Y^6=\frac{15}{(m-1)(m+1)(m+3)}.
\]
First \(R_1=m\), and \(R_2\le0\) since both \(\eta_1\) and
\(\eta_3=t(3-(m+2)a)/(m-1)\) are negative. Substituting
\[
  \eta_2=\frac{ma-1}{m-1},\qquad
  \eta_4=a^2-\frac{6a(1-a)}{m-1}
          +\frac{3(1-a)^2}{(m-1)(m+1)}
\]
from \eqref{eq:spectral-eigenvalue} yields
\[
 R_3-m=\frac{m+2}{m-1}\big(4a^2+(3m-6)a-m\big)\le0 .
\]
For the next degrees, \(\eta_4\le a^2\le4/25\) and
\[
 \eta_5=t\left(-a^2+\frac{10a(1-a)}{m-1}
               -\frac{15(1-a)^2}{(m-1)(m+1)}\right)
           \le\frac{10}{48}-\frac19<\frac1{10}.
\]
Also \(\E Z^3\le2171/22400<1/10\), by taking \(a=2/5\) to maximize
\(Z\) pointwise and \(m=13\) to maximize each moment of \(Y^2\).
Hence \(|\eta_j|\le1/10\) for \(j\ge6\). We obtain
\[
 R_4\le C_4/10,\qquad R_5\le4C_5/25,\qquad
 R_6\le C_6/10,\qquad R_7\le C_7/10.
\]
All four upper bounds are at most \(m\) for \(m\ge13\).

Finally \(R_k\le C_k\E Z^{(k-1)/2}\), and the latter expression
is nonincreasing for \(k\ge7\). To prove this, set \(s=(k-1)/2\)
and use \eqref{eq:spectral-coordinate} with \(\phi(Y)=Y Z^s\).
Since \((1-a)Y^2 Z^{s-1}\le Z^s\), we get
\[
 (m-1+2s)\E[Y^2Z^s]\le(1+2s)\E Z^s,\qquad
 \frac{\E Z^{s+1}}{\E Z^s}\le1-\frac{(1-a)(m-2)}{k+m-2}.
\]
Cauchy--Schwarz and \(\sqrt{1-b}\le1-b/2\) for \(0\le b\le1\)
give
\[
 \frac{\E Z^{s+1/2}}{\E Z^s}
 \le 1-\frac{(1-a)(m-2)}{2(k+m-2)}
 \le 1-\frac1{k+1}-\frac1{k+m-1}
 \le \frac{C_k}{C_{k+1}} .
\]
Indeed, the middle inequality follows from
\[
 2\frac{k+m-2}{k+1}+2\le 2\frac{m+5}{8}+2
       \le \frac35(m-2)\le (1-a)(m-2),
\]
and the last from
\(C_k/C_{k+1}\ge k(k+m-2)/((k+1)(k+m-1))\).
Thus \(R_k\le C_7\E Z^3\le m\) for \(k\ge7\).
Summing and using \(\sum_{k\ge1}\|h_k\|_2^2=\Var(h)\)
proves \eqref{eq:spectral-support}.
\end{proof}

\section{The two positive polars}\label{sec:polars}
Take $t$ as in Lemma~\ref{lem:spectral}. Put
\begin{equation}\label{eq:star}
 c\le c_*\le 1-\tfrac12(1+\sqrt{2+2t}\,r)^2,\qquad
 \Delta=c-q^2+q^2(c_*-c)+tH^2 .
\end{equation}
Use the function
\[
 f(h)=I_{q^2/(q^2+h^2)}(m/2,1/2),\qquad h\ge0.
\]
Our task is to lower bound the average of $f$ over two spheres.
The support on one side can be large where it is small on the other
side of the same sphere. We retain this dependence when taking the
minimum.

\subsection{Support points and their heights}
We work first with a finite subset of $A$ containing the contacts
representing $a_0p$ in Section~\ref{sec:patch}. For each included $a$ fix one
representation $a=x-z$ with $x\in E$ and $z\sim x$. Map $a$ into
$p^\perp$ by
\[
 s_a=\frac q{a\cdot p}\in[q,1],\qquad v_a=s_a a-q p .
\]
The convex hull of the images contains zero, since the chosen contacts
representing $a_0p$ have the same height. Let $h(u)$ be the support
function of the images at unit $u\in p^\perp$. Choose a maximizing
index $a(u)$, breaking ties by a fixed order. Write $v(u)=v_{a(u)}$,
$\omega(u)=1-s_{a(u)}$. Then
\begin{equation}\label{eq:height}
 0\le h(u),\quad \frac{h(u)}{1-\omega(u)}\le h_A(u),\quad
 h(u)+h(-u)\le 2M.
\end{equation}
In the last inequality we used $h\le h_A$ and $w_A\le1+2r$.
A unit direction written as $p\cos\phi-u\sin\phi$, $0<\phi<\pi$,
has positive product with all the included contacts exactly when
$q\cos\phi>h(u)\sin\phi$. Polar integration gives the probability
$\tfrac12\E f(h(U))$. This is the central projection used in the
polar method of \cite{Schramm,Prymak}. For the full compact set the
same integral holds with its full support function. Increasing finite
subsets with dense union give convergence of the supports and hence
of the integrals. In particular equality at the limiting angular
boundary costs no measure.

Let $U,V$ be the pair in Lemma~\ref{lem:spectral} on the tangent sphere.
The fields $a(U)=x(U)-z(U)$ and $a(V)=x(V)-z(V)$ use the chosen
representations. The field $x$ has variance at most $r^2$, and
$\|z(U)-z(V)\|\le1$. By \eqref{eq:spectral-field} and the triangle
inequality in $L^2$,
\[
 \big(\E\|a(U)-a(V)\|^2\big)^{1/2}\le\sqrt{2+2t}\,r+1.
\]
Thus $\E[a(U)\cdot a(V)]\ge c_*$, while the product is at least $c$
pointwise. The same estimates hold for the second contact set $B$ by
interchanging the roles and reversing the signs.

Using $s_{a(U)}s_{a(V)}\ge q^2$ on the nonnegative excess over $c$,
and $s_{a(U)}s_{a(V)}\ge1-\omega(U)-\omega(V)$ on the constant part,
we obtain
\begin{align*}
 \E[v(U)\cdot v(V)]
 &=\E[s_{a(U)}s_{a(V)}\,a(U)\cdot a(V)]-q^2\\
 &\ge c-q^2+q^2(c_*-c)-2c\E\omega .
\end{align*}
Combining this with \eqref{eq:spectral-support}, for each of the two
tangent spheres we have
\begin{equation}\label{eq:var}
 m\Var(h)\ge c-q^2+q^2(c_*-c)+t(\E h)^2-2c\E\omega .
\end{equation}
This inequality explains the benefit of the angular averaging. A large
average support forces variation unless the scaling factors lose a
substantial amount. Equation~\eqref{eq:height} accounts for that loss.

\subsection{A bound with two free parameters}
Write $B_0=B(m/2,1/2)$ and keep $\Delta$ from \eqref{eq:star}.
Put $F(x)=(f(x)-f(2M))B_0/2$.
For $\alpha,R>0$ define
\begin{align*}
 Z(x)&=F(x)-\alpha m(x-H)^2+(R+2\alpha tH)(x-H)
              -\big(\sqrt{2c\alpha}-\sqrt{Rx}\big)_+^2,\\
 J&=\alpha\Delta+\min_{x,y\ge0,\ x+y\le 2M}\frac{Z(x)+Z(y)}2,
 \qquad z_+=\max\{z,0\}.
\end{align*}
Then a lower bound for the probability that one random direction selects
one of the two endpoint patches is
\begin{equation}\label{eq:mainP}
 P=f(2M)+2J/B_0 .
\end{equation}
For a single patch use $H=M$ and take half this expression.
For the large dimensions in Table~\ref{tab:bounds} we use a second
estimate, Theorem~\ref{thm:balanced}, which avoids the minimization.

Indeed let $h$ be the support function of the scaled transverse contacts
and $1-\omega$ the scale at the maximizing contact. Equation~\eqref{eq:var} gives
\[
 m\mathbb E(h-H)^2\ge m\operatorname{Var}(h)
 \ge\Delta+2tH\mathbb E(h-H)-2c\mathbb E\omega,
\]
where we used $(\mathbb E h)^2\ge H^2+2H\mathbb E(h-H)$.
We may average this inequality over the two poles. The width estimate
gives $\mathbb E[h/(1-\omega)]\le H$ under this average, or at a
single pole with $H=M$. For $x>0$ the derivative of
$Rxw/(1-w)-2c\alpha w$ in $w$ is $Rx/(1-w)^2-2c\alpha$.
The minimum occurs at zero if $Rx\ge2c\alpha$ and at
$1-\sqrt{Rx/(2c\alpha)}$ otherwise. Including $x=0$ by a limit gives
\[
 \inf_{0\le w<1}\left(Rx\frac{w}{1-w}-2c\alpha w\right)
 =-\big(\sqrt{2c\alpha}-\sqrt{Rx}\big)_+^2.
\]
Insert $w=\omega$ and use the variance bound. The two terms
in $\E\omega$ cancel, as do those in $2\alpha tH\E(h-H)$.
This leaves
\[
 \E Z(h)\le \E F(h)-\alpha\Delta+
 R\left(\E\frac{h}{1-\omega}-H\right)
 \le \E F(h)-\alpha\Delta .
\] On each sphere $h(u)+h(-u)\le 2M$,
so the same expectation is at least $J-\alpha\Delta$. Thus
$\mathbb E F(h)\ge J$, giving the assertion by polar integration.
Pass to compact contact sets by the dense approximation used in the polar integral.

\section{Checking the integers}\label{sec:check}
The certificate \code{tools/chords/chords.csv} gives the radii,
the two integer parameters for the minimum and the trial counts.
The program \code{tools/chords/certify.py} checks the resulting upper
bounds using only integer and rational arithmetic. Appendix~\ref{sec:inputs}
lists the inputs needed in addition to Tables~\ref{tab:bounds}
and~\ref{tab:apps}.

\paragraph{Parameters for dimensions through 31.}
Use a lower approximation to the upper endpoint for $q$ in
\eqref{eq:q}, an upper approximation to the lower endpoint for $H$
in \eqref{eq:width}, and a lower approximation for
\[
 t=\sqrt{\frac{2m}{3m-6+\sqrt{9m^2-20m+36}}}.
\]
More precisely the verifier uses the resulting fixed rational values
and checks the hypotheses on them, including Lemma~\ref{lem:spectral}.
It rounds $c_*$ down from the upper bound in \eqref{eq:star}.
All square roots use integer square roots with spacing $10^{-80}$.
For $\rho_d$ start with $\rho_2=\pi/2$, $\rho_3=4/\pi$ and use
$\rho_{d+2}=(1-1/d^2)\rho_d$ by integration by parts for $\Gamma$.
For $B((d-1)/2,1/2)$ the corresponding starting values are $\pi,2$
and the factor is $(d-1)/d$. The bounds on $\pi$ follow by the
alternating series in $16\arctan(1/5)-4\arctan(1/239)=\pi$,
verified by the tangent addition formula.

Divide $[0,2M]$ into $n$ equal cells of length $\ell$. The positive
decreasing slope
\[
 g(x)=-F'(x)=q^{-1}(1+x^2/q^2)^{-d/2}
\]
is convex for $(d+1)x^2\ge q^2$. Starting at $F(2M)=0$,
accumulate lower bounds on $F$ at the grid points by summing
$\ell$ times the midpoint slope on each cell wholly in the convex
region, and $\ell$ times the right endpoint slope elsewhere.
On the cell $[a,b]$ use the affine lower bound
$F(x)\ge F(b)+(b-x)g(b)$ with both quantities on the right rounded
down. Its left endpoint value is at most the accumulated lower bound
at $a$, since the rounded slopes are nonincreasing. At an interior
grid point we use the smaller of the two adjacent lower bounds.

The other terms of $Z$ form a concave function, since the square root
term with its minus sign is an infimum of affine functions.
After this substitution the objective is concave on each grid square
cut by the constraint $x+y\le 2M$. All vertices of a cut square are
grid points. It therefore suffices to check pairs of grid points.
If $z_i$ bounds $Z(i\ell)$ from below for both adjacent cells, the
required minimum of the vertex bounds is
\[
 \frac12\min_{0\le j\le n}\left(z_{n-j}+\min_{0\le i\le j}z_i\right).
\]
The successive inner minima take only $n$ comparisons.

The verifier uses $n=8192$.
It computes slopes by repeated squaring and integer square roots, rounding
nonnegative factors down at spacing $10^{-80}$. The two free parameters
are the recorded integer multiples of the rounded $g(M)/10^6$, rounded
down at the same spacing. The loss term uses an upper bound for the
first square root and a lower bound for the second. Rounding down
$R+2\alpha tH$ costs at most one further grid unit of precision since
$|x-H|<1$. The calculation of $f(2M)$ uses the positive
series for the cap probability.

\paragraph{Parameters for dimensions 40 and above.}
Use Theorem~\ref{thm:balanced} with $c,q$ from \eqref{eq:q}.
For this calculation $t=\sqrt{c+(1-c)/m}$, independently of
Lemma~\ref{lem:spectral}. The resulting $s=(t+c)/(1+t)$ increases
with $t$. Use a lower approximation to $s$ in $I_s$ and an upper
approximation in the denominator $\sqrt s$. Both endpoint patches
have the same lower bound, and the selection events are disjoint.
Thus $P=qI_s(m/2,1/2)/\sqrt s$ is a valid two-sided bound.

\paragraph{Cap areas and trial counts.}
To evaluate the cap probabilities from below use
\[
 I_s(m/2,1/2)
 =\frac{2s^{m/2}}{B(m/2,1/2)}
    \sum_{j\ge0}\frac{\binom{2j}{j}(s/4)^j}{m+2j}.
\]
This follows by expanding $(1-x)^{-1/2}$ and integrating.
The first 230 positive terms suffice, with intermediate values
rounded down as specified in the code.

Take the resulting lower bounds $p,C_0$ for $P,C$. Let $\lambda$ be
a positive lower bound for $-\log(1-p)$ from the first 17 terms of
its power series, and take $A\ge\log(\lambda/(2C_0))$.
For the latter logarithm extract powers of two and use
$\log y=2\sum_{j\ge0}u^{2j+1}/(2j+1)$ for $u=(y-1)/(y+1)$,
$1\le y\le2$. After 90 terms the remainder is at most
$2u^{181}/(181(1-u^2))$. For the recorded $N$ the verifier checks $N\lambda\ge A$. Thus
\[
 \frac{(1-P)^N}{C}\le\frac{\exp(-N\lambda)}{C_0}
 \le \frac{2}{\lambda(1+N\lambda-A)}.
\]
The last step uses $\exp(x)\ge1+x$ at $x=N\lambda-A\ge0$.
Taking the floor and applying Proposition~\ref{prop:selection} gives
the column $L$ of Table~\ref{tab:bounds}. For example, at $d=20$
we have $r=0.01189736$, and $8{,}576$ trials leave a repair cost
of at most $111$. Including the last piece gives $8{,}688$.
This proves
Theorem~\ref{thm:bounds}.

\section{Multiple covers and illumination}\label{sec:apps}
Let $b_s(d)$ be the number of indexed sets of strictly smaller diameter
sufficient to cover every point at least $s$ times, in the same generality
as $b(d)$. Repetitions count. Let $I^w_d$ be the maximum number of
directions needed to illuminate the boundary of a convex body of constant
width in $\R^d$. A direction illuminates a boundary point if moving
a small positive distance in that direction takes it into the interior.
Write $L_d=\lim_{s\to\infty} b_s(d)/s$. This limit exists by
subadditivity. Indeed concatenate covers and divide $s$ by any fixed
block size to bound the limsup by the infimum of the ratios.

\begin{theorem}\label{thm:apps}
The entries in Table~\ref{tab:apps} are upper bounds. Moreover for
each listed coefficient $l$ in the last column,
$b_s(d)\le ls+O_d(\sqrt{s\log s})$ as $s\to\infty$.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Multiple covers, illumination and limiting ratios.}\label{tab:apps}
\small
\begin{tabular}{rrrrrrr}
\toprule
$d$&$b_2(d)$&$b_3(d)$&$b_{10}(d)$&$b_{100}(d)$&$I^w_d$&$L_d$\\
\midrule
14&1,804&1,986&2,961&10,776&2,806&50.637\\
15&2,416&2,646&3,872&13,636&3,794&62.259\\
16&3,213&3,501&5,039&17,212&5,087&76.449\\
17&4,247&4,607&6,532&21,683&6,773&93.769\\
18&5,582&6,030&8,434&27,261&8,959&114.901\\
19&7,302&7,860&10,855&34,219&11,787&140.674\\
20&9,509&10,202&13,928&42,883&15,431&172.100\\
21&12,337&13,196&17,823&53,668&20,113&210.406\\
22&15,948&17,012&22,749&67,077&26,114&257.086\\
23&20,552&21,868&28,972&83,739&33,786&313.956\\
24&26,407&28,034&36,822&104,423&43,574&383.228\\
\bottomrule
\end{tabular}
\end{table}

For instance the corresponding entries for dimension twenty in
\cite[Theorem 1 and Table 1]{Pull} are $27789$, $29117$, $36481$,
$95385$, $26146$ and $276.487$.

\subsection{Counting hits at both ends}
For a sampled direction $w$ let $U(w)$ consist of every point selected
by $w$. This is relatively open by compactness of the contact relation.
In this subsection $p$ is a lower bound on the two-sided success
probability \eqref{eq:mainP}. Use $N\ge K=2s-2$ independent trials.
With $C,D$ as in Proposition~\ref{prop:selection} and $d\delta<1$, put
\[
 h_i=2^{-i}\!\sum_{a=\max(0,i-s+1)}^{\min(i,s-1)}\!\binom ia,
 \qquad X_j=\frac1C\sum_{i=0}^j h_i\binom Ni p^i(1-p)^{N-i}.
\]
We claim
\begin{equation}\label{eq:multi}
 b_s(d)\le N+s+\left\lfloor\sum_{j=0}^{K}
 \min\{X_j,(X_j+D)/2\}\right\rfloor .
\end{equation}
For a nonempty chord patch let $A_1,A_2$ count sampled directions
selecting its entire first and second sides, respectively. At level
$j$ call the center bad if both counts are below $s$ and the sum is
at most $j$. Write $Z_j$ for these centers. As before these are
measurable events, including jointly in the samples and center.

For each fixed patch independently discard each success with the
probability needed to lower its success rate to $p$. This can only
increase the probability of being bad. The retained count is binomial
with parameters $N,p$. Conditional on total $i$, its split is binomial
with parameters $i,z$ for some $z\in[0,1]$. The probability that both
counts are below $s$ is at most $h_i$. For $i<s$ it is one. Otherwise
the allowed interval is $a,\ldots,i-a$ with $a=i-s+1$. Its probability
has derivative
\[
 i\binom{i-1}{a-1}
 \big(z^{a-1}(1-z)^{i-a}-z^{i-a}(1-z)^{a-1}\big),
\]
so is maximal at $1/2$. Thus $\E\sigma(Z_j)\le C X_j$ for normalized
area $\sigma$.

Count memberships of each point in the original $N$ open sets.
At level $j$ consider chords with both endpoints below $s$ memberships
and at most $j$ memberships in total. Every cap containing such a
direction has center in $Z_j$. Use the maximal packing and pairing of
Proposition~\ref{prop:selection} on these chords. With
$z_j=\sigma(Z_j)/C$ at most $\min\{z_j,(z_j+D)/2\}$ compact pieces
suffice to meet these chords. The expected sum of these measurable
upper bounds is at most the sum in \eqref{eq:multi} by concavity.
Fix a sample attaining at most that sum and take the indicated pieces
separately at each level.

A chord whose initial counts are both below $s$ and sum to $i$ gains
at least one membership across its two endpoints at each level
$i,\ldots,K$. Its final sum is at least $2s-1$. Thus some endpoint
is covered $s$ times. Enlarge the added pieces slightly to relatively
open sets still of diameter below one. The points below $s$ memberships
form a compact set with no unit pair. If nonempty, add $s$ copies of
a small open neighborhood of this set having diameter below one.

Finally shrink the resulting open cover to a compact cover preserving
multiplicity. The $s$-th largest distance from a point to the respective
complements is continuous and strictly positive on $X$, taking distance
two to the empty set. Retain points whose distance to the relevant
complement is at least the minimum of this function. Each compact piece
contains no unit pair. This proves \eqref{eq:multi}.

\subsection{A single patch and illumination}
For a compact subset of $X$ contained in a ball of radius $r$, use
one contact set $A$ as in Section~\ref{sec:patch}. The same variance argument applies
directly, since the first endpoints lie in that ball. Write $p(r)$
for a lower bound on half the right-hand side of \eqref{eq:mainP} with
$H=M$. The same triangular minimum applies with these parameters.
An empty contact set succeeds automatically.

We need the volume bound that a convex body of diameter $a$ has volume
at most that of a ball of radius $a/2$. Here is a short proof. For
convex bodies $A,B$, induction starting with intervals gives
$|(A+B)/2|\ge\sqrt{|A||B|}$. Indeed let $f(x),g(y)$ be the volumes
of sections perpendicular to the first axis. Choose $x=x(s),y=y(s)$
so that the volume fraction below each section is $0<s<1$. Interior
section volumes are positive and continuous, by sandwiching nearby
sections using homotheties from points on either side. Thus
$x'=|A|/f(x)$ and $y'=|B|/g(y)$. By induction the section at
$(x+y)/2$ in the midpoint body has volume at least $\sqrt{f(x)g(y)}$.
Multiply by $(x'+y')/2\ge\sqrt{x'y'}$ and integrate in $s$.
Taking $B=-A$ gives the volume bound.

Let $X$ now be a convex body of constant width one, meaning that
parallel supporting planes in opposite directions are always at
distance one. Its diameter is one by projecting along a longest chord.
At a boundary point $x$ every outward unit normal $a$ has $x-a\in X$,
since the opposite support point has projection gap one and distance
at most one. Conversely each contact $x-y$ is an outward unit normal,
as $X$ lies in the closed unit ball about $y$. Thus $w$ selects $x$
exactly when $-w$ illuminates it. For sufficiency, if $x-\epsilon_jw$
stayed outside the interior for $\epsilon_j\downarrow0$, separating
unit normals would have a limit along a subsequence giving a support
normal at $x$ with nonpositive product with $w$. Such separation follows
for an exterior point by taking its nearest point of $X$ and for a
boundary point by approximation from outside.

Sample $k$ independent antipodal pairs of directions. Call a center
in the closed $r$-neighborhood of $X$ bad if no sample direction
selects every boundary point within distance $r$ of it. The probability
is at most $(1-2p(r))^k$, by disjointness of opposite positive polars
for a nonempty patch. As before the sets are measurable. Divide the
expected volume of bad centers by the volume of an $r$-ball. The result
is at most $(1+1/(2r))^d(1-2p(r))^k$ by the volume bound. Fix a sample
attaining this estimate. Take a maximal list of unilluminated points
separated by distances greater than $2r$. Their disjoint closed
$r$-balls consist of bad centers, while their $2r$-balls cover all
unilluminated points. Each larger patch costs one extra direction
since its contacts have diameter at most $1+4r<\sqrt2$ for the radii
used, so a single contact has positive product with all the others.
This proves
\[
 I^w_d\le2k+\left\lfloor (1+1/(2r))^d(1-2p(r))^k\right\rfloor.
\]

\subsection{The limit for large multiplicity}
Take $p_0=p(0)$ from the radius-zero certificate. The fixed rational $q$
there is strictly below $\sqrt{(d+1)/(2d)}$ by strict upward rounding
of the inner square root. Hence it works for all sufficiently small $r$.
We claim the success probability on a single patch is at least
$p_0-O_d(r)$. Divide $v$ and $h$ by $1+2r$. The scaled support divided
by $1-\omega$ is bounded by $h_A/(1+2r)$, of mean at most $1/2$.
Its opposite sums are at most one. Thus the triangular minimum applies with
the original $H=M=1/2$. The product estimate for the scaled support
points is at least
\[
 \frac{c(r)(1-2\E\omega)-q^2}{(1+2r)^2}
 \ge \tfrac12(1-2\E\omega)-q^2-O(r),
 \qquad c(r)=1-(1+2r)^2/2.
\]
At zero $c_*=c=1/2$. The unscaled integral changes by at most $O_d(r)$
since $h\le1$ and $f$ has bounded derivative. This proves the claim.

Take $r=s^{-1/2}$. A maximal $r$-separated net of $X$ has at most
$(1+2/r)^d$ points by volume comparison of disjoint open balls of
radius $r/2$ in a ball of radius $1+r/2$. Sample
$N=\lceil s/p_0+C_d\sqrt{s\log s}\rceil$ independent directions.
For each closed net patch of radius $r$ the expected count $\mu$ of
successes exceeds $s+(C_dp_0/2)\sqrt{s\log s}$ for all sufficiently
large $s$. The probability of fewer than $s$ successes is at most
$\exp(-(\mu-s)^2/(2\mu))$. Apply Markov's inequality to the exponential
of minus the count times $a=1-s/\mu$, using $1+x\le e^x$ and
$e^{-a}\le1-a+a^2/2$. For large enough $C_d$ the union bound is below
one. For each direction combine the finitely many patches it selected.
Each resulting compact set misses all unit pairs, and each point has
at least $s$ memberships.

The same certificate records the inputs for Table~\ref{tab:apps}.
For \eqref{eq:multi} the verifier bounds $(1-p)^N$ from above by
repeated squaring and uses the successive binomial ratios
$(N-i+1)p/(i(1-p))$, rounding upward at spacing $10^{-500}$.
For illumination use the same repeated squaring with $k$ trials
and probability $2p(r)$. The last column rounds $1/p_0$ upwards
to three decimal places. This proves Theorem~\ref{thm:apps}.

\section{An exponential bound by changing latitude}\label{sec:rate}

For growing dimension we can use the support points in a different
way. Our estimate applies to the positive polar of a single contact
set. It therefore gives the same exponential bound for illumination
and for partitions. First we choose a pole by a fixed point argument.
This alone gives base $2^{1/4}$. We then exploit the directions
where the support is smaller than its mean.
\begin{theorem}\label{thm:rate}
Put $C=1.18468$. Then
\[
 \limsup_{d\to\infty}\max\{b(d),I^w_d\}^{1/d}\le C.
\]
The same bound holds for $b_{s(d)}(d)$ if $\log s(d)=o(d)$.
\end{theorem}

For comparison, the classical estimate of Schramm \cite{Schramm}
has base $\sqrt{3/2}$. The note \cite{Prymak} obtains
$\sqrt{9536/6375}$ for partitions. A separate manuscript
\cite{Transport} reports a smaller base than ours for partitions
using a common cone and Gaussian transport. We make no use of that
claim.

\subsection{A pole determined by the maximizing contacts}
\label{sec:balance}

We center the \emph{unscaled} maximizing contacts. A fixed-angle
estimate then controls the average support with a weight given by
the contact height. The same weight works directly in the polar
integral.

\begin{theorem}\label{thm:balanced}
Let $m=d-1\ge13$ and $9/20\le c\le1/2$. Put
\[
 t=\sqrt{c+(1-c)/m},\qquad s=\frac{t+c}{1+t}.
\]
Suppose $A\subset S^{d-1}$ is nonempty and compact and
$a\cdot b\ge c$ for all $a,b\in A$. Let $q$ be any positive
lower bound on the distance from zero to $\operatorname{conv}A$.
With normalized spherical area $\sigma$, the positive polar satisfies
\[
 \sigma\{w:w\cdot a>0\text{ for all }a\in A\}
 \ \ge\ \frac{q}{2\sqrt s}\,I_s(m/2,1/2).
\]
One may always take $q=\sqrt c$.
\end{theorem}

\begin{proof}
First let $A$ be finite. For $x\in\operatorname{conv}A$ set
$p=x/\|x\|$. This is defined since $\|x\|^2\ge c$ by averaging
the pairwise inequality. Every height $p\cdot a$ is at least $c$
since $\|x\|\le1$. For a unit vector $u\in p^\perp$ choose $a(u)\in A$
attaining
\[
 h(u)=\max_{a\in A}\frac{u\cdot a}{p\cdot a}.
\]
Break ties in a fixed order. The vectors $a/(p\cdot a)-p$ are distinct
in $p^\perp$, so the exceptional directions with ties have measure zero.

Write $U$ for a uniform unit vector in $p^\perp$. The map
$x\mapsto\mathbb E a(U)$ is continuous on $\operatorname{conv} A$.
Indeed, project a single standard Gaussian vector orthogonally to
$p^\perp$ and normalize. As $x_j\to x$, these directions converge
almost surely to the limiting direction, whose maximizing contact is
almost surely unique. The maximizers therefore converge almost surely,
and bounded convergence applies. By Brouwer's fixed point theorem there
is a choice of $x$ for which
\[
 \mathbb E a(U)=x=z p,\qquad z=\|x\|\ge q.
\]
Fix this choice. Since $p$ is a positive multiple of a convex combination
of contacts, $h(u)\ge0$ for all $u$.

Given $U$, let $V$ be uniform on the latitude $U\cdot V=-t$ in the
same tangent sphere. We use \eqref{eq:spectral-eigenvalue}, whose derivation
holds for every $0<t<1$. The averaging operator here has eigenvalues
$1,-t$ in degrees
zero and one, and eigenvalues at most $c$ in every higher degree.
Indeed if $Y$ is the first coordinate of a uniform point on $S^{m-2}$,
its eigenvalue on degree $j$ is
$\eta_j=\mathbb E(-t+\mathrm i\sqrt{1-t^2}\,Y)^j$.
Thus
\[
 \eta_2=\frac{mt^2-1}{m-1}=c,\qquad
 \eta_3=\frac{t(3-(m+2)t^2)}{m-1}<0.
\]
For $j\ge4$, using $t^2\le7/13$ and $\mathbb E Y^2=1/(m-1)$,
\[
 |\eta_j|\le\mathbb E\big(t^2+(1-t^2)Y^2\big)^2
 \le t^4+\frac{1-t^4}{m-1}
 \le (7/13)^2+1/12<9/20.
\]

The vector field $u\mapsto u$ has degree one and unit $L^2$ norm.
Here the field is viewed in $\R^d$ by including $p^\perp$.
The squared norm of the degree-one component of $a$ is therefore
at least $(\mathbb E[U\cdot a(U)])^2$. Orthogonal decomposition
componentwise gives the following estimate. The constant component
has squared norm $z^2$, and the sum of the other squared norms is
$1-z^2$. Assigning the upper bound $c$ to these others and correcting
the linear component from $c$ to $-t$ yields
\[
 c\le\mathbb E[a(U)\cdot a(V)]
 \le z^2+c(1-z^2)-(t+c)(\mathbb E[U\cdot a(U)])^2 .
\]
Writing $w(u)=p\cdot a(u)$ and $\kappa=\sqrt{(1-c)/(t+c)}$, we obtain
\[
 \frac{\mathbb E[w(U)h(U)]}{z}
 =\frac{\mathbb E[U\cdot a(U)]}{z}\le\kappa.
\]
Now put $f(x)=I_{1/(1+x^2)}(m/2,1/2)$ and $g(x)=f(x)\sqrt{1+x^2}$
for $x\ge0$. The derivative $-f'(x)=2(1+x^2)^{-d/2}/B(m/2,1/2)$
gives
\[
 g''(x)=\frac{f(x)}{(1+x^2)^{3/2}}
        -\frac{(d-2)xf'(x)}{\sqrt{1+x^2}}\ge0.
\]
Thus $g$ is convex and decreasing, since integrating $-f'$ to
infinity also gives $g(x)\to0$.

In polar coordinates about $p$, a vector
$p\cos\phi-u\sin\phi$ lies in the positive polar precisely for
$0<\phi<\operatorname{arccot} h(u)$, apart from the poles.
The two orthogonal components of the unit vector $a(u)$ along
$p,u$ give $w(u)\sqrt{1+h(u)^2}\le1$. The area is consequently
\[
 \tfrac12\mathbb E f(h(U))
 \ge\tfrac12\mathbb E[w(U)g(h(U))]
 \ge\tfrac{z}{2}g(\kappa)
 \ge\frac{q}{2\sqrt s} I_s(m/2,1/2).
\]
The second inequality uses convexity and monotonicity of $g$ with the probability
density $w/z$, and $1/(1+\kappa^2)=s$.

Finally, take increasing finite subsets with dense union in compact $A$.
The limiting area is bounded above by the area of the closed polar.
The closed and positive polars have the same area, as is seen in
polar coordinates about any fixed contact. All heights there are
positive, and equality occurs at just one angle in each meridian.
\end{proof}

For contact sets of diameter at most $1+2r$ take
$c=1-(1+2r)^2/2$. For endpoint patches of diameter chords the variance
estimate in Section~\ref{sec:patch} permits the stronger choice
\[
 q=\sqrt{1-(r+\sqrt{(d-1)/(2d)})^2}.
\]
In particular if $r=o(1)$ as $d\to\infty$ the hypotheses hold
eventually and $s\to1/\sqrt 2$. Since
\[
 I_s(m/2,1/2)\ge\frac{2s^{m/2}}{m B(m/2,1/2)}
 \quad\text{and}\quad B(m/2,1/2)\le 2,
\]
each such polar has area at least $2^{-d/4+o(d)}$.

\subsection{A change of latitude}

We now move the test direction a short distance away from a
maximizing contact. The move reduces the support after normalization.
It concentrates our sample on a smaller set of directions, so we
must also estimate the area of that set. These two estimates give
\[
 \sigma(A^+)\ge (1.18468+o(1))^{-d}\qquad(c=1/2-o(1)).
\]
It suffices to treat finite $A$ uniformly, by the same passage to the
closed polar. Keep the pole and notation of Theorem~\ref{thm:balanced}. We
write $o(1)$ uniformly for sets obeying the prescribed pairwise
lower bound $c=c(d)\to1/2$.
Write $v_a=a/(p\cdot a)-p$, $v_U=v_{a(U)}$, and extend $h$ to all
of $p^\perp$ by $h(x)=\max_a x\cdot v_a$.

Put $\mu=\mathbb E h(U)$. Both $h$ and the raw support $h_A$ have
variance $O(1/m)$ on the tangent sphere. Indeed their Lipschitz
constants are bounded since $p\cdot a\ge c$. The spherical Poincar\'e
inequality follows from the harmonic expansion above by bounding each
positive eigenvalue of $-\Delta_S$ below by $m-1$. More explicitly,
$\sum_{j\ge1}j(j+m-2)\|h_j\|_2^2=\E\|\nabla_S h\|^2$
is bounded by the squared Lipschitz constant, by the approximation
argument in Section~\ref{sec:spectral}. The same holds for $h_A$.
Cauchy--Schwarz therefore bounds the covariance of $w$ and $h$
by $O(m^{-1/2})$ since $w\le1$.
Consequently $\mathbb E[w(U)h(U)]=z\mu+O(m^{-1/2})$, giving
$\mu\le\sqrt{\sqrt 2-1}+o(1)<0.643595$ eventually.
Also $\mathbb E h_A(U)\le1/2+o(1)$ by the diameter bound.
If $\mu\le0.635$, Jensen's inequality gives the required rate since
$\sqrt{1+0.635^2}<1.18468$. Assume now $\mu>0.635$.

Take $\tau=0.773$, $k=0.093$ and
$V=-\tau U+\sqrt{1-\tau^2}\,W$ with $W$ uniform on the unit sphere
orthogonal to $U$ in $p^\perp$. Write
$v_U=h(U)U+\ell L$, where $L$ is a unit vector orthogonal to $U$
and $\ell\ge0$, choosing $L$ measurably if $\ell=0$.
Set $\epsilon=m^{-1/4}$. Retain pairs satisfying
\[
 w(U)\ge z-\epsilon,\quad |W\cdot L|\le\epsilon,\quad
 |h(T)-\mu|\le\epsilon,\quad
 h_A(T)\le\mathbb E h_A(U)+\epsilon\qquad(T=U,V).
\]
If the first condition has probability $p_1$, then
$z=\E w\le z-\epsilon+p_1(1-z+\epsilon)$, so
$p_1\ge\epsilon/(1+\epsilon)$. The others together fail with probability
$O(m^{-1/2})$ by Chebyshev's inequality and
$\mathbb E(W\cdot L)^2=1/(m-1)$. On retained pairs
$y=1/w(U)$ lies in $[1.27,1.415]$ up to $o(1)$, since
$h(U)/y\le h_A(U)$ and $z\ge\sqrt c$.

For any contact put $b=1/(p\cdot a)$. Then
$v_U\cdot v_a\ge cyb-1$ and
$V\cdot v_a\le\min(\mu,b/2)+o(1)$.
The function $\min(\mu,b/2)-kyb/2$ is maximized at $b=2\mu$.
Together with $V\cdot v_U=-\tau h(U)+O(\epsilon)$ and
$\|v_U\|^2=y^2-1$, this gives
\begin{align*}
 h(V-kv_U)&\le H+o(1), & H&=\mu+k(1-\mu y),\\
 \|V-kv_U\|^2&=D+o(1), & D&=1+2k\tau\mu+k^2(y^2-1).
\end{align*}

We quantify the area reached by this shift. Write $B$ for the normalized
projection of $W$ perpendicular to $L$. Independently of each other and
of the pair, sample $X$ uniformly in $[-1,1]$ and $Y$ with the law of
one coordinate on $S^{m-2}$. Before conditioning on retention,
the vector
\[
 T=XU+\sqrt{1-X^2}\big(YL+\sqrt{1-Y^2}\,B\big)
\]
is uniform on the tangent sphere. Indeed, given $U$, the vector $B$
is uniform perpendicular to $U,L$, so the parenthesis is uniform
perpendicular to $U$. For each fixed $X$ the resulting marginal law
is rotationally invariant.

Condition on a retained pair. Ask that $X,Y$ be within $1/m$ of
\[
 \frac{-\tau-k h(U)}{\sqrt{1+2k\tau h(U)+k^2\|v_U\|^2}},
 \qquad
 \frac{-k\ell}{\sqrt{1-\tau^2+k^2\ell^2}},
\]
respectively. Both targets stay uniformly inside $(-1,1)$.
For the first, the squared denominator minus the squared numerator
is $1-\tau^2+k^2\ell^2$. For the second, the difference is
$1-\tau^2$. Substitution of the targets in $T$ therefore gives
the normalization of
$(-\tau-kh(U))U-k\ell L+\sqrt{1-\tau^2}\,B$.
Since $W=B+O(\epsilon)$, the sampled $T$ is within $o(1)$ of the
normalized $V-kv_U$. The first interval has probability $1/m$.
The density of $Y$ is proportional to $(1-Y^2)^{(m-4)/2}$
with normalizing multiplier at least $1/2$. Since
$\ell^2=y^2-1-\mu^2+o(1)$, the conditional probability is at least
$(G+o(1))^{-d/2}$, where
\[
 G=1+\frac{k^2(y^2-1-\mu^2)}{1-\tau^2}.
\]
On this event $h(T)\le H/\sqrt D+o(1)$ by the uniform Lipschitz
bound. Thus the conditional
expectation of $f(h(T))$ is at least
$\big(G(1+H^2/D)+o(1)\big)^{-d/2}$ by the cap estimate.
All errors are uniform, and the retained pairs have probability at
least a reciprocal polynomial.

For completeness put $C=1.18468$ and $P=(C^2-G)D-GH^2$.
On $[0.635,0.643595]\times[1.27,1.415]$ in $(\mu,y)$,
$0.6<H<0.7$, $1<D<1.2$, $1<G<1.1$. With
$\beta=k^2/(1-\tau^2)<0.022$, differentiation gives
\begin{align*}
 P_\mu&=2\beta\mu(D+H^2)+2k\tau(C^2-G)-2GH(1-ky)<0,\\
 P_{yy}&= 2k^2(C^2-G)-2\beta (D+H^2)-8\beta k^2y^2\\
 &\hspace{1cm}+8\beta y k\mu H-2Gk^2\mu^2<0.
\end{align*}
Indeed $0.021<\beta<0.022$, so the two positive terms in the
second derivative sum to less than $0.018$ while $2\beta D>0.042$.
Monotonicity in $\mu$ and concavity in $y$ reduce the test to
$\mu=0.643595$ at the two endpoints in $y$.
Substitution gives respectively
$0.00002366<P<0.00002367$ and $0.00003861<P<0.00003862$.
Thus $G(1+H^2/D)<C^2$ throughout. Integrating over
the retained pairs and using $\sigma(A^+)=\tfrac12\E f(h(T))$
now proves the asserted bound.

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
Normalize to a compact set $X$ of diameter one. As in
Section~\ref{sec:apps}, a maximal $1/d$-separated net in $X$
has at most $(1+2d)^d$ points. For each closed net ball the
contacts of its points have diameter at most $1+2/d$.
The latitude estimate gives success probability at least $p_d=(C+o(1))^{-d}$
uniformly over nonempty contact sets, since otherwise one could
choose a violating sequence. Empty contact sets impose no condition.
With $\lceil(1+d\log(1+2d))/p_d\rceil$ independent directions the
expected number of missed balls is less than one. Combine the
compact patches assigned to each successful direction to obtain
a strict cover. On a constant-width body the negatives of the same
directions illuminate the boundary. Repeating a cover $s(d)$ times
costs only a subexponential factor under the stated hypothesis.
\end{proof}

\clearpage
\part{Criteria for partitions into few pieces}
\section{A Borsuk theorem for finite sets}\label{sec:finite}

Let $X\subset\R^d$ be finite with diameter $D>0$. A pair is
\emph{diametral} if its distance is $D$. Join two distinct points by
an edge of $H$ if their distance is less than $D$. Thus a triangle
of $H$ is a triple containing no diametral pair.

For $S\subseteq X$ define
\[
 w_{xy}=1-\frac{\|x-y\|^2}{D^2}\quad(x\ne y),\qquad
 T(S)=\sum_{\{x,y,z\}\subseteq S}w_{xy}w_{yz}w_{zx}.
\]
The sum is over unordered triples. Only triangles of $H$ contribute.

\begin{theorem}\label{thm:finite}
Suppose that in each connected component $C$ of $H$ at least one of
the following two conditions holds.
\begin{enumerate}
\item After setting aside at most one point of $C$, every triple of
remaining points of $C$ contains a diametral pair.
\item The weighted triangle sum satisfies
\[
 6T(C)\le 2+\frac{3}{d+1}+\frac{1}{(d+1)^2}.
\]
\end{enumerate}
Then the whole set $X$, including all points set aside, admits a
partition into at most $d+1$ sets of diameter less than $D$, each of
size at most two.
\end{theorem}

A regular simplex requires all $d+1$ parts. For an example
with an exception, take the vertices of a regular pentagon together
with its center. Each triple of vertices contains a diagonal.
For an example of the second condition alone, take two distinct points
near each vertex of an equilateral triangle and perturb them so there
is a unique diameter pair. The graph is complete on six vertices
apart from that pair, so no single deletion eliminates all triangles.
Yet $T(X)$ tends to zero as each pair of points converges to its vertex,
since every triple uses points near two different vertices.

The first condition imposes no upper bound below one on individual
triangle weights. The second allows triangles with no common vertex.
If every triple already contains a diametral pair, scaling to diameter
one gives an \emph{almost-equidistant diameter set}. Polyanskii
\cite[Theorem 9]{Polyanskii} gave the bound $2d+4$ on its size.
Yi \cite[Corollary 1.2, Theorem 3.2 and Remark 4.3]{Yi} proved the
bound $2d+1$ and the corresponding strict bound in terms of positive
inertia. We give a spectral proof that also controls the case of
nonzero triangle weights. The strict case will let us restore each
exceptional point without increasing the number of parts.

For $S\subseteq X$ write
\[
 K_S=\left(1-\frac{\|x-y\|^2}{D^2}\right)_{x,y\in S},
 \qquad p(S)=n_+(K_S),
\]
where $n_+$ counts positive eigenvalues with multiplicity. Keep the
original $D$ throughout. By orthogonal diagonalization, $p(S)$ is the
largest dimension of a subspace on which the form is positive definite.
Thus $p(S)$ is monotone under inclusion. For coefficients of sum zero,
\begin{equation}\label{eq:finite-form}
 v^{\mathsf T}K_S v=\frac{2}{D^2}\left\|\sum_{x\in S}v_x x\right\|^2 .
\end{equation}
Consequently $K_S$ has at most one negative eigenvalue. A positive
subspace of dimension $p(S)$ meets the zero-sum hyperplane in
dimension at least $p(S)-1$, and the map $v\mapsto\sum_x v_x x$
is injective on this intersection. Hence $p(S)\le d+1$.

\begin{lemma}\label{lem:finite-order}
Let $S$ have $n>0$ elements, put $p=p(S)$ and suppose $n\ge2p$.
Then
\[
 6T(S)>n\left(\frac np-1\right)\left(\frac np-2\right).
\]
In particular if $H[S]$ has no triangle then $|S|\le2p(S)-1$.
\end{lemma}
\begin{proof}
Write $K=K_S$ and $W=K-I$. The matrix $W$ has zero diagonal and
off-diagonal entries $w_{xy}\in[0,1)$. Since each triangle gives six
ordered walks of length three returning to their starting point,
\[
 6T(S)=\operatorname{tr}(W^3)=2n+\operatorname{tr} G(K),
 \qquad G(u)=u^3-3u^2.
\]
Here $\operatorname{tr} K=n$, so $p\ge1$.

If $K$ has a negative eigenvalue $-c$, let $u$ be its largest
eigenvalue. Then $u-1\ge1+c$ by taking absolute values of the entries
of an eigenvector of $W$ for $-1-c$ in the Rayleigh quotient of $W$.
Replace $u,-c$ by $u-c\ge2$. This can only decrease the sum of $G$
over the spectrum, since
\[
 G(u)+G(-c)-G(u-c)=3uc(u-c-2)\ge0.
\]
If $K$ is positive semidefinite make no replacement. Ignoring the
zeros, we now have $p$ positive numbers with mean $s=n/p\ge2$.
The identity
\[
 G(x)-G(s)-G'(s)(x-s)=(x-s)^2(x+2s-3)
\]
gives $6T(S)\ge2n+pG(s)=n(s-1)(s-2)$, with equality only if all
$p$ numbers equal $s$.

Suppose there is equality. In the positive semidefinite case
$K^2=sK$. A zero entry of $K$ then forces the corresponding rows to
have disjoint supports. Therefore its positive entries form complete
blocks after a permutation, since positivity is transitive.
Each block has rank one. Indeed, dividing it by $s$ gives a strictly
positive idempotent matrix $P$. For $v=P\mathbf1>0$ and any vector
$y=Py$, every ratio $y_i/v_i$ is a strictly positive weighted average
of all the ratios. The largest ratio forces all of them equal.
A positive rank-one block with unit diagonal has every entry one,
so distinctness forces each block to be a singleton. This contradicts
$s\ge2$.

In the indefinite case equality forces $s=u-c=2$.
Thus $W$ has eigenvalues $\pm a$ with $a=1+c>1$ and $p-1$ copies
each of $\pm1$.
In that case all odd powers of $W$ have trace zero. An odd closed
walk would contribute a strictly positive term to such a trace.
Thus the graph is bipartite, by coloring each component according to
the parity of the path length from a fixed vertex. Since $W$ is
invertible it maps the two coordinate spaces of the bipartition
onto each other, so both have dimension $p$. Write
\[
 W=\begin{pmatrix}0&B\\ B^{\mathsf T}&0\end{pmatrix}.
\]
The eigenvalues of $B^{\mathsf T}B$ are $a^2,1,\ldots,1$, since
the two blocks of $W^2$ are similar. Take an orthonormal eigenbasis
$v_1,\ldots,v_p$ in that order with $v_1$ nonnegative, possible
by taking absolute values in the maximizing Rayleigh quotient.
Then $u_1=Bv_1/a$ and $u_i=Bv_i$ for $i\ge2$ form an orthonormal
basis, with $u_1$ also nonnegative.

Every vector of $\ker K$ has coordinate sum zero. Otherwise we could
add a multiple of it to a negative eigenvector to obtain a zero-sum
vector of negative quadratic form, violating \eqref{eq:finite-form}.
For $i\ge2$ the vector $(u_i,-v_i)$ lies in $\ker K$, so $u_i$ and
$v_i$ have the same coordinate sum. In each orthonormal basis the
squares of the coordinate sums add to $p$, by expanding the vector
of ones. Nonnegativity now gives equal coordinate sums for $u_1,v_1$
as well. But $(u_1,-v_1)$ is a negative eigenvector of $K$, again
contradicting \eqref{eq:finite-form}. This excludes equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
We first show that $|S|\le2p(S)$ for every nonempty $S$ for which
$H[S]$ is connected. Write $C$ for its original component.
Under the first condition, remove the exceptional point if present
and use Lemma~\ref{lem:finite-order} and monotonicity of $p$.
A singleton satisfies the bound directly. Under the second condition
put $p=p(S)$. If $|S|\ge2p+1$, the lemma and nonnegativity give
\[
 6T(C)\ge6T(S)>(2p+1)\left(1+\frac1p\right)\frac1p
 =2+\frac3p+\frac1{p^2},
\]
contrary to $p\le d+1$.

A matching is a family of edges with disjoint endpoints. Write $\nu(S)$
for the largest size of a matching in $H[S]$. Pairing its endpoints
and taking unmatched points singly uses $|S|-\nu(S)$ parts.
Suppose $S$ is a smallest subset with $|S|-\nu(S)>p(S)$.
It is connected in $H$, since both quantities are additive over
components, the matrix being block diagonal. For every $v\in S$,
\[
 |S|-1-\nu(S\setminus\{v\})\le p(S\setminus\{v\})\le p(S)
 < |S|-\nu(S).
\]
Thus each vertex is missed by some maximum matching of $H[S]$.

We recall the matching argument behind \cite[Theorem~5.1]{Schrijver}.
If a maximum matching missed two vertices, choose such a matching
$M$ and missed vertices $x,y$ minimizing their graph distance.
They cannot be adjacent, since we could add their edge.
An interior vertex $v$ on a shortest path between them is covered
by $M$ by minimality. Take a maximum matching $N$ missing $v$.
The edges belonging to exactly one of $M,N$ form alternating paths
and cycles, since each vertex meets at most one edge of each matching.
On each path the two matchings have equally many edges, for otherwise
exchanging the edges on that path would enlarge one matching.
Exchange along the path starting at $v$. The resulting maximum matching
misses $v$ and still misses at least one of $x,y$, since only the two
ends of the path change their matched status. This contradicts the
choice of distance.

Thus a maximum matching misses exactly one vertex and
$|S|-\nu(S)=(|S|+1)/2\le p(S)$, using oddness and $|S|\le2p(S)$.
This contradiction gives the desired partition with at most
$p(X)\le d+1$ parts.
\end{proof}

\subsection{Equality for a positive semidefinite matrix}
\begin{proposition}\label{prop:finite-psd}
Let $S$ be nonempty, with $H[S]$ triangle-free and $K_S$ positive
semidefinite. If $|S|=2p(S)-1$, then $H[S]$ is a single vertex,
a path on three vertices, or a cycle on five vertices.
In particular, $|S|\le 2p(S)-2$ when $p(S)\ge4$.
\end{proposition}
\begin{proof}
Put $p=p(S)$. Lemma~\ref{lem:finite-order} applied to each connected
component shows that $H[S]$ is connected, since $K_S$ is block
diagonal over the components and the positive inertias add.
For $p=1$ there is just one vertex. For $p=2$ the only connected
triangle-free graph on three vertices is the path.

Suppose $p\ge3$ and realize $K_S$ as the Gram matrix of unit vectors
$u_i$ spanning $\R^p$. Fix any $v\in S$. Project the other vectors
orthogonally onto $u_v^\perp$ and normalize them to unit length.
Writing $K=K_S$, their Gram matrix $G$ has entries
\[
 G_{ij}=\frac{K_{ij}-K_{iv}K_{jv}}
 {\sqrt{1-K_{iv}^2}\sqrt{1-K_{jv}^2}}\qquad(i,j\ne v).
\]
The denominators are positive since distinct points have $K_{iv}<1$
for $i\ne v$. These vectors span $u_v^\perp$, so $G$ has order
$2(p-1)$ and rank $p-1$.

Put $W=G-I$. The positive edges of $W$ are exactly the edges of
$H[S\setminus\{v\}]$, since two neighbors of $v$ cannot be adjacent.
The negative edges are exactly all pairs of neighbors of $v$.
Thus any nonzero triangle product is negative. Indeed, three positive
edges are impossible, and two negative edges force the third to be
negative as well. Consequently $\operatorname{tr}(W^3)\le0$.

Write $q=p-1$. The eigenvalues of $W$ consist of $q$ copies of $-1$
and $q$ numbers $\lambda_i>-1$ with sum $q$, since $\operatorname{tr}W=0$.
Hence
\[
 0\ge\operatorname{tr}(W^3)
   =\sum_{i=1}^q(\lambda_i-1)^2(\lambda_i+2)\ge0.
\]
All $\lambda_i$ equal one, giving $W^2=I$ for every choice of $v$.

Consider a path $j,u,\ell$ of length two in $H[S]$. Every vertex $v$
outside it must be adjacent to $j$ or $\ell$. Otherwise projecting away
$v$ gives two nonnegative rows of $W$ indexed by $j,\ell$, both
positive in column $u$, contradicting $(W^2)_{j\ell}=0$. In particular
$u$ cannot have a third neighbor, since triangle-freeness would force
that neighbor to miss both $j$ and $\ell$. The maximum degree is thus
at most two.

The connected graph is now a path or a cycle on at least five vertices.
A path is impossible by taking the first three vertices and the last
vertex. A cycle on at least six vertices is impossible by taking three
consecutive vertices and the fifth vertex in the same cyclic order.
This leaves the five-cycle.
\end{proof}

All three graphs occur. A singleton gives the first. The unit vectors
$e_1,e_2,(e_1+e_2)/\sqrt2$ have diameter $\sqrt2$, so their matrix is
their Gram matrix and the short graph is the three-vertex path. For
the regular pentagon of circumradius $R$ the diameter $D$ satisfies
$D^2>2R^2$. With the center at the origin the matrix is $2/D^2$ times
the planar Gram matrix plus $(1-2R^2/D^2)$ times the all-ones matrix.
It is positive semidefinite of rank three, and the short graph is
the five-cycle.

\section{The exact size in dimension four}\label{sec:four}

We can improve the bound $2d+1$ for the class without exceptions
when $d=4$. This settles the four-dimensional part of
Yi's Question~7.1 \cite{Yi}. Points in this section are distinct.

\begin{theorem}\label{thm:four}
A set in $\R^4$ of finite positive diameter in which every triple
contains a diametral pair has at most eight points. This is sharp.
\end{theorem}

It suffices to exclude nine points, since every nine-point subset
still has the original diameter and satisfies the triple condition. We continue to join the pairs at
distance strictly below the diameter, so the graph $H$ has no triangle.
A set of four pairwise nonadjacent vertices in $H$ is called a base.
It is a regular tetrahedron of edge length equal to the diameter.

\subsection{Coordinates relative to a base}
Rescale the diameter to $\sqrt2$. For points $p_i,p_j$ let
$K_{ij}=1-\|p_i-p_j\|^2/2$ as in Section~\ref{sec:finite}.
Write the base as
$e_i-\mathbf1/4$ in the three-space $\mathbf1^\perp\subset\R^4$ at
height zero, for $1\le i\le4$. For each exterior point $j$ write
$(x_j,t_j)\in\mathbf1^\perp\times\R$ for its coordinates. Let $g_j$
be the column of $K$ restricted to the four base rows. Put
\[
 q_j=\frac{\sum_i g_{ji}-1}{2},
\]
where $g_{ji}$ denotes entry $i$ of $g_j$. By expanding the squared
distances we obtain
\[
 g_j=x_j+\left(\frac58-\frac{\|x_j\|^2+t_j^2}{2}\right)\mathbf1,
 \qquad q_j=\frac34-\|x_j\|^2-t_j^2,
\]
and, also for $j=k$,
\begin{equation}\label{eq:four}
 K_{jk}=g_j\cdot g_k+t_jt_k-q_jq_k .
\end{equation}
The entries of $g_j$ belong to $[0,1)$, and its support is the
neighborhood of $j$ in the base.

If $q_j\le0$, then $\|g_j\|^2<1$, so $|t_j|>|q_j|$.
In particular, if $q_j<0$, any exterior point $k$ diametral to $j$
must satisfy $t_jt_k<0$. Indeed, for $q_k\le0$ this follows by the
strict bounds on both heights, and for $q_k>0$ it follows from
$q_j q_k<0$ in \eqref{eq:four}.

If $q_j>0$, put $h_j=g_j/q_j$. The sum of any three coordinates
of $h_j$ exceeds two. For two diametral exterior points with
$q_j,q_k>0$ and $t_jt_k\ge0$, we have $h_j\cdot h_k\le1$.
The second smallest entry of $h_j$ must be less than $1/2$, since
otherwise the three coordinates of $h_k$ outside a smallest position
of $h_j$ would already give a product greater than one. Dropping
the largest entry of $h_j$ now shows that its two largest entries
both exceed one. The same holds for $h_k$. The two pairs of large
positions are disjoint. In particular three pairwise diametral
points with positive $q$ cannot lie on the same closed side of
the base.

\begin{lemma}\label{lem:four-bases}
Any two bases intersect in at least two points.
\end{lemma}
\begin{proof}
This is the four-dimensional case of the intersection property
of Kupavskii and Polyanskii \cite{KP}. Here is a direct verification.

First suppose the bases are disjoint. The four points of the second
base have sum of squared distances to their own centroid equal to
three. Their sum of squared distances to the first centroid is at
least three, so $\sum_j q_j\le0$. If all $q_j=0$, all heights are
nonzero and every pair must have opposite signs, an impossibility.
Otherwise one $q_j$ is negative and the other three heights are
strictly on the opposite side. For any pair of these three,
\eqref{eq:four} gives $q_iq_k>0$ and neither can have negative $q$.
The large-position argument above is a contradiction.

If the two bases intersect in one point, the three exterior columns
from the second base all vanish on the common row. Two of the three
heights have product at least zero. Neither corresponding $q$ is
negative. If one is zero, \eqref{eq:four} forces the two columns to
have disjoint supports. Each has at least two positive entries because
its sum is at least one. This is impossible in three positions.
If both $q$ are positive, we again need four positions, by the
large-position argument.
\end{proof}

\subsection{The short graphs on nine vertices}
There is a base. Otherwise every vertex has degree at most three
because its neighbors are independent. The degree sum is even, so
some vertex has degree at most two. Among its at least six nonneighbors
other than itself there are three independent vertices. Indeed in a
triangle-free graph on six vertices either some vertex has three
neighbors or it has three nonneighbors, two of which must be
nonadjacent. Adjoining the original vertex gives a base.

No five vertices are independent. Otherwise use those five points
for the rows defining the columns $g_j$. The points form a full
regular simplex. The same expansion with $e_i-\mathbf1/5$ gives
\[
 K_{jk}=g_j\cdot g_k-
 \frac{(\sum_i g_{ji}-1)(\sum_i g_{ki}-1)}5 .
\]
The diagonal identity gives $\|g_j\|^2\ge1$, so each sum exceeds one.
Every two exterior points thus have a common neighbor in the simplex.
Triangle-freeness makes the four exterior points independent, giving
a base disjoint from a base in the simplex, contrary to
Lemma~\ref{lem:four-bases}.

The following small enumeration leaves two cases. We give the
entire procedure, with a reproduction in \texttt{tetrahedra.py}.
\begin{enumerate}
\item Fix a base indexed from zero through three. Encode the five
exterior neighborhoods in it by the sums of $2^i$ over their indices.
Loop over nondecreasing five-tuples from $1,\ldots,15$ with repetition.
Zero is excluded by the preceding paragraph. Keep a tuple if it is
lexicographically least among the sorted tuples obtained by permuting
the four indices.
\item For each tuple take all subsets of the exterior pairs whose
masks are disjoint as the exterior edges. Pairs with intersecting masks
cannot be edges. This gives $10{,}117$ choices before further tests.
\item Discard any graph containing a triangle or an independent
five-set, or two independent four-sets meeting in fewer than two
vertices. This leaves $24$ choices.
\item For each surviving graph run through \emph{all} its bases.
In $23$ choices some base has two exterior vertices whose supports
are distinct singletons and the other three exterior vertices are
independent. In the remaining choice a base has one exterior vertex
adjacent to the whole base, called the tip. The other four exterior
vertices each have support of size two and induce two disjoint edges.
\end{enumerate}
Permuting the exterior vertices only sorts the masks, with all
choices of edges between equal-mask classes included. Thus no
isomorphism test or geometric approximation enters the enumeration.

In the first case both singleton columns have negative $q$ and
disjoint supports. Their heights have the same sign, since opposite
signs would give a negative entry of $K$ by \eqref{eq:four}.
The two vertices are adjacent. Each of the remaining three vertices
is diametral to at least one of these two, by triangle-freeness.
Their heights are all strictly on the opposite side. They are pairwise
diametral, so all three have positive $q$, which we have excluded.

\subsection{Excluding the last graph}
Subscript the tip by $0$ and call the four other exterior vertices
the rim. The tip and any rim vertex have a common neighbor in the base.
Thus for every rim vertex $j$,
\begin{equation}\label{eq:tip}
 q_0q_j-t_0t_j=g_0\cdot g_j>0 .
\end{equation}
Write $B_{jk}=q_jq_k-t_jt_k$. Within each of the two rim edges
$B_{jk}<0$ because the two supports are disjoint. Between the edges
$B_{jk}\ge0$ because the points are diametral.

If $|t_0|>|q_0|$, set $\rho=q_0/t_0$ and write
\[
 r_j=\frac{q_j-\rho t_j}{\sqrt{1-\rho^2}},\qquad
 u_j=\frac{t_j-\rho q_j}{\sqrt{1-\rho^2}} .
\]
Then $B_{jk}=r_jr_k-u_ju_k$, and \eqref{eq:tip} forces all $u_j$
to have the same strict sign. The ratios $r_j/u_j$ have products
at least one between edges and less than one within edges.
They all have the same sign, so multiplying two disjoint cross
inequalities contradicts the two within-edge inequalities.

If $|t_0|=|q_0|$, both are nonzero by \eqref{eq:tip}. Reverse the
height axis if necessary so $t_0=q_0$. All $q_j-t_j$ have the same
strict sign. Put $z_j=(q_j+t_j)/(q_j-t_j)$. The sign of $B_{jk}$
is that of $z_j+z_k$. The sum of the four $z_j$ is negative by the
two edges and nonnegative by the cross pairs, again impossible.

It remains that $|t_0|<|q_0|$. Then $q_0>0$. Choose $t_0\ge0$ and
use the displayed transformation with $\rho=t_0/q_0$. Now every
$r_j>0$. The ratios $u_j/r_j$ have products greater than one within
edges and at most one between them. Consequently their signs agree
within each edge and differ between the two edges, by multiplication
as before. On the positive edge we have $t_j>0$ at both endpoints,
since $t_j=(u_j+\rho r_j)/\sqrt{1-\rho^2}$. By \eqref{eq:tip}
each endpoint satisfies
\[
 \sum_i g_{ji}\left(1-\frac{2g_{0i}}{q_0}\right)\ge1 .
\]
Each column has just two nonzero entries, both below one, and each
coefficient is at most one. Thus both coefficients on that support
are strictly positive. The two supports partition the four positions,
but the sum of all four coefficients is $-2/q_0<0$.
This excludes the last graph and proves the upper bound.
\hfill$\square$

\paragraph{Sharpness in dimension four.}
We recall Yi's construction \cite[Proposition~5.1]{Yi}.
Take two orthogonal planes through the origin in \(\mathbb R^4\).
In the first plane take a regular pentagon centered at the origin, with
diagonals of length one. Its circumradius is
\(R=1/(2\sin(2\pi/5))<1/\sqrt2\).
In the second plane draw the circle centered at the origin of radius
\(\sqrt{1-R^2}\). Take the endpoints of a chord of length one
and the midpoint of its shorter circular arc. The two remaining
distances among these three points are less than one, and every
distance between the two planes' chosen points equals one by
orthogonality. Every triple from the pentagon contains a diagonal.
Thus the eight points have diameter one and every triple contains
a diametral pair.

\section{Reduction to points with several diameter neighbors}\label{sec:branch}
L\'opez-Campos and Oliveros \cite[Lemma 1]{LO} show that intersecting
a compact set with the boundary of a constant-width completion
preserves its Borsuk number. This retains all the endpoints of
diameter chords. We give a reduction that can also discard endpoints
having just one diameter neighbor when testing the $d+1$ bound.
It does not require choosing a completion. Our argument adapts
the coloring method of Aarts, Fokkink and Vermeer
\cite[Theorem 2]{AFV} for fixed-point-free involutions.

For a compact $X\subset\R^d$ and a threshold $D>0$ write $b_D(X)$
for the minimum number of pieces of diameter strictly less than $D$,
with $b_D(\varnothing)=0$. Throughout this section $\diam X\le D$.
A finite cover may be used in place of a partition, and its members
may be taken compact by taking closures in $X$. More generally let
$b_{s,D}(X)$ be the least number of indexed sets of diameter below
$D$ covering every point at least $s$ times, with repetitions allowed.
Thus $b_{1,D}(X)=b_D(X)$. Call $x,y$ neighbors if $\|x-y\|=D$.
Define
\[
 E=\overline{\{x\in X:x\text{ has at least two distinct neighbors in }X\}} .
\]

\begin{theorem}\label{thm:branch}
For all integers $d,s\ge1$,
\[
 b_{s,D}(E)\le b_{s,D}(X)\le\max\{2s+d-1,b_{s,D}(E)\}.
\]
In particular, if $b_D(X)>d+1$, passing to $E$ preserves the exact
number of pieces required.
\end{theorem}

The threshold is held fixed on the smaller set. For an arbitrary
bounded set of diameter $D>0$, first take its closure, which preserves
$b_{s,D}$ by taking the closures of the sets of an $s$-fold cover.
Indeed, among any sequence of points approaching a given limit,
one choice of $s$ indices recurs on a subsequence.
For example, the finite-set criteria of Theorem~\ref{thm:finite}
apply if $E$ is finite and has diameter $D$, even when $X$ is infinite.

\begin{proof}
Restriction gives the first inequality. For the second, rescale to
$D=1$ and assume there is a unit pair. For $F\subseteq X$ let $N(F)$
be the union of the neighbor sets of points of $F$. This is compact
when $F$ is, by projection of the compact set of corresponding pairs.
Put $X'=N(X)$, so $E\subseteq X'$. The map from an oriented chord
direction to its first endpoint in \eqref{eq:contraction} exhibits
$X'$ as a Lipschitz image of a subset of $S^{d-1}$. Thus $X'$ admits
covers by $O(r^{1-d})$ sets of diameter $O(r)$ by radial projection
of a subdivided cube boundary.

Put $m=\max\{2s+d-1,b_{s,1}(E)\}$. We call an indexed family of
$m$ compact sets of diameter below one covering every point of
a compact $H\subseteq X'$ at least $s$ times a cover of $H$,
and take its members in $H$.

\paragraph{Bounding the multiplicity.}
Whenever such a cover $F_1,\ldots,F_m$ of $H$ exists, we may
choose one of multiplicity at most $s+d-1\le m-s$. The empty set
is immediate. Otherwise choose $\epsilon>0$ so small that each
closed $\epsilon$-neighborhood of $F_i$ in $H$ still has diameter
below one. Use the Lipschitz functions
\[
 f_i(x)=(\epsilon-\dist(x,F_i))_+,
\]
with $f_i=0$ for empty pieces. At every $x\in H$ at least $s$ of
the values equal $\epsilon$.

Choose constants $a_i\in(-\epsilon/4,\epsilon/4)$ such that no $d+1$
of the functions $g_i=f_i+a_i$ agree at any point of $H$. Indeed,
for fixed distinct indices $i_0,\ldots,i_d$, a tie requires
\[
 (a_{i_j}-a_{i_0})_{j=1}^d\in
 \{(f_{i_0}(x)-f_{i_j}(x))_{j=1}^d:x\in H\}.
\]
This Lipschitz image of $H$ has zero $d$-volume by the covering
estimate above. Replacing the selected $d$ constants by their
differences from $a_{i_0}$ is an invertible linear change of
variables. Thus the exceptional choices have measure zero, and
there are only finitely many index selections.

Let $g_{(s)}(x)$ denote the $s$-th largest value. This is a
continuous function, at least $3\epsilon/4$ everywhere. The sets
\[
 C_i=\{x\in H:g_i(x)\ge g_{(s)}(x)\}
\]
are compact and lie in the indicated neighborhoods since
$f_i(x)>0$ on $C_i$. They cover $H$ at least $s$ times and at
most $s+d-1$ times, since at most $d$ values tie at the threshold.

\paragraph{Adding a compact set.}
Suppose $H$ has a cover and $T\subseteq X'\setminus E$ is compact
of diameter below one. Choose the preceding $C_i$ on $H$. The
relatively open sets
\[
 U_i=T\setminus N(C_i)
\]
cover $T$ at least $s$ times. Indeed, each point of $T$ has at most
one neighbor, and that neighbor belongs to at most $m-s$ of the
$C_i$. Shrink the $U_i$ to compact sets $T_i$ still covering $T$
at least $s$ times. For this take all points where the distance
to $T\setminus U_i$ is at least the $s$-th largest of these
distances, using the constant one for an empty complement.
The threshold is continuous and positive. Now $C_i\cup T_i$ is
compact and contains no unit pair, so these unions give a cover
of $H\cup T$.

Start with a cover of $E$, padding with empty sets as needed.
Slightly enlarge each member to a closed neighborhood in $X'$ of
diameter below one. These $m$ sets cover some compact neighborhood
$H$ of $E$ in $X'$ at least $s$ times, by taking the same small
radius for all neighborhoods. If $E$ is empty start with $H$
empty. The compact set $X'\setminus\operatorname{int}_{X'}H$ is
disjoint from $E$ and is a union of finitely many compact sets
of diameter below one. Add these successively by the preceding
argument, obtaining a cover of $X'$. Finally enlarge the pieces
slightly in $X$ in the same way to cover a compact neighborhood
of $X'$ at least $s$ times. The compact remainder outside its
relative interior contains no endpoint of a unit pair. Adding it
to every piece therefore preserves the strict diameter bounds.
\end{proof}

\begin{corollary}\label{cor:core}
Every compact counterexample to the $d+1$ bound contains a compact
subset with the same Borsuk number and the same diameter in which
points with at least two diameter neighbors are dense.
\end{corollary}
\begin{proof}
Take a compact subset minimal under inclusion among those retaining
the same $b_D$, using the original diameter $D$. Such a subset
exists by the chain form of Zorn's lemma. Indeed, if the intersection
of a descending chain were covered by fewer compact pieces of diameter
below $D$, slightly enlarging these to open sets would cover a member
of the chain by compactness, a contradiction. The minimal set has
diameter $D$, and Theorem~\ref{thm:branch} forces it to equal its
own $E$.
\end{proof}

\begin{corollary}\label{cor:branch-width}
If $X$ is a convex body of constant width $D$ in $\R^d$, then
\[
 b_{s,D}(X)=\max\{2s+d-1,b_{s,D}(E)\}.
\]
\end{corollary}
\begin{proof}
We recall the lower bound of Hujter and L\'angi
\cite[Theorem 4]{HL}. A pair of opposite support planes perpendicular
to $u\in S^{d-1}$ are distance $D$ apart. Since $\diam X=D$,
the two support points are unique and differ by $Du$. They depend
continuously on $u$ by compactness and uniqueness. Thus pulling
back a compact $s$-fold cover along the positive support point
gives a closed $s$-fold cover of $S^{d-1}$ with no antipodal pair
in any member. If necessary pad to at least $d-1$ members.
By Borsuk--Ulam (the odd map argument from Section~\ref{sec:trace} in dimension $d-1$) the distances to the first $d-1$ members agree
at some antipodal pair, using a constant for empty members.
Neither point can then belong to any of those members. The pair
requires at least $2s$ further members, giving the lower bound.
The rest follows from Theorem~\ref{thm:branch}.
\end{proof}

\section{Several neighbors at once}\label{sec:strata}
Keep the conventions of Section~\ref{sec:branch}. Let $F\subseteq X$
be closed. For $k\ge1$ write $S_k$ for the set of ordered tuples
$(y_1,\ldots,y_k)$ of distinct neighbors of a common point
$x\in X\setminus F$. We allow $x$ to have other neighbors.
Say that a set admits $q$ parameters if it is covered by countably
many Lipschitz images of bounded subsets of $\R^q$, allowing $q=0$.

\begin{theorem}\label{thm:strata}
Suppose every $x\in X\setminus F$ has at most $p$ neighbors.
If $S_k$ admits $q_k$ parameters whenever nonempty, then
\[
 b_{s,D}(X)\le
 \max\bigl(\{s,b_{s,D}(F)\}\cup
 \{(k+1)s+q_k:1\le k\le p,\ S_k\ne\varnothing\}\bigr).
\]
\end{theorem}

\begin{proof}
Write $m$ for the right side. As in Theorem~\ref{thm:branch}, start
with $m$ compact classes covering $F$ at least $s$ times, pad with
empty classes if necessary, and enlarge slightly to cover a compact
neighborhood of $F$ in $X$ with the same multiplicity requirement.
The remaining points can be covered by finitely many compact sets
$T\subseteq X\setminus F$ of diameter below $D$, by compactness
of the complement of the interior of this neighborhood.
Starting with $F=\varnothing$ is allowed.

Suppose we have already covered a compact $H$ and wish to add such
a $T$. Use the functions $f_i$ on $H$ from Theorem~\ref{thm:branch},
with the original threshold $D$ and with $H\subseteq X$ in place of $H\subseteq X'$. We can choose continuous $g_i$
arbitrarily close to $f_i$ so that the following property holds.
For every tuple in $S_k\cap H^k$, if $t_j$ scores tie at the
$s$-th largest value at $y_j$, then
\begin{equation}\label{eq:score-ties}
 \sum_{j=1}^k(t_j-1)\le q_k.
\end{equation}
The compact winner classes $C_i=\{g_i\ge g_{(s)}\}$ on $H$ still
have diameter below $D$ when the perturbations are smaller than
$\epsilon/4$. At most $s+t_j-1$ of them contain $y_j$. Hence for
$x\in T$ whose neighbors in $H$ are exactly $y_1,\ldots,y_k$,
at most $ks+q_k\le m-s$ classes meet its neighbor set. The conclusion
is immediate for $k=0$. The same compact shrinking of
$T\setminus N(C_i)$ as before adds $T$ while preserving all $s$
coverings.

To prove \eqref{eq:score-ties}, perturb each score by a polynomial of degree at most
$p-1$ in the ambient coordinates, taking $p\ge1$ without loss.
At any $k$ distinct points the evaluation map onto $\R^k$ is
surjective. Indeed, for each point one may multiply $k-1$ affine
functions, each zero at one of the other points and one at the
chosen point. Thus for any prescribed groups of $t_j$ indices at
the respective points, equality within each group imposes
$L=\sum_j(t_j-1)$ independent affine equations on the coefficients,
even if groups at different points overlap.

Let $P$ be the total number of coefficients. If $L>q_k$, solve for
$L$ coefficients using a nonzero minor. Restrict the absolute value
of this minor to be at least $1/n$ and the remaining coefficients
to $[-n,n]$. On each parametrizing set for the tuples, restricted
to tuples in $H^k$, the solutions are Lipschitz functions of the
parameters and the $P-L$ free coefficients, by the determinant
formula and the Lipschitz property of $f_i$. As $q_k+P-L<P$, this
image has zero $P$-volume by subdivision into small cubes. Take the
countable union over positive integers $n$, minors, charts, groups
and $k$. Outside this null set the desired bound holds.
\end{proof}

\begin{corollary}\label{cor:independent}
Suppose that for each $x\in X\setminus F$ the vectors $x-y$ over
all its neighbors $y$ are linearly independent. Suppose also that
at least one of the following holds.
\begin{enumerate}
\item $X$ is semialgebraic, that is, given by a finite Boolean
combination of polynomial sign conditions.
\item There exists $\rho>0$ such that any two distinct points of
$X$ with a common neighbor are at distance at least $\rho$.
\end{enumerate}
Then
\[
 b_{s,D}(X)\le\max\{b_{s,D}(F),(d+1)s\}.
\]
In particular under either assumption, if every point has at most
two neighbors then $b_D(X)\le d+1$.
\end{corollary}

\begin{proof}
Each $x\in X\setminus F$ has at most $d$ neighbors in $X$.
Two distinct incident vectors of length $D$ are independent since
opposite vectors would give a distance $2D$.

\paragraph{Semialgebraic sets.}
Consider all $(x,y_1,\ldots,y_k)\in X^{k+1}$ with distinct $y_j$
and $\|x-y_j\|=D$. Include centers in $F$ for now.
This set is covered by countably many embedded real analytic
charts on each of which projection to $x$ has constant rank.

Here are details of the chart assertion. Separate the finitely
many sign patterns, treating strict inequalities as open
restrictions. In a connected analytic coordinate domain, if any
remaining equality $f=0$ is nontrivial, each of its zeros lies on
a regular analytic hypersurface of the form
$\partial^\alpha f=0$, $\nabla\partial^\alpha f\ne0$.
Indeed, take a nonzero derivative of least order there and
discard one differentiation. Such a derivative exists by
analyticity and connectedness. By the analytic implicit function
theorem and second countability these hypersurfaces admit
countably many charts. Restrict all original conditions to them
and proceed in lower dimension. If all equalities are identically
satisfied, take the open locus where projection has its maximum
rank. At lower ranks a nontrivial maximal minor vanishes, so
the same dimension reduction applies, recomputing the rank in
the new charts. Rank zero needs no further subdivision.
This proves the assertion by induction.

At a tuple with $x\notin F$ the fiber over $x$ is finite.
The constant rank theorem thus forces the chart dimension to equal
the rank at that tuple. For any curve in the chart with center
coordinate $x(t)$ passing through $x$ at time zero, each
$\|x(t)-y_j\|^2$ with $y_j$ held fixed has a maximum there.
Consequently $x'(0)$ is perpendicular to all $x-y_j$. The rank
is at most $d-k$. Restricting the charts to countably many compact
coordinate cubes and projecting to the $y_j$ gives $q_k=d-k$ in
Theorem~\ref{thm:strata}. Indeed $(k+1)s+d-k\le(d+1)s$.

\paragraph{Uniform separation.}
Here we need only \eqref{eq:score-ties} with $q_k=d-k$ in each
addition step. Choose $T$ of diameter below $\min(D,\rho)$.
For each $k$ the tuples $(x,y_1,\ldots,y_k)$ with $x\in T$ and
distinct neighbors $y_j\in H$ form a compact set, since distinct
neighbors are separated by at least $\rho$. Cover it by finitely
many compact patches where each $y_j$ lies in a fixed closed ball
of diameter less than $\rho$, the $k$ balls being pairwise
disjoint. Each projection onto $x$ or a single $y_j$ is injective
on a patch. In fact $x$ determines each $y_j$ by separation and
$y_j$ determines $x$ because $\diam T<\rho$. Thus these projections
are homeomorphisms onto their images.

The set $A$ of centers of any patch admits $d-k$ parameters.
To see this, fix a tuple with incident unit vectors $u_j$ and let
$W$ be their span. There is a constant $c>0$ such that
$\|\operatorname{proj}_W v\|\le c\max_j|u_j\cdot v|$ for all $v$,
by independence. Restrict to a neighborhood where each incident
unit vector differs from its fixed value by less than $1/(2c)$.
For two centers $x,x'$ there, put $v=x'-x$. The incident vectors
at $x$ have nonpositive inner products with $v$, by
$\|x'-y_j\|\le D$, while those at $x'$ have nonnegative inner
products with $v$. Thus $\|\operatorname{proj}_W v\|\le\|v\|/2$.
Projection to $W^\perp$ has a Lipschitz inverse on the restricted
center set. Finitely many such neighborhoods suffice.

On a patch regard the $km$ continuous scores $g_i(y_j(x))$ as
functions on $A$, starting with $g_i=f_i$. Approximate them
uniformly by Lipschitz functions and add arbitrarily small
independent constants. The same null set argument as for \eqref{eq:score-ties},
now with independent constants at the different positions and
$d-k$ parameters for $x$, excludes every prescribed group of
ties with $L>d-k$. The new values prescribe small continuous
changes on the disjoint compact images of the $y_j$ projections.
Extend each change continuously to $H$ with arbitrarily small
uniform norm. These operations require only the elementary fact
that a continuous function $h$ on a nonempty compact $B$ is
approximated uniformly on $B$ by
$\inf_{z\in B}(h(z)+n\|\cdot-z\|)$ as $n\to\infty$, by uniform
continuity. These approximants are Lipschitz everywhere and may
be clipped to the range $[-\|h\|_\infty,\|h\|_\infty]$.
Approximating successive residuals with error at most half their
norm and summing gives an exact continuous extension of norm
at most $2\|h\|_\infty$.

The absence of each prescribed excessive tie persists under
small uniform changes by compactness of the patch. Processing
the finitely many patches and values of $k$ in turn therefore
gives \eqref{eq:score-ties} throughout the addition step. This completes the proof.
\end{proof}

\clearpage
\part{Projector images and their convex hulls}
\section{Every hyperplane projection of the real projector example}\label{sec:trace}

Let $V$ be the nine-dimensional
space of traceless real symmetric $4\times4$ matrices with inner
product $\langle A,B\rangle=\operatorname{tr}(AB)$. For a nonzero
$D\in V$ let $\pi_D$ denote orthogonal projection onto $D^\perp$
in $V$. Define
\[
 P(q)=qq^{\mathsf T},\qquad
 X_D=\{\pi_D(P(q)-I/4):q\in S^3\},\qquad h_D(q)=q^{\mathsf T}Dq .
\]
Before projection this is the compact example of \cite{OpenAI},
which requires at least eleven parts. The lower bound below adapts
the use of positive and negative matrix parts in that argument.
The extra constraint comes from the lost coordinate $h_D$.

\begin{theorem}\label{thm:trace}
For every nonzero $D\in V$ the compact set $X_D$ has affine
dimension eight and $b(X_D)=9$. The nine parts can be chosen with
diameter bounded by a constant strictly below $\sqrt2$ independent
of $D$.
\end{theorem}

Indeed the centered projectors affinely span $V$, since a traceless
quadratic form constant on the unit sphere vanishes. Squared distances
in the image are
\begin{equation}\label{eq:trace-distance}
 2-2(q\cdot q')^2-\frac{(h_D(q)-h_D(q'))^2}{\|D\|^2}.
\end{equation}
The two normalized sum and difference vectors of two orthonormal
eigenvectors of $D$ are orthogonal with equal height, giving diameter
$\sqrt2$.

\subsection{The lower bound}
We use the elementary fact that a continuous odd map
$S^7\to\R^7$ has a zero. Here is a proof. Otherwise label each vertex
of a sufficiently fine antipodal triangulation of $S^7$ by a signed
coordinate of the map of largest absolute value, breaking ties by the
smallest index. The sign is that of the coordinate. Uniform continuity
and a positive minimum of the norm exclude opposite labels on an edge.
This gives a simplicial map to the boundary of the cross-polytope
with vertices $\pm e_1,\ldots,\pm e_7$, commuting with the antipodal
involution $T$.

For the domain, repeatedly subdivide the boundary of the
eight-dimensional cross-polytope barycentrically and project radially.
These subdivisions have mesh tending to zero, since on each flat
simplex the distance between barycenters of nested faces is at most
$7/8$ of its diameter. The coordinate spheres $S^i$, $0\le i\le7$,
and their two hemispheres are subcomplexes. With coefficients modulo
two, let $C_i$ be the image chain of one hemisphere of $S^i$, summing
its $i$-simplices and counting collapsed images as zero.
Then $C_0$ is one vertex and
$\partial C_i=(1+T)C_{i-1}$ for $i\ge1$, by cancellation of internal
faces. The simplicial map commutes with boundary since a simplex
collapsing by one dimension has two equal surviving facets.
Now $C_7=0$ since the target has dimension six. Starting with $B_7=0$,
we can successively write
\[
 C_i+\partial B_{i+1}=(1+T)B_i,\qquad i=6,5,\ldots,0.
\]
Indeed, applying $1+T$ to the left side gives zero by the previous
identity, and an invariant chain is a sum of antipodal pairs since
no target simplex is fixed. For $i=0$ the left side has an odd
number of vertices and the right side an even number, a contradiction.

Suppose eight sets of strictly smaller diameter cover $X_D$. By
\eqref{eq:trace-distance}, two rays whose images have the same label
satisfy
\[
 2(q\cdot q')^2+(h_D(q)-h_D(q'))^2/\|D\|^2\ge\delta
\]
for some uniform $\delta>0$. Fix a label for each ray, without any
continuity requirement.

On the unit sphere $S^7$ of $V\cap D^\perp$, write
$A=A_+-A_-$ for the spectral positive and negative parts.
They have the same strictly positive trace $s$. The matrices
$Q_\pm(A)=A_\pm/s$ are continuous, since
$A_\pm=((A^2)^{1/2}\pm A)/2$. They have orthogonal ranges and
$\langle D,Q_\pm(A)\rangle$ has the same value $h(A)$ for both.

Each $Q=Q_\pm(A)$ is a finite convex combination of projectors $P(q)$
with $h_D(q)=h(A)$. Indeed if $Q$ has rank $r\ge2$, the symmetric
forms supported on its range have dimension $r(r+1)/2>2$. Choose
a nonzero such form with trace and inner product against $D$ both zero.
Perturb $Q$ in both directions along it to the ends of the positive
semidefinite interval. Both ends have smaller rank, and induction
gives the claimed combination.

Take a finite antipodal net on $S^7$ with a continuous partition of unity
supported in small balls about its nodes and interchanged at antipodes.
For example, normalize the positive parts of the common ball radius
minus the distances to the nodes. At each node take the two finite
probability distributions of rays just obtained, swapping them at
the opposite node. Mix them with the partition weights at $A$. The
two vectors of label probabilities vary continuously and interchange
under $A\mapsto-A$. Their difference lies in the seven-dimensional
zero-sum space. By the odd map fact they coincide somewhere.

There, draw one independent ray from each mixture. The probability
of equal labels is at least $1/8$ by Cauchy--Schwarz. Yet the expected
squared inner product is $\operatorname{tr}(M_+M_-)$, where $M_\pm$
are the corresponding mixtures of the matrices $Q_\pm$ at the nodes.
As the ball radius tends to zero, this tends uniformly to zero since
$M_\pm-Q_\pm(A)$ tend uniformly to zero and $Q_+(A)Q_-(A)=0$.
The height difference also tends uniformly to zero by continuity of
$h$. This contradicts the lower bound $\delta/8$ on the expected
distance deficit.

\subsection{Two pole regions}
We give a proof of the upper bound from \cite{PullProj} using
two polar regions and six sectors with one spare label. Related
sector constructions for sections at fixed height occur in
\cite{Tor}. Here one compact cover must work across all heights.
The diameter criterion in \eqref{eq:trace-distance} depends on
the height function only through equality of heights. After an orthogonal change of basis and an
affine rescaling of height we may therefore use
$\operatorname{diag}(0,1,l,u)$ with $0\le l\le u\le1$.
Write $q=(\xi,\eta,z)$ with $z\in\R^2$. Choose $\xi\ge0$ by
projective sign, allowing both choices if $\xi=0$. Use two closed
sheets distinguished by $\eta\ge0$ and $\eta\le0$, including the
common boundary in both. For $z\ne0$ write
\[
 z=\|z\|(\cos\theta,\sin\theta),\qquad
 f(\theta)=l\cos^2\theta+u\sin^2\theta,\qquad
 h=\eta^2+\|z\|^2 f(\theta).
\]
Put
\[
 A=\xi/\|z\|,\qquad B=|\eta|/\|z\|,\qquad s=A^2+B^2.
\]
Then
\[
 B^2=h(1+s)-f(\theta),\qquad
 A^2=(1-h)(1+s)+f(\theta)-1.
\]
For two such points the inner product divided by $\|z\|\|z'\|$
is $AA'\pm BB'+\cos(\theta-\theta')$, with the plus sign on a
common sheet and the minus sign on opposite sheets.

Set $T=7/6$. Give each sheet its own pole label for
$\xi^2+\eta^2\ge T\|z\|^2$. We check that at equal heights
two points of the same pole label have positive product. If one
has $z=0$ and $0<h<1$, both $\xi$ and $|\eta|$ are positive there
and the other point has at least one nonzero entry in these positions.
If one has $z=0$ at $h=0$, both points have $\eta=0$ and their
first coordinates are positive. The case $z=0$ at $h=1$ is analogous
with the roles of $\xi$ and $|\eta|$ interchanged.

For nonzero $z,z'$ assume $T\le s\le s'$, interchanging the points if needed.
Let $\delta=|f(\theta)-f(\theta')|$. We have
\[
 AA'+BB'\ge\sqrt{s(s-\delta)} .
\]
Indeed, if $f(\theta')\ge f(\theta)$ then
$(A')^2\ge A^2+\delta$ and $(B')^2\ge B^2-\delta$.
If $B^2\le\delta$ the first term alone suffices. On
$\delta\le w=B^2\le s$ the sum is bounded below by
\[
 \sqrt{(s-w)(s-w+\delta)}+\sqrt{w(w-\delta)}.
\]
This function is concave, as follows by twice differentiating in the
interior, and both endpoint values equal $\sqrt{s(s-\delta)}$.
If $f(\theta')<f(\theta)$ interchange the roles of $A,B$ in this
argument. Finally $\delta\le|\sin(\theta-\theta')|$ by the difference
of two squared sines. Thus, with $v=|\sin(\theta-\theta')|$,
\[
 s(s-\delta)-\cos^2(\theta-\theta')
 \ge (v-s/2)^2+3s^2/4-1>0 .
\]
This proves the pole assertion.

\subsection{Six sectors and one spare label}
On the region $\xi^2+\eta^2\le T\|z\|^2$ we have
$z\ne0$ and $s\le T$. Use the six closed sectors of angular width
$\pi/3$ centered at $j\pi/3$, with $j$ taken modulo six.
Write $P_j$ and $M_j$ for the pieces in sector $j$ on the sheets
$\eta\ge0$ and $\eta\le0$, respectively. Two points in a single
piece have positive inner product since their angles differ by at
most $\pi/3$. At low heights we shall combine $P_j$ with $M_j$,
and at high heights with $M_{j+3}$. A ninth label will allow the
changes to be made one pair of opposite sectors at a time.

\paragraph{Choosing the switch heights.}
Put $L=1+T$ and $a=T/2=7/12$. Fix a sector $[\theta_0,\theta_1]$ and put
\[
 m=\frac{f(\theta_0)+f(\theta_1)}2,\qquad
 H=\frac{a+m}{L}.
\]
Opposite sectors use the same $H$. For two angles $\theta,\theta'$
in the sector write
\[
 x=f(\theta),\quad y=f(\theta'),\quad U=m-x,\quad V=m-y,\quad
 \Delta=|\theta-\theta'|,\quad E=\pi/3-\Delta.
\]
Then
\[
 |U|,|V|\le3/8,\qquad |U+V|\le E.
\]
Indeed, on the sector centered at zero the values of $\sin^2\theta$
range from zero to $1/4$ and the two endpoint values are $1/4$.
On each of the next two sectors the function is monotone with endpoint
values $1/4$ and $1$ in some order. The same bounds repeat after a
half-turn. The second inequality follows from $|f'|\le1$ by comparing
the smaller angle to the left endpoint and the larger to the right.

Suppose $0\le s,s'\le T$ and
\[
 B^2=h(1+s)-x,\qquad A^2=s-B^2,
\]
with $A,B\ge0$ and analogous equations for $A',B'$ using $s',y$.
We claim that
\[
 \begin{aligned}
 BB'-AA'&<\cos\Delta &&(h\le H),\\
 AA'-BB'&<\cos\Delta &&(h\ge H).
 \end{aligned}
\]
The second estimate follows from the first by replacing $h,f$ by
$1-h,1-f$ and interchanging $A,B$. Indeed $m,H$ then become
$1-m,1-H$, and the angular bounds are unchanged.

For the first estimate we may assume $0<h\le H<1$, since $h=0$
forces $B=B'=0$. At fixed $h,x$ the admissible values of $A$ form
a closed interval, and
\[
 B=\sqrt{\alpha A^2+c},\qquad
 \alpha=\frac{h}{1-h},\qquad c=\frac{h-x}{1-h}.
\]
For fixed $A',B'$, if $c\ge0$ then $BB'-AA'$ is convex in $A$.
If $c<0$, wherever $BB'-AA'>0$ its derivative is strictly positive,
since $\alpha A/B>B/A$ and $B'B/A>A'$. Hence a positive maximum
can be taken at $A=0$ or $s=T$. With $A=0$ the expression is
nondecreasing in $s'$. Optimizing the second variable as well,
we need only examine $s=s'=T$ and $A=0,\ s'=T$, up to interchange.

For $s=s'=T$, increasing $h$ to $H$ increases the expression
and leaves all squared lengths nonnegative since $a>\max\{|U|,|V|\}$.
The resulting bound is
\[
 \sqrt{(a+U)(a+V)}-\sqrt{(a-U)(a-V)} .
\]
This is at most $3/4$ by monotonicity in $U,V$. If positive, it is
also at most $4E/3$. Indeed, rationalizing gives numerator $2a(U+V)$,
and the sum of the two square roots in the denominator is at least
$2\sqrt{a^2-(3/8)^2}>3a/2$. To see the lower bound, minimize in
each variable separately by concavity, reducing to the four corners.
For $\Delta\le7/10$ use $\cos\Delta\ge1-\Delta^2/2>3/4$.
Otherwise $4E/3<1/2\le\cos\Delta$.

For $A=0,\ s'=T$, the square of $BB'$ is at most $F(a+V)$, where
\[
 F=\frac{H-x}{1-H}=\frac{a-Tm+LU}{1+a-m}
    \le\frac{a+U}{1+a-U}\le\frac{23}{29}<\frac45 .
\]
Indeed, $(h-x)/(1-h)$ increases in $h$, and the middle fraction
decreases in $m$ for fixed $U$ because its derivative has numerator
$L(U-a)<0$. Use $m\ge U$ to obtain the first inequality.
Moreover
\[
 F(a-U)\le\frac{a^2-U^2}{1+a-U}<\frac14,
 \qquad
 1+a-U-4(a^2-U^2)=4(U-1/8)^2+\frac{23}{144}.
\]
Consequently $F(a+V)<1/4+4E/5$.
For $\Delta\le2/5$ the direct estimate
$F(a+V)<(4/5)(23/24)<\cos^2\Delta$ suffices.
Otherwise $0\le E<13/20$, so
\[
 \cos^2\Delta-\tfrac14
 =\sin(\pi/3+\Delta)\sin E
 \ge\frac{\sqrt3}{2}(1-E^2/6)E
 \ge\frac45 E.
\]
This proves the claimed strict bounds.

\paragraph{Exchanging the labels.}
For sector $j$ write $H_j$ for the switch height just obtained.
At equal heights $h\le H_j$, points of $P_j$ and $M_j$ have positive
product by the first bound. For $P_j$ and $M_{j+3}$ bring the angle
of the second point back to sector $j$ by subtracting $\pi$.
This leaves $f$ unchanged and negates the angular term of the product.
The second bound therefore gives strictly negative product at equal
heights $h\ge H_j$. Both tests hold at the switch height. By compactness
the first conclusion still holds up to $H_j+\varepsilon$ and the
second from $H_j-\varepsilon$ for some $\varepsilon>0$ common to
all six sectors and all $0\le l\le u\le1$. Indeed, include $l,u$ as
parameters in the compact set of equal-height pairs in the relevant
sectors. On the closed subset violating the first sign condition,
$h-H_j$ is strictly positive, and on that violating the second,
$H_j-h$ is strictly positive. Each nonempty such subset thus gives a
positive minimum. Take $\varepsilon$ below these minima and below $1/4$.

Initially label $P_j\cup M_j$ by $j$ and leave the ninth label empty.
For $j=0,1,2$ exchange the labels on $M_j$ and $M_{j+3}$ near
$H_j=H_{j+3}$. First move $M_j$ to the spare label, then $M_{j+3}$
to label $j$, then $M_j$ to label $j+3$. The endpoint averages
are $l+(u-l)/4$ for sector zero and $l+5(u-l)/8$ for sectors one
and two. Thus $H_0\le H_1=H_2$. Number the moves from $1$ to $9$
in the order described and perform move $k$ at height
\[
 H_{\lfloor(k-1)/3\rfloor}+(k-5)\varepsilon/5 .
\]
These heights increase strictly and lie in the required overlap
intervals inside $(0,1)$, since $7/26\le H_j\le19/26$.
At each move include both prescriptions. Each affected label changes
by inclusion, so at the transition its union of old and new points
still excludes orthogonal pairs of equal height.

Each label now describes a finite union of closed subsets of $S^3$
restricted to closed height intervals. Their images in $X_D$ are
compact and cover $X_D$. None contains a diameter pair by
\eqref{eq:trace-distance}, so each has diameter strictly smaller
than $\sqrt2$. In fact the diameter gap is uniform over all directions.
In this eigenbasis the original projection is the one perpendicular
to
\[
 \operatorname{diag}(0,1,l,u)-\tfrac{1+l+u}{4}I.
\]
This matrix never vanishes, so the projected distance depends
continuously on the two points and on $l,u$. The prescribed heights
are continuous in $l,u$, hence pairs sharing any fixed label form a
closed subset of the compact parameter space
$S^3\times S^3\times\{(l,u):0\le l\le u\le1\}$. The maximum distance
on the union of these nine subsets is strictly below $\sqrt2$.
This completes the proof of Theorem~\ref{thm:trace}.
\hfill$\square$

\section{Projector sets and their constant-width completions}\label{sec:complex}
\subsection{A lower bound with several lost coordinates}
The lower bound works in arbitrary matrix size. In the complex
case the same argument allows a second lost direction.

\begin{proposition}\label{prop:trace-general}
Let $V$ be the real Euclidean space of traceless self-adjoint
$k\times k$ matrices over $\mathbb F=\R$ or $\mathbb C$, $k\ge2$,
with inner product $\operatorname{tr}(AB)$. Take a subspace $W$ of
codimension $c\le\dim_{\R}\mathbb F$ in $V$, and write $m=\dim W$.
For every linear contraction $T$ from $V$ to a Euclidean space
which is isometric on $W$, the set
\[
 Y=\{T(qq^*-I/k):q\in\mathbb F^k,\ \|q\|=1\}
\]
has diameter $\sqrt2$ and $b(Y)\ge m+1$. In particular this holds
for orthogonal projection onto $W$, when $Y$ has affine dimension $m$.
\end{proposition}
\begin{proof}
Write $H$ for orthogonal projection onto $W^\perp$ in $V$, extended
to self-adjoint matrices by $H(I)=0$. With $P_q=qq^*$, we have
\[
 0\le 2-\|T(P_q-P_p)\|^2
 \le 2|q^*p|^2+\|H(P_q)-H(P_p)\|^2.
\]
Indeed, the images under $T$ of $W$ and $W^\perp$ are orthogonal,
since $I-T^*T$ is positive semidefinite and vanishes on $W$.

For every unit $A\in W$ take the two normalized spectral parts
$Q_\pm$ as above. They have equal $H$-values. Each admits a
decomposition into rank-one projectors with that same value,
since on a range of dimension at least two the self-adjoint forms
have real dimension at least $2+\dim_{\R}\mathbb F>1+c$.
Thus in the rank reduction we can preserve trace and all $c$ height
coordinates. Taking one ray from each decomposition gives distance
$\sqrt2$ by orthogonality of the ranges.

Now apply the antipodal net argument above on $S^{m-1}\subset W$.
With $m$ labels the probability difference lies in dimension $m-1$,
so it vanishes somewhere by the same chain argument with $7$
replaced by $m-1$ (immediate when $m=1$). At such a point the
probability of equal labels is at least $1/m$, whereas the expected
right side in the display tends uniformly to zero as before, using
$\operatorname{tr}(P_qP_p)=|q^*p|^2$. This excludes a strict
$m$-cover. The affine span claim follows since a self-adjoint form
constant on the unit sphere is scalar.
\end{proof}

\subsection{One lost coordinate in the complex case}
In the complex case take $k=3$ and let $D$ be any nonzero
traceless Hermitian matrix. Write $\pi_D$ for orthogonal projection
onto $D^\perp$ within the traceless Hermitian matrices.

\begin{theorem}\label{thm:complex}
The set
\[
 Y_D=\{\pi_D(qq^*-I/3):q\in\mathbb C^3,\ \|q\|=1\}
\]
has affine dimension seven and $b(Y_D)=8$.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:trace-general} gives the dimension and lower
bound. Choose an orthonormal eigenbasis of $D$ in order of
nondecreasing eigenvalue. A diameter pair consists of orthogonal rays
of equal height $q^*Dq$.

Write the unit vector, up to common phase, as
\[
 q=(r_1e^{2\pi i\alpha/7},r_2e^{2\pi i\beta/7},r_3),
 \qquad r_j\ge0.
\]
We first cover the phase torus $\R^2/7\mathbb Z^2$ by seven closed
balls of radius $5/3$. A related seven-cell lattice occurs in
Torjusen's treatment of real projector sections \cite{Tor}.
Use the norm
\[
 N(x,y)=\max(|x|,|y|,|x-y|).
\]
Use as centers the lattice generated by $v=(1,3)$ and $w=(3,2)$.
Its determinant has absolute value seven, and it contains
$7\mathbb Z^2$, giving seven centers modulo the periods.
The triangle with vertices $0,v,w$ and its reflection through
$(v+w)/2$ tile the plane by lattice translations. The centroid
$(4/3,5/3)$ has distance $5/3$ from every vertex and the midpoint
of each side has distance $3/2$ from both endpoints. Subdivide
the triangle by joining its centroid to the vertices and side
midpoints. Each small triangle belongs to the ball of its original
vertex by convexity. This proves coverage.

Within one ball choose lifts of the two phase pairs about the same
center. The three numbers $0,\alpha'-\alpha,\beta'-\beta$ have range
at most $10/3$. Consequently the nonzero terms of $q^*q'$ have
arguments in an interval of length at most $20\pi/21<\pi$. They
cannot sum to zero unless the two coordinate supports are disjoint.

Use these seven labels for $r_2^2\le3/5$. Two disjoint nonempty
supports in three coordinates include a singleton. For distinct
eigenvalues, equal height forces that singleton to be the middle
axis. For repeated eigenvalues, both supports must lie in the
two-dimensional eigenspace, so again one ray is the middle axis.
This is excluded by the cutoff. Use the eighth label for
$r_2^2\ge3/5$, where the middle term of $q^*q'$ dominates the
others by Cauchy--Schwarz. All labels are compact images of closed
bounded parameter sets, including the choices at zero coordinates.
Thus each has diameter strictly less than $\sqrt2$.
\end{proof}

\subsection{Two lost coordinates in the complex case}
\begin{theorem}\label{thm:complex-two}
Let $A,B$ be linearly independent traceless Hermitian $3\times3$
matrices. Project the centered complex rank-one projectors
orthogonally onto the common orthogonal complement of $A,B$ in
the traceless Hermitian space. The image has affine dimension
six and Borsuk number seven.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:trace-general} gives the dimension and lower
bound. Write $p(q)=(q^*Aq,q^*Bq)$ for a unit vector $q$.
Diameter pairs are orthogonal rays with equal $p$-values. We will
choose an orthonormal basis such that for each basis vector $u$,
\[
 p(u)\ne p(v)\qquad\text{for every unit }v\in u^\perp.
\]
This suffices, since the seven phase balls in the proof of
Theorem~\ref{thm:complex}, used without a cutoff in this basis,
allow orthogonality only for disjoint supports. One support would
then have to be a singleton.

Start with an eigenbasis of $A$ in nondecreasing order. Suppose
one extreme eigenvalue is simple and the remaining two eigenvectors
can be replaced in their two-dimensional span by an orthonormal pair with
equal $A$-values and distinct $B$-values. This basis works.
The extreme $A$-value is strictly separated from those on its
orthogonal plane. For either new vector the only ray in its
orthogonal plane with the same $A$-value is its partner, which
has a different $B$-value.

If $A$ has simple spectrum, this replacement is possible whenever
$B_{12}$ or $B_{23}$ is nonzero. For the corresponding pair use
$(e_i\pm e^{\mathrm i\theta}e_j)/\sqrt2$ with
$\operatorname{Re}(e^{\mathrm i\theta}B_{ij})\ne0$. If $B$ is diagonal,
the original basis works since the three points $p(e_i)$ are
noncollinear by linear independence of $I,A,B$. The values on
each complementary plane form the segment between the other two
points. The remaining possibility has only $B_{13}$ and its
conjugate nonzero off the diagonal.

If $A$ has a repeated eigenvalue, use eigenvectors of the compression
of $B$ to the repeated plane for the replacement unless this
compression is scalar. In the scalar case the coupling of this
plane to the simple eigenvector is nonzero by linear independence
of $I,A,B$. Rotate the basis in the plane so only one of its two
vectors couples to the simple eigenvector.

In both remaining cases there is a common invariant line and a
two-dimensional block on which $A$ is diagonal with distinct
entries and $B$ has nonzero off-diagonal entry. We may make
invertible affine changes of $p$, since these preserve equality.
Normalize the block of $A$ to $Z=\operatorname{diag}(1,-1)$.
Subtract a linear combination of $I,A$ from $B$ to zero its
block diagonal entries, then change the phase of one basis vector
and rescale $B$ to make its block
$X=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
Rotating the pair of quadratic forms rotates the value on the common line
to $(x,0)$ with $x\ge0$. A real rotation of the block basis through
half the angle, with the appropriate sign, restores $Z,X$.
If $x>1$ the common line is a simple extreme for the first
form, so use the two block vectors $(1,\pm1)/\sqrt2$
with equal first values and unequal second values.

For $0\le x\le1$ put
\[
 \theta_j=\pi/2+2\pi j/3,\qquad
 z_j=(\cos\theta_j,\sin\theta_j),\qquad
 u_j=(\sqrt{2/3}\,z_j,1/\sqrt3),\qquad j=0,1,2.
\]
These vectors $u_j$ are orthonormal. The form
$A\cos(2\theta_j)+B\sin(2\theta_j)$ acts in the block by $1$
on $z_j$ and by $-1$ on its orthogonal line. Its value on the
common line is $t=x\cos(2\theta_j)\in[-1,1/2]$. Its value
at $u_j$ is $(2+t)/3$, whereas its compression to $u_j^\perp$
has eigenvalues $-1$ and $(1+2t)/3$. Both are strictly smaller.
This proves the required separation and completes the cover.
\end{proof}

\subsection{The real projective plane}
In the real analogue of Theorem~\ref{thm:complex} we also treat
the case without projection.

\begin{theorem}\label{thm:realplane}
The set of centered rank-one projectors on $\R^3$ has affine
dimension five and Borsuk number six.
Their orthogonal projection onto any hyperplane of the traceless
space has affine dimension four and Borsuk number five.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:trace-general} gives both dimensions and
lower bounds. Pullagurla \cite{PullProj} gives the five-part upper
bound even for nonconstant affine images in $\R^4$. For the
orthogonal projection here use the ordered eigenbasis
of a normal to the hyperplane and the same separate piece for
$r_2^2\ge3/5$ as in Theorem~\ref{thm:complex}. For $r_2^2\le3/5$
replace the seven phase balls by the four closed orthants modulo
overall sign. In one orthant orthogonality again forces disjoint
supports, so the same argument applies.

For the full set we recall the dodecahedral covering
\cite{TorFirst}. Put $\varphi=(1+\sqrt5)/2$. On $S^2$ take the
twelve closed regions where a specified one of the vectors
\[
 (0,\pm\varphi,\pm1)
 \quad\text{and their cyclic coordinate permutations}
\]
maximizes the inner product. Identify opposite regions to obtain
six compact sets of rays. By symmetry consider the region of
$(0,\varphi,1)$. Its cone consists of $(x,y,z)$ with
\[
 y,z\ge0,\qquad |x|+z/\varphi\le\varphi y,\qquad
 \varphi|x|\le y/\varphi+z .
\]
Each nonzero ray meets $y=1$, where
$0\le z\le\varphi^2$ and the two upper bounds on $|x|$ agree
at $z=1$. Hence its five vertex rays, scaled to length $\sqrt3$,
are
\[
 (0,1/\varphi,\varphi),\qquad
 (\pm1,1,1),\qquad (\pm1/\varphi,\varphi,0).
\]
Their pairwise inner products are at least one. Taking nonnegative
combinations and using the triangle inequality shows that unit
vectors in the region have inner product at least $1/3$.
The six sets therefore give the required strict cover.
\end{proof}

\subsection{The full complex projective plane}
For use in the constant-width result we include a proof of the
following equality of Kang \cite{Kang} and Li \cite{Li}. We perturb the nine Hesse
reference rays simultaneously using four orthonormal bases.

\begin{theorem}[Kang, Li]\label{thm:li}
The centered rank-one orthogonal projectors on $\mathbb C^3$
have affine dimension eight and Borsuk number nine.
\end{theorem}
\begin{proof}
The lower bound and dimension follow from
Proposition~\ref{prop:trace-general}. Write $P_v=vv^*$ for a unit
vector $v$ and let $\omega=\exp(2\pi\mathrm i/3)$. For $s$ use the
nine unit vectors obtained by dividing
\[
 (0,1,-\omega^j),\quad (-\omega^j,0,1),\quad(1,-\omega^j,0),
 \qquad j=0,1,2,
\]
by $\sqrt2$. For a unit $v$ put $c_s(v)=|s^*v|^2$. Then
\[
 \sum_s P_s=3I,\qquad
 \sum_s c_s(v)^2=3/2 .
\]
For the first identity sum over $j$ to cancel off-diagonal entries.
For the second, any two distinct references have squared overlap
$1/4$, so the Gram matrix of the $P_s$ is $(3I+J)/4$, where $J$
is the all-ones matrix. Thus they form a basis of the Hermitian
matrices. The map $M\mapsto\sum_s\operatorname{tr}(MP_s)P_s$
equals $3(M+\operatorname{tr}(M)I)/4$ by testing it on this basis.
Pairing with $P_v$ gives the second identity.

Hence $\max_s c_s(v)\ge1/2$. Equality forces six values $1/2$
and three zeros. Two zeros from one of the three groups in the
display force $v$ to be a coordinate ray. Otherwise one zero per
group forces equal magnitudes and cube roots of unity for all
coordinate ratios. The possible equality rays thus form four bases,
the standard one and
\[
 v_{ab}=3^{-1/2}(1,\omega^{a+b},\omega^{a+2b}),
 \qquad b=0,1,2,\quad a=0,1,2\text{ fixed for each basis}.
\]
These are indeed equality rays by substitution. Vectors in different
bases have squared overlap $1/3$, by $1+\omega+\omega^2=0$.
In each ordered basis $B=(v_0,v_1,v_2)$ each $s$ has one zero
coordinate $z=z(B,s)$ and the other two coordinates have squared
magnitude $1/2$. There are three references with each prescribed
zero, and their projector sum is $3(I-P_{v_z})/2$. Indeed there
are three by the zero count at $v_z$. Their sum is supported on
the complementary plane, with trace three and squared norm
$3+6/4=9/2$, which forces the two eigenvalues to coincide.

Use indices modulo three and put
\[
 d_s=\sum_B(P_{v_{z+1}}-P_{v_{z+2}})s,\qquad
 s_\epsilon=\frac{s+\epsilon d_s}{\|s+\epsilon d_s\|}.
\]
Each summand is orthogonal to $s$. At an equality ray $v_j$ of
basis $B$, the derivative at zero of $|s_\epsilon^*v_j|^2$ is
one for the three references with $z(B,s)=j-1$. The term from
$B$ gives $2c_s(v_j)=1$. Any other basis contributes zero, since
the two nonzero coordinates of $s$ in it give summands of equal
modulus in the overlap with $v_j$. Multiplying their sum by the
conjugate of their difference has zero real part.

Near an equality ray $v$ write a unit representative as
$(v+w)/\sqrt{1+\|w\|^2}$ with $v^*w=0$. The maximum unperturbed
overlap is at least $1/2+c\|w\|$ for some $c>0$ near zero.
Indeed the nine linear terms in $w$ are the products of
$vw^*+wv^*$ with the basis $P_s$. They sum to zero and vanish for
the three inactive references. For nonzero $w$ at least one is
positive. Compactness of the unit tangent sphere bounds their
maximum away from zero there, and the remainders are $O(\|w\|^2)$.

If arbitrarily small positive $\epsilon$ admitted a ray with all
perturbed overlaps at most $1/2$, pass to a sequence tending to
an equality ray. The uniform $O(\epsilon)$ change and the preceding
bound give $\|w\|=O(\epsilon)$. On the three references with derivative
one the mean unperturbed overlap is $1/2+O(\|w\|^2)$ by their
projector sum. The perturbed mean is therefore
$1/2+\epsilon+o(\epsilon)$, a contradiction.
For any sufficiently small fixed $\epsilon>0$, compactness now gives
a uniform lower bound greater than $1/2$ for the largest overlap.
The nine closed sets where the respective overlaps reach that bound
cover all rays. No two orthogonal rays are in one set by Bessel's
inequality, so the corresponding compact pieces prove the result.
\end{proof}

\subsection{Convex bodies of constant width}
The results for matrices of size three extend to the intersection
of all closed balls of radius $\sqrt2$ centered on the set.

\begin{corollary}\label{cor:complex-body}
Let $C$ be any of the five sets in Theorems~\ref{thm:complex},
\ref{thm:complex-two}, \ref{thm:realplane} and~\ref{thm:li}, in its
$d$-dimensional space $W$. Then
\[
 K=\bigcap_{p\in C}\{z\in W:\|z-p\|\le\sqrt2\}
\]
is a convex body of constant width $\sqrt2$. Every set $S$ with
$C\subseteq S\subseteq K$ has diameter $\sqrt2$ and $b(S)=d+1$.
\end{corollary}
\begin{proof}
Write $\pi$ for projection onto $W$ and $H$ for projection onto
the discarded traceless directions, both zero on scalar matrices.
The compact convex set $K$ contains $C$, hence has interior.
For each unit $Y\in W$ choose its sign so it has just one positive
eigenvalue. Write $Y=\lambda(P-Q)$ where $P$ is a rank-one
projector and $Q$ is positive semidefinite of trace one with $PQ=0$.
Then $\lambda\ge1/\sqrt2$ by $\|Q\|\le1$. Since $H(P)=H(Q)$,
the decomposition in Proposition~\ref{prop:trace-general} gives
$Q=\sum_i t_iR_i$ with $R_i$ rank-one projectors orthogonal to
$P$ and $H(R_i)=H(P)$. Put $p=\pi(P)$. Averaging
$\|z-\pi(R_i)\|^2\le2=\|p-\pi(R_i)\|^2$ gives
\[
 \langle Y,z-p\rangle\le-\lambda\|z-p\|^2/2
 \qquad(z\in K).
\]
Thus $p$ uniquely maximizes the functional in this direction.
For every rank-one projector $R$,
\[
 2\sqrt2\langle Y,p-\pi(R)\rangle
 \ge 2(1-\operatorname{tr}(PR))\ge\|p-\pi(R)\|^2.
\]
Consequently $p-\sqrt2Y\in K$. The ball centered at $p$ bounds
the width by $\sqrt2$ in this direction, proving equality.
In particular $\diam K=\sqrt2$, and every diameter pair has an
endpoint in $C$.

Every $z\in K\setminus C$ has at most one contact in $C$ at
distance $\sqrt2$. Indeed on positive semidefinite matrices $R$
of trace one consider
\[
 F(R)=4/3-\|z\|^2+2\langle z,R\rangle+\|H(R)\|^2.
\]
On rank-one projectors this equals $2-\|z-\pi(R)\|^2$.
It is nonnegative everywhere by the same decomposition at fixed
$H$-value. If two distinct projectors give contacts, they have
the same $H$-value $h$, since otherwise $F$ is negative at their
midpoint. First variation toward every trace-one positive
semidefinite matrix shows both minimize the linear functional of
$z+h$. Its minimum eigenspace has dimension at least two, so
$z+h=t(U-I/3)$ for some rank-one projector $U$ and $t\ge0$,
with $U$ orthogonal to a contact projector $P$. Thus
\[
 2=\|z-\pi(P)\|^2=\|t(U-I/3)-(P-I/3)\|^2
   =2(t^2+t+1)/3 .
\]
This forces $t=1$ and $z=\pi(U)\in C$, a contradiction.

Thus the closure of the points with at least two diameter
neighbors in $K$ is contained in $C$. Theorem~\ref{thm:branch},
applied to $K$, gives $b(K)\le d+1$. Restricting a
partition to $S$ gives the upper bound, and $C\subseteq S$ gives
the lower bound.
\end{proof}

This extension is also a consequence of a general theorem of
L\'angi and Nasz\'odi \cite[Theorem 3.2]{LN} for sets of unique
completion, which applies even to multiple covers. Indeed, $K$
is the unique maximal superset of $C$ in $W$ of unchanged diameter,
since every such superset is contained in $K$ by definition.

The upper bound is uniform in the subspace. Use $C_W,K_W$ from
Section~1. For each $4\le d\le8$
there exists $\epsilon_d>0$ such that every set $S\subset W$ of
diameter $\sqrt2$ contained in
\[
 \bigcap_{p\in C_W}\overline B_W(p,\sqrt2+\epsilon_d)
\]
has a partition into at most $d+1$ parts of smaller diameter.
The set need not contain $C_W$. Indeed, otherwise choose a sequence
of failures with radii tending to $\sqrt2$. Pass to a convergent
subsequence of orthogonal projection matrices, whose limit is again
an orthogonal projection of rank $d$ by the trace and idempotence
identities. Every limit of points from the enlarged intersections
belongs to the limiting $K_W$, by testing the inequalities on
each fixed unit vector $q$. The intersections are uniformly bounded.
The limiting body has a finite cover by $d+1$ ambient open sets of
diameter below $\sqrt2$, obtained by slightly thickening its compact
pieces. The union contains every sufficiently late intersection,
since otherwise a subsequence of uncovered points would converge to
an uncovered point of $K_W$. This is a contradiction.

\subsection{Partial contractions}
\begin{corollary}\label{cor:partial}
In the projection cases of Theorems~\ref{thm:trace},
\ref{thm:complex}, \ref{thm:complex-two} and~\ref{thm:realplane}, let $W$ be the
projection space of dimension $m$. Replace orthogonal projection
by any linear contraction isometric on $W$ that strictly shortens
every nonzero vector in $W^\perp$. The image still has Borsuk
number $m+1$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:trace-general} the diameter is $\sqrt2$
and at least $m+1$ parts are needed. The images of $W$ and $W^\perp$
are orthogonal. Thus a pair attains the diameter exactly when the
rays are orthogonal and their projectors have equal $W^\perp$
coordinates. This is the same condition as for orthogonal projection.
Apply the contraction to the original centered projectors in each
compact parameter class constructed above. These images are compact
and contain no diameter pair.
\end{proof}

In particular, scaling any one direction in the nine-dimensional
real example by any factor in $[0,1)$ gives Borsuk number nine.
At factor one the number is at least eleven \cite{OpenAI}.

\section{Every proper projection of the real order-four example}\label{sec:proper}
We return to the example of Section~\ref{sec:trace}.
Let $V$ be the nine-dimensional
space of traceless real symmetric matrices of order four and put
\[
 P_q=P(q)=qq^{\mathsf T},\qquad
 C=\{P_q-I/4:q\in\R^4,\ \|q\|=1\}\subset V .
\]
We identify a ray $[q]\in\R P^3$ with either unit representative when
evaluating an even function. The set $C$ affinely spans $V$ since
a quadratic form constant on the unit sphere is scalar.

\begin{theorem}\label{thm:proper}
For every linear subspace $W\subset V$ with $1\le d=\dim W\le8$,
\[
 b\bigl(\pi_W(C)\bigr)\le d+1 ,
\]
where $\pi_W$ is orthogonal projection. For $d=8$ equality holds.
The same statements apply to affine subspaces by translation.
\end{theorem}

Theorem~\ref{thm:trace} settles $d=8$. For $d\le7$ we distinguish
whether the projection shortens every original diameter chord.
We use the fixed threshold $D$ and the notation $b_D$ of
Section~\ref{sec:branch}. The reductions in
Sections~\ref{sec:branch} and~\ref{sec:strata} allow us to ignore
points with very few neighbors and concentrate on exceptional fibers.
We use the projection theorem for semialgebraic sets
\cite[Theorem 2.2.1]{BCR}. In particular images by polynomial maps,
closures, and sets specified by polynomial inequalities with quantified
real variables are semialgebraic. Projective spaces here may always be
represented by rank-one projectors.

\subsection{When projection decreases the diameter}\label{sec:drop}
The original diameter is $\sqrt2$ since
$\|P_q-P_u\|^2=2-2(q^{\mathsf T}u)^2$. The projected diameter
is $\sqrt2$ precisely when $W$ contains a nonzero matrix of rank
at most two. Indeed any such traceless matrix is proportional to
the difference of two orthogonal projectors of rank one, and
equality under orthogonal projection requires the difference
to lie in $W$.

Suppose $W$ contains no such matrix. We prove a little more.
Let $T:V\to\R^d$ be any surjection with $\operatorname{ran} T^*=W$.
Write $X=T(C)$, $D=\diam X>0$, and $x(q)=T(P_q-I/4)$.
For each neighbor $y$ of $x=x(q)$ put $a=x-y$.
The functional $z\mapsto\langle a,z\rangle$ on $X$ has maximum at
$x$, since for every $z\in X$,
\begin{equation}\label{eq:ball}
 2\langle a,x-z\rangle\ge\|x-z\|^2 .
\end{equation}
Thus $q$ is a top eigenvector of the matrix $T^*a$.
The space of matrices in $W$ having $q$ as an eigenvector
has dimension at most two. Otherwise a two-dimensional subspace
of them annihilates $q$. The determinant on $q^\perp$ is odd
on its unit circle, giving a nonzero matrix of rank at most two.

Consequently the vectors $a$ lie in a subspace of dimension at most two, since $T^*$ is
injective. All have length $D$ and make pairwise angles at most
$\pi/3$ by the diameter bound. In any triple of distinct vectors
one lies strictly between the other two in angular order. Indeed,
taking one as angular origin puts all three within $[-\pi/3,\pi/3]$,
and the two extremes are at most $\pi/3$ apart. Write the middle one as
\[
 a=c_1a_1+c_2a_2,\qquad c_1,c_2>0,\qquad t=c_1+c_2>1 .
\]
The last inequality follows from strictness in the triangle inequality.
The top eigenvalue of $A=T^*a$ is simple. Its top eigenspace is the
intersection of those of $T^*a_1,T^*a_2$, by positivity and the common
maximizer $q$. If it contained a plane, a nonzero combination of these
independent matrices would vanish there, contradicting the rank assumption.

\paragraph{The middle chord.}\label{par:middle}
The rest of this argument uses only the positive linear combination
and simplicity of the top eigenvalue. In particular it also applies
to any map of rays given by real quadratic forms, since a constant
translation cancels in the differences.
Let $\gamma>0$ be the gap between the two largest eigenvalues of $A$.
Adding \eqref{eq:ball} for the outer two vectors with coefficients
$c_i$ gives $2\langle a,x-z\rangle\ge t\|x-z\|^2$. Hence for $y=x-a$
and $z=x(v)$,
\[
 D^2-\|z-y\|^2
 \ge 2(1-1/t)\langle a,x-z\rangle
 \ge 2(1-1/t)\gamma\bigl(1-(q^{\mathsf T}v)^2\bigr).
\]
The squared distance to $y$ therefore has a unique maximum on
$\R P^3$, at $[q]$, with negative definite Hessian. Indeed the last
factor equals $\|w\|^2/(1+\|w\|^2)$ in the chart $v=(q+w)/\|q+w\|$,
$w\perp q$. On a small closed coordinate ball this Hessian remains
negative definite even for centers near $y$. All maxima remain
inside the ball by compactness and uniqueness at $y$.
Strict concavity gives a unique maximizing ray for every nearby
center. In particular $y$ lies outside the closure $F$ of the
points of $X$ having two or more neighbors.

It follows that no point of $X$ has three neighbors in $F$.
Indeed, the middle one of any three would have just been excluded.
The set $F$ is compact semialgebraic. Two distinct incident
vectors are independent, since opposite ones would give distance
$2D$. Applying Corollary~\ref{cor:independent} to $F$ with empty exceptional set
and then Theorem~\ref{thm:branch} to $X$ proves $b(X)\le d+1$.

\paragraph{An explicit four-dimensional example where the diameter drops.}
This case occurs even in the first dimension of interest here.
Take $W$ to consist of the matrices
\[
 M=\begin{pmatrix}
 x&0&-z&w\\
 0&y&-w&y-x\\
 -z&-w&z-x-y&-w\\
 w&y-x&-w&-z
 \end{pmatrix}.
\]
We check that every nonzero member has rank at least three.
Suppose otherwise. When $w=0$ the two blocks on indices $1,3$
and $2,4$ are both nonzero, so both must be singular.
If $x=0$ their determinants force $z=0$ and then $y=0$.
Scale to $x=1$ and put $t=-y$. The two determinants give
\[
 t=z^2-z+1>0,\qquad z=(t+1)^2/t>t,
\]
contradicting $t-z=(z-1)^2$.

When $w\ne0$ the principal minors on $1,2,3$ and $1,2,4$
imply that if either $x$ or $y$ vanishes, both vanish.
This gives $\det M=w^4$, impossible. Again scale to $x=1$.
The Schur complement of the first two coordinates is zero.
Its off-diagonal and bottom entries give
$yz=1$ and $-1=yw^2+(y-1)^2$. Thus $t=-y>0$.
Its top entry gives $z-1-y-z^2-w^2/y=0$. Substitute $z=-1/t$
and $tw^2=1+(t+1)^2$ and multiply by $t^2$ to obtain
$t^3+t+1=0$, impossible. In particular the complementary
projection onto $W^\perp$ embeds $\R P^3$ into $\R^5$, since
both nonzero differences and nonzero tangent vectors to the
projector set have rank two.

\subsection{When projection preserves the diameter}\label{sec:rp}
Suppose now that $D=\sqrt2$ and $1\le d\le7$. Write
$\Phi([q])=\pi_W(P_q-I/4)$ and $X=\Phi(\R P^3)$.
Choose a basis $A_1,\ldots,A_r$ of $W^\perp$, where $r=9-d$, and set
\[
 p(q)=(q^{\mathsf T}A_iq)_{i=1}^r,\qquad F_h=p^{-1}(h).
\]
Two image points are at distance $\sqrt2$ precisely when their
representatives are orthogonal rays of equal height $p$.
Indeed, the squared distance before projection is
$2-2(q^{\mathsf T}u)^2$, and equality of heights means that the
difference belongs to $W$. Each endpoint in $X$ of a diameter pair has a unique lift to
$\R P^3$. Fixing a lift of the other endpoint forces the same
height for all lifts, and the projection and height together
determine the projector.
\paragraph{Intersections of quadrics.}
In projective coordinates the fiber $F_h$ is cut out by the forms
\[
 Q_i(x)=x^{\mathsf T}(A_i-h_iI)x,\qquad 1\le i\le r .
\]
These forms are independent since the $A_i$ are traceless and independent.
We use the terms line and plane for projective subspaces of dimensions
one and two. Orthogonal complements refer to the underlying vector
spaces. In particular the neighbors of $q$ are $F_{p(q)}\cap q^\perp$.

Let $E$ consist of the rays $q$ for which, at $h=p(q)$, at least one
of the following occurs.
\begin{enumerate}
\item The set $F_h\cap q^\perp$ contains a line.
\item The restrictions of all the $Q_i$ to $q^\perp$ span a space
of dimension at most one.
\end{enumerate}
Zero restrictions are allowed in the second condition. Both conditions
are closed. For the first use compactness of the space of lines,
represented by orthogonal projections of rank two. For the second
use the minors testing that span dimension.

Outside $E$ a ray has at most four neighbors. To see this, choose
a nonzero restricted quadratic on the plane $q^\perp$. If it factors
over $\R$, each of its at most two lines meets the common zero set
in at most two points, since on each line some other restriction
is nonzero. The two lines may use different restrictions.
Otherwise the real zero set is empty, a point,
or a nonsingular real conic. In the last case a real linear change
of coordinates gives the equation $xz-y^2=0$, parametrized by
$[a^2:ab:b^2]$. An independent restriction gives a binary quartic,
nonzero since the only quadratics vanishing under the substitution
are multiples of $xz-y^2$.

No three distinct neighbors of such a ray are collinear in the
projective plane $q^\perp$, since the quadratics would then vanish
on their entire line. The corresponding matrices $P_{u_j}$ are
linearly independent. In fact each of at most four such points
can be separated from the others by a quadratic. Use the product
of a linear form vanishing on two of the others and one vanishing
on the third, choosing both nonzero at the chosen point. For fewer
points use the same construction with some conditions omitted.
Evaluating the resulting quadratic by the trace pairing proves
independence. Compressing to $q^\perp$ now proves independence of
the diameter vectors $P_q-P_{u_j}$, which belong to $W$.
Corollary~\ref{cor:independent} reduces us to covering $\Phi(E)$.
The sets $X$ and $\Phi(E)$ are compact semialgebraic.

\paragraph{Relations among the restricted quadratics.}
For $h=p(q)$ let $J(q)$ be the space of $\lambda\in\R^r$ with
$\sum_i\lambda_i Q_i$ vanishing on $q^\perp$. For any nonzero
$\lambda\in J(q)$ the matrix $C=\sum_i\lambda_i A_i$ has compression
to $q^\perp$ equal to $(\lambda\cdot h)I$, with the same scalar on
the unit vector $q$ as a quadratic form. Taking the trace shows that
the scalar is zero. Consequently
\begin{equation}\label{eq:rp67-factor}
 C=qv^{\mathsf T}+vq^{\mathsf T},\qquad
 0\ne v\perp q,\qquad F_h\subset q^\perp\cup v^\perp .
\end{equation}
For fixed $\lambda$ there are at most two possible normal rays $q$,
by the two linear factors of $x^{\mathsf T}Cx$.

\paragraph{Lines in one fiber.}
If $F_h$ contains a plane, the equation of the plane divides all
the quadratics. Factoring it out leaves $r$ independent linear forms.
Thus $r\le4$ and $F_h$ consists of a plane with possibly a line
for $r=2$ or a point for $r=3$ added to it. For $r=4$ it is
just the plane. There is at most one such height since two projective
planes in $\R P^3$ intersect.

When there is no plane, $F_h$ contains at most $\max\{2,6-r\}$ lines.
Indeed, if two distinct lines meet, restriction to their plane
makes the quadratics multiples of the product of the two line
equations. There are $r-1$ independent combinations divisible by
the plane equation. Thus $r-1\le4$, and outside this plane
the common zeros lie in the common zero set of $r-1$ independent
linear forms. This adds at most a plane for $r=2$, a line for $r=3$,
a point for $r=4$ and nothing for $r=5$. Each plane contains at most
two lines of $F_h$.
If instead all lines are pairwise disjoint, three are impossible.
In vector coordinates $(x,z)\in\R^2\oplus\R^2$ adapted to the first
two, the quadratics are $x^{\mathsf T}M_i z$. A third disjoint line
would be a graph $z=Rx$ with $R$ invertible, making all $M_iR$
skew-symmetric. This contradicts independence since the skew-symmetric
matrices of order two form a space of dimension one.

Write $E_h=E\cap F_h$. Each line $L$ of $F_h$ contributes to $E_h$
the set $L^\perp\cap F_h$, which has at most two points unless
$L^\perp$ also lies in $F_h$. In this last case $h=0$, by summing
the heights of an orthonormal basis adapted to the two lines.

Call a point of $E_h$ extra if it does not come from a line in
this way. At each extra point $q$, $\dim J(q)=r-1$, since
the restrictions have span of dimension one. If they all vanished,
$q^\perp$ would lie in $F_h$. Taking $r-1$ independent relations
in \eqref{eq:rp67-factor} yields
\[
 F_h\subset q^\perp\cup U,\qquad
 U=\bigcap_{j=1}^{r-1}v_j^\perp .
\]
The $v_j$ are independent since the $C_j$ are.
All lines of $F_h$ must lie in $U$, so there are at most two for
$r=2$ and at most one for $r=3$.

\paragraph{Four or more height coordinates.}
First consider $r\ge4$, so $d\le5$. Omit for now the possible
plane fiber and any fiber containing two perpendicular lines.
The omitted part of $\Phi(E)$ is closed because only the plane
height and zero can be involved.

In any remaining fiber an extra point forces $r=4$, since there
are $r-1$ independent $v_j$ perpendicular to $q$ in \eqref{eq:rp67-factor}.
In that case $U$ is just a point in projective space, so there are
no contributing lines. Two distinct extra points would give
two three-dimensional subspaces $J(q),J(q')$ of $\R^4$ with at least
two independent common elements. Both corresponding quadratic forms
would be divisible by both linear forms with normals $q,q'$,
which makes them proportional. Thus there is at most one extra point.
If there is no extra point, at most two lines contribute at most
two points each. In every case $|E_h|\le4$.

Each remaining center therefore has at most three neighbors in
$\Phi(E)$. Any three such vectors $P_q-P_{u_j}$ are independent.
A relation would have coefficients summing to zero by pairing
with $P_q$, giving an affine dependence among three distinct
unit-norm projectors, impossible since a line meets a sphere in
at most two points. The same argument works with fewer vectors.
Corollary~\ref{cor:independent} reduces the problem to the omitted fibers.
A plane requires $r=4$, hence $d=5$, and takes six labels by
Theorem~\ref{thm:realplane}. For a pair of perpendicular lines at
height zero, in adapted orthogonal coordinates $(x,z)$ all forms
are $x^{\mathsf T}M_i z$ with $M_i$ of order two. Independence
forces $r=4$, with all bilinear forms in the span. The fiber is
exactly the two lines, each covered by three compact angular arcs
of length $\pi/3$. Sets on the respective fibers may use the same
six labels, since different heights cannot give a diameter pair
and there are at most two fibers. This proves the claim for $d\le5$.

\paragraph{Two or three height coordinates.}
It remains to treat $r=2,3$, that is, $d=7,6$, respectively.
Consider first nonzero heights without a plane.
At any extra point $J(q)=h^\perp$, by the trace calculation.
For $r=2$ there are at most two extra points by the factorization.
For $r=3$ there is at most one, since two independent quadratics
cannot have two distinct linear factors in common.
Thus whenever there is an extra point we have
\[
 |E_h|\le
 \begin{cases}
 2\cdot2+2=6 & (r=2),\\
 2\cdot1+1=3 & (r=3).
 \end{cases}
\]
In particular, if $q\in E_h$ has $k$ neighbors within $E_h$, then
$k+\operatorname{rank} dp_q\le d$ in these cases.

Otherwise each point of $E_h$ comes from a line, so $E_h$ is still
finite. Let $t$ count the lines of $F_h$ through $q\in E_h$.
A line $L$ contributes at most one neighbor of $q$ unless $q\in L$,
since then and only then is $L^\perp\subset q^\perp$.
Consequently $k\le6-r+t$. Moreover $k\le2(6-r)-1\le d$
by counting all the other points of $E_h$.
The kernel of $dp_q$ contains the tangent directions of the $t$
lines. Any three such directions are independent, since otherwise
three lines lie in a plane on which all the quadratics must vanish.
Hence for $t\le3$,
\[
 k+\operatorname{rank} dp_q\le 6-r+t+3-t=d ,
\]
and for $t>3$ the rank is zero so the same bound holds.

We recall the parameter argument from Corollary~\ref{cor:independent}. A set defined in analytic charts by
finitely many polynomial sign conditions can be covered by countably
many analytic manifold charts on which a given analytic map has
constant rank. Where a point is isolated in its fiber, each such
chart through it has dimension equal to that rank by the constant
rank theorem. Passing to countably many compact coordinate cubes
makes the maps Lipschitz.
We now count parameters for tuples of neighbors within $E$ with
center at a nonzero height without a plane. Impose
$p(u_i)=p(q)$, $u_i\perp q$ and distinctness of the $u_i$.
Require membership in
$E$ for each ray in $(q,u_1,\ldots,u_k)$. For each membership use
either the condition on the span of the restrictions or a witnessing
line, adjoining its rank-two projection as a variable in the latter
case. These are finitely many systems of polynomial conditions.
Projection to $h=p(q)$ has finite fibers at the heights under
consideration, including all the line choices. On the constant rank
charts its rank is at most $\operatorname{rank} dp_q\le d-k$.
These chart parametrizations also give the required bounds on the
tuples of image neighbors by composing with $\Phi$ and omitting the
center, since every diameter endpoint has a unique lift.
Theorem~\ref{thm:strata}, applied now to $\Phi(E)$, therefore leaves
only the closed subset coming from height zero and the possible
plane fiber. Different heights can use the same labels, as there
are at most two of them here and different heights cannot give a
diameter pair.

\paragraph{A plane fiber.}
We cover by compact sets of rays containing no orthogonal pair.
By Theorem~\ref{thm:realplane} a plane takes six labels. For $d=6$
one further label covers the extra point. For $d=7$ an extra line
meets the plane at a point. The six sets may be thickened slightly
by compactness, covering a neighborhood of that point in the line.
A projective line is an angular circle of circumference $\pi$,
with orthogonality at distance $\pi/2$. The remaining closed arc
has length less than $\pi$ and takes two labels by bisection.

\paragraph{Height zero without a plane.}
First suppose $F_0$ contains no pair of perpendicular lines.
If there are no extra points, $|E_0|\le2(6-r)\le d+1$.
Otherwise, for $r=3$ any two distinct extra points $q,q'$ give
two-dimensional spaces $J(q),J(q')\subset\R^3$ with a nonzero
common vector. The corresponding quadratic has the two distinct
normal rays $q,q'$ in \eqref{eq:rp67-factor}, so $q\perp q'$.
There are at most four such rays and at most one contributing line.
Hence $|E_0|\le4+2=6$.

For $r=2$ fix an extra point $q$. Use the two planes $q^\perp$
and $v^\perp$ in \eqref{eq:rp67-factor}. If for any such choice the
first plane meets $F_0$ in at most one point, six labels on the
second plane and one further label suffice. Otherwise every such
first plane carries a nonsingular real conic. Indeed its intersection
with $F_0$ is the zero set of one nonzero restricted quadratic,
possibly with the other restriction identically zero, and contains
no line. Any such conic lies in one of the two fixed planes, since
a line meets it in at most two points. Thus there are at most two
possible first planes, hence at most two extra points. All the
lines of $F_0$ lie in the fixed second plane, so $|E_0|\le2+2\cdot2=6$.

\paragraph{Perpendicular lines.}
Finally let $L,L^\perp$ be perpendicular lines in $F_0$. In the
orthogonal splitting they define, all the quadratic forms have only
mixed terms $x^{\mathsf T}M_i z$. Thus a point with $x,z\ne0$ in
$F_0$ lies on a whole line in $F_0$ joining $[x,0]$ to $[0,z]$.
There are at most $4-r$ such additional lines.

Cover each of $L,L^\perp$ by three compact arcs of length $\pi/3$.
If there is just one additional line, write it as
$[u\cos\theta+v\sin\theta]$ with unit endpoints $u\in L$ and
$v\in L^\perp$. Use $0<\epsilon<\pi/8$. Add the angular interval
$[-\epsilon,\pi/2-2\epsilon]$ to an arc containing $u$,
and $[\pi/2-2\epsilon,\pi/2+2\epsilon]$ to an arc containing $v$.
Both intervals have length less than $\pi/2$, and every point of
each has nonzero inner product with every point of the respective
arc since only the endpoint coordinate contributes.
The remaining interval $[\pi/2+2\epsilon,\pi-\epsilon]$ takes
a seventh label.

Two additional lines are possible only for $d=7$. Slightly thicken
the six initial arcs. On each additional line, with unit endpoints
$u_i\in L$ and $v_i\in L^\perp$, what remains is contained in
compact subarcs of the two open arcs
\[
 [a u_i+b v_i]\quad\hbox{and}\quad [a u_i-b v_i],
 \qquad a,b>0.
\]
Each open arc contains no orthogonal pair. If the two additional
lines are not perpendicular, orient the endpoints so $u_1\cdot u_2$
and $v_1\cdot v_2$ are nonnegative, at least one positive.
Subarcs with the same sign can then share a label, giving eight
labels in all.

If the two additional lines are perpendicular, start instead with
the four endpoints. They form an orthonormal basis and the four
lines join consecutive rays in a cycle on this basis. Give the four
endpoint neighborhoods separate labels, taking them small enough
to avoid orthogonal pairs. Each line again leaves two compact
subarcs away from its endpoints. Pair the four lines into two pairs
of adjacent lines. Within each pair, the interiors on different
lines have nonzero inner product because only the common coordinate
contributes. The four subarcs of a pair therefore take two labels,
one subarc from each line per label. This gives eight labels and
completes the proof.
\hfill$\square$

\section{Typical projections of real projectors of any order}\label{sec:generic}
For $n\ge3$ let $V_n$ be the space of traceless real symmetric
matrices of order $n$, of dimension $N=n(n+1)/2-1$, and set
$C_n=\{P_q-I/n:q\in\R^n,\ \|q\|=1\}$.

\begin{theorem}\label{thm:many}
If $n-1\le c<N$, then for almost every subspace $W\subset V_n$
of codimension $c$,
\[
 b(\pi_W(C_n))\le\max\{2,2n-1-c\}.
\]
In particular almost every projection of the real order-four
counterexample to dimensions four, five and six admits respectively
two, three and four parts.
\end{theorem}

\begin{proof}
We use smooth volume on the Grassmannian $G$ of $(N-c)$-planes.
First consider projections with diameter below $\sqrt2$. The
function
\[
 g(W)=\max_{q\perp u}\|\pi_W(P_q-P_u)\|^2
\]
on $G$, with $q,u$ unit, is the squared diameter. Indeed a nonzero
difference of two projectors has spectrum $a,-a,0,\ldots,0$ with
$0<a\le1$. Its projection can maximize the norm only when $a=1$,
since the projected set has positive diameter. The function $g$ is
locally Lipschitz, being the maximum of smooth functions whose
first derivatives in each compact coordinate neighborhood are
uniformly bounded. By Rademacher's theorem it is differentiable almost
everywhere. At a differentiability point every maximizing
$Z=P_q-P_u$ gives the same differential, since
$g(W')-\|\pi_{W'}Z\|^2$ has a minimum at $W$.
In the chart of graphs of maps $B:W\to W^\perp$ this differential is
\[
 B\longmapsto 2\langle B\pi_W Z,\pi_{W^\perp}Z\rangle .
\]
Indeed to first order the projection matrix changes by the block
matrix with off-diagonal entries $B,B^*$ and zero diagonal blocks,
by writing the projection onto a graph as
$\binom{I}{B}(I+B^*B)^{-1}(I\ \ B^*)$.
Both factors in the differential are nonzero and their norms
are fixed by $g(W)$ and $\|Z\|^2=2$. Equality of the rank-one
tensors thus determines $Z$ up to sign. Its simple extreme eigenlines
determine the pair. A compact set with just one diameter pair
admits two pieces by cutting it by the perpendicular bisector
and using the two closed halves.

Assume now that the diameter is preserved. Each endpoint has a
unique lift, as in Section~\ref{sec:rp}. Put $a=n-1$.
An incidence of $k$ distinct neighbors at one center consists of
a ray $q$ and distinct rays $u_i\subset q^\perp$ with
$P_q-P_{u_i}\in W$. If these $k$ matrices are independent, this is
a smooth family of dimension
\[
 \dim G+a+k(a-1)-kc .
\]
Indeed, $q$ and the $u_i$ contribute $a$ and $k(a-1)$ parameters,
and requiring a subspace of codimension $c$ to contain a specified
$k$-plane costs $kc$ parameters. This follows from the Grassmannian
of subspaces in its orthogonal complement. Local orthonormal frames
give smooth product charts. We take an impossible Grassmannian
choice to give the empty family.

For almost every $W$ every such collection is independent.
If a minimally dependent collection exists, a relation among the
differences gives a relation among the $P_{u_i}$ with coefficients
summing to zero by pairing with $P_q$. The positive and negative
sides are equal positive semidefinite matrices, so the rays on each
side span the same $t$-dimensional subspace of $q^\perp$. This uses
that the kernel of a positive combination of projectors is the
intersection of their kernels. Here $2\le t\le a$ by distinctness.
There are at least $2t$ rays, so we can select $2t-1$ with independent
differences. Count a choice of $q$, a $t$-plane in $q^\perp$,
$2t-1$ rays in this plane and a $W$ containing their differences
from $P_q$. The dimension above $\dim G$ is
\[
 a+t(a-t)+(2t-1)(t-1)-(2t-1)c
 \le (2-t)a+t^2-3t+1\le1-t<0 .
\]
In the last step $a\ge t$ and $t\ge2$.
The projections of these lower-dimensional families to $G$ are null
by smooth charts. There are only finitely many choices of $t$.

We can now apply Sard's theorem \cite{Sard} to the independent
incidences for $1\le k\le N-c$. For almost every $W$ the nonempty
fibers have dimensions $a+k(a-1-c)$. Projecting the smooth charts
on compact coordinate cubes gives as many parameters for $S_k$.
Theorem~\ref{thm:strata} with empty exceptional set gives
the bound, since
\[
 k+1+a+k(a-1-c)=a+1+k(a-c)\le 2a+1-c.
\]
If even the one-neighbor family is empty, the diameter cannot
have been preserved.
\end{proof}

\section{Affine images of the real order-four projector set in four dimensions}
\label{sec:affine-four}

\begin{theorem}\label{thm:affine-four}
Let $A_1,\ldots,A_4$ be real symmetric $4\times4$ matrices.
If the compact set
\[
 X=\{\Phi(q)=(q^{\mathsf T}A_iq)_{i=1}^4:\ q\in\R^4,\ \|q\|=1\}
\]
has positive diameter, then $b(X)\le5$.
Equivalently, every nonconstant affine image in $\R^4$ of the
rank-one projectors on $\R^4$ admits five parts of smaller diameter.
\end{theorem}

Here affine translations can be absorbed by adding scalar matrices.
We work on real projective space, using unit representatives for rays.
Put $D=\diam X$. A neighbor of a point means a point at distance $D$.
Every neighbor is an extreme point of $\conv X$, since it lies on
the boundary of a strictly convex ball of radius $D$ containing $X$.
For neighbors $x=\Phi(q)$ and $y=\Phi(u)$ put $a=x-y$ and
$A(a)=\sum_i a_i A_i$. The inequalities
\begin{equation}\label{eq:affine-ball}
 2\langle a,x-z\rangle\ge\|x-z\|^2,\qquad
 2\langle a,z-y\rangle\ge\|z-y\|^2 \qquad (z\in X)
\end{equation}
follow by expanding the two ball conditions. Thus $q$ and $u$
are top and bottom eigenvectors of $A(a)$, respectively, and are
orthogonal. Every top eigenvector represents $x$ and every bottom
eigenvector represents $y$.

\paragraph{Removing dependent triples.}
Let $E$ be the closure of the set of points having at least two
neighbors. By Theorem~\ref{thm:branch} it suffices to prove
$b_D(E)\le5$. For $y\in X$ consider the smooth function
$g_y(q)=\|\Phi(q)-y\|^2$ on $\R P^3$. If this function has a
unique nondegenerate maximum then $y\notin E$. Indeed, uniqueness
persists near $y$, by the implicit function theorem near the
maximizing ray and compactness away from it.

For any $x\in X$, the vectors to any three distinct neighbors in
$E$ are linearly independent. Suppose otherwise, and write
$a_i=x-y_i$ for the three vectors. They have length $D$ and pairwise
angles at most $\pi/3$. Hence in their common plane one lies
strictly between the others in angular order. Write
\[
 a_2=c_1a_1+c_3a_3,\qquad c_1,c_3>0,\qquad \lambda=c_1+c_3>1 ,
\]
where the last inequality is strict by the triangle inequality
and distinctness.

We claim that the top eigenspace $U$ of $A(a_2)$ is one-dimensional.
It is contained in the top eigenspaces for $a_1,a_3$, since any
representative of $x$ simultaneously maximizes the three forms
and both coefficients are positive. Hence the three $y_i$ have
representatives in $U^\perp$. If $\dim U\ge2$, distinctness forces
$\dim U^\perp=2$. On its projective line, writing a unit vector
as $v=e\cos\theta+f\sin\theta$ in an orthonormal basis, $\Phi(v)$
is affine in $(\cos2\theta,\sin2\theta)$. Thus
$D^2-\|x-\Phi(v)\|^2$ is a nonnegative trigonometric polynomial of
degree at most two in $2\theta$. Its three distinct zeros force it
to vanish identically. Indeed, each zero has multiplicity at least
two, and multiplication by $e^{4i\theta}$ gives an ordinary polynomial
of degree at most four in $e^{2i\theta}$. The three distinct points
$y_i$ on a sphere are noncollinear and their plane contains $x$.
The ellipse traced by $\Phi(v)$ therefore lies in that plane and
on the circle of radius $D$ about $x$. It is the entire circle,
since a nondegenerate ellipse contained in a circle equals it.
This contradicts the diameter.

We may now apply the middle chord argument of
Section~\ref{sec:drop}. Indeed $A(a_2)$ plays the role of $T^*a$
up to a scalar matrix, which has no effect on its eigenvalue gap.
The two outer ball inequalities in \eqref{eq:affine-ball} and
$\lambda>1$ imply that $g_{y_2}$ has a unique nondegenerate
maximum. Thus $y_2\notin E$, a contradiction.

\paragraph{Reduction to small differential rank.}
Let $K$ be the set of all diameter endpoints $\Phi(q)$ with
$\operatorname{rank}d\Phi_q\le1$ for some representative $q$.
It is compact. At a center $x\in E\setminus K$ the vectors to
all its neighbors are orthogonal to the image of $d\Phi_q$ at
any representative of $x$. Since that image has dimension at
least two, the preceding argument leaves at most two neighbors
in $E$. By the Tarski--Seidenberg theorem $E$ is semialgebraic,
since $X$ is the image of the unit sphere by a polynomial map and
the conditions defining $E$, including closure, are first-order
conditions over the reals. Applying Corollary~\ref{cor:independent}
to $E$ with closed subset $E\cap K$, we need only prove
$b_D(K)\le5$.

\paragraph{Small sets of rays.}
We record a finite bound. Any set of at most ten rays in $\R^4$
can be colored with five colors so orthogonal rays have different
colors. Otherwise a smallest counterexample, of size $n\le10$,
has minimum degree at least five in its orthogonality graph.
If every two-dimensional vector space contains at most two rays,
each pair has at most two common neighbors. Counting pairs of
neighbors gives $10n\le 2\binom n2$, impossible.
Take $m\ge3$ rays in a two-dimensional space $P$, counting all
those in $P$, and $k$ rays in $P^\perp$. Each ray in $P$ has
at most one neighbor there. Each ray outside both spaces is
orthogonal to at most one ray in $P$. Hence
\[
 4m\le mk+10-m-k ,
\]
so $k\ge3$. Use two colors on each of the two spaces, with disjoint
palettes and both colors used in each space. This is possible
since the graph within each space is a matching with isolated
vertices. The remaining at most four rays each have at least three
colors available. If there are four, $m=k=3$ and every ray of $P$
has a neighbor among the four by the degree bound. Thus the
available lists have union of size at least four, since the four
rays cannot all forbid the same color of $P$. In this case distinct
available colors can be chosen. Indeed, if the first three lists
have union of size three, give the fourth an outside color and use
the three common colors. Otherwise reserve any color of the fourth
list and choose distinct colors for the first three, which still
have at least two each and at least three in union. For at most
three remaining rays the initial lists already allow a greedy choice.

\paragraph{Bilinear forms and invariant subspaces.}
Choose one unit representative $q$ with $\operatorname{rank}d\Phi_q\le1$
for each point of $K$. Define
\[
 B(q,u)=(q^{\mathsf T}u,q^{\mathsf T}A_1u,\ldots,q^{\mathsf T}A_4u)
 \in\R^5,\qquad L(q)=B(q,\R^4).
\]
For every chosen representative $\dim L(q)\le2$, since $B(q,q)$
has first coordinate one and $B(q,q^\perp)$ has dimension at most
one by the differential condition. For two distinct chosen
representatives $q,u$, a nonzero $B(q,u)$ is never proportional
to $B(q,q)$. In fact proportionality would give
$B(q,u)=cB(q,q)$ with $c=q^{\mathsf T}u$, $0<|c|<1$. Writing
$u=cq+\sqrt{1-c^2}\,v$ gives $B(q,v)=0$ and
$\Phi(u)=c^2\Phi(q)+(1-c^2)\Phi(v)$, impossible by extremality
and distinctness of the images.

Take a maximal linearly independent family $q_1,\ldots,q_m$ of
chosen representatives. Write $L_i=L(q_i)$, $b_i=B(q_i,q_i)$
and $b_{ij}=B(q_i,q_j)$. Make a graph on the indices by joining
$i,j$ precisely when $b_{ij}\ne0$. On any connected set of $t$
indices the sum of the corresponding $L_i$ has dimension at most
$t+1$. Start with dimension at most two and adjoin vertices along
edges, using the nonzero intersections. In particular for any
subset of at most three indices the values of $B$ on pairs of
vectors from their span generate a space of dimension at most
four. In the disconnected case this follows as well since mixed
terms between components vanish and two basis vectors alone
give at most three values up to linear span.

If $m\le3$, it follows that $K$ has affine dimension at most three,
as the first coordinate of $B(q,q)$ is one. The classical Borsuk
theorem in three dimensions \cite{Grunbaum} gives $b_D(K)\le4$. We can also assume
$X$ has affine dimension four, by the same theorem. Henceforth
$m=4$ and $\sum_i L_i=\R^5$, since these spaces contain every
$B(q_i,q_j)$ and the $q_i$ form a basis.

If the graph is disconnected, the components give an orthogonal
splitting with all mixed terms zero, since the first entry of
$B$ is the scalar product. If a singleton is split off from three
other vertices, every diameter endpoint is the image of a ray
in one of the two spaces. Indeed the image of a mixed ray is a
convex combination of the images of its two normalized components.
The three-vector block has image of affine dimension at most three
by the preceding argument, costing four labels, and the singleton
costs one.

We may also exclude any orthogonal decomposition into two
two-dimensional spaces with all mixed terms zero, whether or not
it comes from the graph. Here all diameter endpoints lie on the
two corresponding ellipses, allowing segments and points.
A proper ellipse with unequal semiaxes and diameter $D$ takes
two labels, since only the major axis realizes the diameter.
The same bound holds for segments and for smaller diameters.
A circle of diameter $D$ takes three labels by arcs of one third
of a turn. If both are such circles, some pair across them is
at distance less than $D$. Otherwise the two direction planes
are orthogonal and the difference of the centers is perpendicular
to both, by expanding the squared distances. This forces a common
center, giving cross distances $D/\sqrt2$. Thus we can share a
label on small closed arcs around the chosen pair. The remaining
closed arc of each circle has length less than a full turn and
takes two labels by bisection.

\paragraph{The connected case.}
We prove that $K$ has at most ten points, so the finite bound
above applies by orthogonality of diameter pairs. The graph is
now connected, and the dimension bound $4+1$ is attained.
Thus every $L_i$ has dimension two, and in any ordering along
a spanning tree each new $L_i$ meets the preceding sum in exactly
the one-dimensional space along the joining edge. We write
$[w]$ for the one-dimensional span of $w\ne0$.

We first record a counting rule. Call an index $i$ a leaf if
\[
 L_i\cap\sum_{j\ne i}L_j
\]
is one-dimensional. Then $b_i$ is outside the sum of the other
spaces, by the nonproportionality proved above. For any further
chosen representative $q=\sum_i a_iq_i$, write $w_i=B(q,q_i)$.
Their span is $L(q)$ and has dimension at most two. If $i$ is a
leaf with $a_i\ne0$, then $w_i$ has nonzero image modulo the sum
of the other spaces. Thus the $w_j$ for $j\ne i$ together span at
most one dimension. If two leaves $i,j$ have nonzero coefficients,
then $w_k=w_l=0$ on the remaining two indices. For each pair of
leaves this allows at most one further ray. In fact, the kernels
of $B(q_k,\cdot)$ and $B(q_l,\cdot)$ both have dimension two
and are distinct. If they coincided, their common kernel would
equal $\operatorname{span}(q_k,q_l)^\perp$ by the first coordinates,
giving the excluded orthogonal splitting into two planes. Thus
their intersection has dimension at most one.

Choose a spanning tree. If it is a star, its three outer indices
are leaves by ordering any one of them last. The central space
meets each outer space along the direction of its joining edge.
We will also use this configuration when the tree is a path.
Indeed if the path is $1,2,3,4$ and $[b_{12}]=[b_{23}]$, then
$L_1,L_2,L_3$ contain the same direction and $L_3$ meets $L_4$
along $[b_{34}]$. We may regard $L_3$ as central, with three
outer spaces meeting it in lines, without requiring $b_{13}\ne0$.
The analogous description holds if $[b_{23}]=[b_{34}]$.

In any of these configurations let $c$ be central, and for the
three outer indices $i$ put $P_i=L_i\cap L_c$. These intersections
have dimension one, and the three outer spaces contribute
independent dimensions modulo $L_c$ since the total dimension is
five. Thus each outer index is a leaf. If all $P_i$ coincide, the
central index too is a leaf, since the sum of the three outer
spaces then has dimension four. Every further ray uses at least
two indices, giving at most $\binom42=6$ further rays.

Otherwise there are at most three further rays using two outer
indices. A remaining ray must be supported on $c$ and just one
outer index $i$, with both coefficients nonzero. There is an outer
$j$ with $P_j\ne P_i$ and $b_{jc}\ne0$. Indeed two outer spaces
with different $P$ have zero intersection, so each group with
the same $P$ needs an edge to the center for connectivity.
We have $w_j=a_c b_{jc}\ne0$ and
\[
 w_c=a_c b_c+a_i b_{ic}\in P_j
\]
by the counting rule for the leaf $i$. Since $b_c\notin P_j$,
this determines at most one ratio $a_i/a_c$. There are at most
three such rays, again giving at most six further rays.

It remains to treat the path $1,2,3,4$ with distinct consecutive
edge directions. Put $e=b_{12},f=b_{23},g=b_{34}$. Then
$L_2=\operatorname{span}(e,f)$ and $L_3=\operatorname{span}(f,g)$.
The vectors $b_1,e,f,g,b_4$ form a basis of $\R^5$, by the total
dimension and nonproportionality. Thus nonconsecutive spaces
have zero intersection, so all nonconsecutive $b_{ij}$ vanish.
The ends are leaves and we may write
\[
 b_2=\alpha e+\beta f,\qquad b_3=\gamma f+\delta g,
 \qquad \alpha\beta\gamma\delta\ne0.
\]
There is at most one further ray using both ends. If $a_1\ne0$
and $a_4=0$, the three vectors
\[
 w_2=(a_1+\alpha a_2)e+(\beta a_2+a_3)f,\quad
 w_3=(a_2+\gamma a_3)f+\delta a_3g,\quad w_4=a_3g
\]
span at most one dimension. When $a_3\ne0$, we need
$a_2=-\gamma a_3$ and $w_2=0$, allowing at most one ray.
When $a_3=0$ we have $a_2\ne0$, so $a_1=-\alpha a_2$, again at
most one. The other end contributes at most two by reversal.
If neither end is used, then $a_2a_3\ne0$ and $w_1=a_2e,w_4=a_3g$
force the $f$ coefficient of $w_2$ to vanish, allowing at most
one ray. Thus there are at most $1+2+2+1=6$ further rays in
this final case. Including the four basis rays proves the bound
of ten and completes the proof of Theorem~\ref{thm:affine-four}.
\hfill$\square$

\section{All projections of the complex projective plane}\label{sec:cp}
In this section let $V$ be the eight-dimensional real space of traceless Hermitian
$3\times3$ matrices with inner product $\tr(AB)$. Write
\[
 \mathcal P=\{P=uu^*:u\in\C^3,\ \|u\|=1\},\qquad
 C=\{P-I/3:P\in\mathcal P\}.
\]

\begin{theorem}\label{thm:all}
For every $d$-dimensional subspace $W\subseteq V$ with $2\le d\le8$,
the orthogonal projection $X=\pi_W(C)$ has affine dimension $d$,
diameter $\sqrt2$ and
\[
 d\le b(X)\le d+1 .
\]
For $2\le d\le5$, both values occur and $b(X)=d$ on an open
dense set of full measure in the Grassmannian. For $6\le d\le8$
one always has $b(X)=d+1$. Projection onto any line gives
Borsuk number two.
\end{theorem}

The cases $d=6,7,8$ are Theorems~\ref{thm:complex-two}, \ref{thm:complex} and~\ref{thm:li}.
We treat $2\le d\le5$ together. The main cases are projections
to dimensions four and five. We use the following consequence of
Corollary~\ref{cor:independent}. If $Y\subset\R^d$ is compact and
semialgebraic of diameter at most $D$, $F\subseteq Y$ is closed,
and every point in $Y\setminus F$ has at most two neighbors
at distance $D$ in $Y$, then
\begin{equation}\label{eq:reduce}
 b_D(Y)\le\max\{d+1,b_D(F)\}.
\end{equation}
Indeed, any two distinct incident diameter vectors are linearly
independent, since opposite vectors would give a distance $2D$.

\paragraph{Diameter pairs.}
Put $U=W^\perp$ in $V$ and write $\pi,H$ for the projections onto
$W,U$, extended to vanish on scalar matrices. The set $C$ affinely
spans $V$, since a traceless Hermitian form constant on the unit
sphere is zero. We have
\[
 \|\pi(P)-\pi(Q)\|^2
 =2-2\tr(PQ)-\|H(P)-H(Q)\|^2 .
\]
For $d\ge2$ the determinant, being odd on the connected unit sphere
of $W$, vanishes somewhere there. A nonzero singular traceless
Hermitian matrix of order three has eigenvalues $t,0,-t$ with $t>0$.
Thus $W$ contains a difference $P-Q$ of orthogonal projectors in
$\mathcal P$, giving diameter $D=\sqrt2$.
A pair attains $D$ precisely when $PQ=0$ and $H(P)=H(Q)$.
Each endpoint has a unique lift to $\mathcal P$. Indeed, fixing a
lift of its neighbor forces the same $H$-value on every lift of
the endpoint, which already has its $\pi$-value fixed.

\paragraph{Reducing the neighbors.}
Identify each $P$ with its complex line when writing $P^\perp$.
For a Hermitian matrix $A$ let $L_P(A)$ be the traceless part of its
compression to $P^\perp$, extended by zero on $P$. Thus
\[
 L_P(A)=(I-P)A(I-P)-\tfrac12\tr((I-P)A)(I-P).
\]
Call $P$ exceptional if $\dim_{\R} L_P(U)\le1$, and let $F$ consist
of diameter endpoints in $X$ whose lift is exceptional. The rank
condition is closed since it is expressed by vanishing minors.
Both $X$ and $F$ are compact semialgebraic sets by the projection
theorem for semialgebraic sets \cite[Theorem 2.2.1]{BCR}. For $F$,
one projects the compact set of pairs $(P,Q)$ satisfying the rank
condition on $P$, $PQ=0$ and $H(P)=H(Q)$.

Each endpoint $\pi(P)$ outside $F$ has at most two neighbors.
Indeed the projectors $Q$ on $P^\perp$ form a sphere in a real
affine three-space. Subtracting $(I-P)/2$ gives all traceless
Hermitian matrices on the plane of norm $1/\sqrt2$, as seen from
their two eigenvalues. The equations $\tr(AQ)=\tr(AP)$ for $A\in U$
cut this sphere by affine equations whose normals span $L_P(U)$.
Two independent equations leave at most two points.
Consequently \eqref{eq:reduce} applies to $X,F$.

\paragraph{A multiple lower bound.}
Let $b_s(X)$ be the least number of indexed sets of diameter below
$\diam X$ covering each point at least $s$ times, repetitions allowed.
For $s\ge1$ and every $W$ of dimension $d\ge2$ we have
\begin{equation}\label{eq:cp-multi}
 b_s(X)\ge 2s+d-2 .
\end{equation}
Indeed, take a compact $s$-fold cover by taking closures of any such
cover and pad with empty sets if necessary to obtain at least $d-2$
members. Let $f_i$ be distance to the $i$-th set in $W$, with
$f_i=1$ for an empty set. For a unit $A\in W$ put
\[
 P_\pm(A)=A^2\pm A/\sqrt2 .
\]
By Borsuk--Ulam, the continuous odd map from $S^{d-1}$ to $\R^{d-1}$
with coordinates $\det A$ and
\[
 f_i\bigl(\pi(P_+(A))\bigr)-f_i\bigl(\pi(P_-(A))\bigr),
 \qquad 1\le i\le d-2 ,
\]
has a zero. At that zero the eigenvalues are $1/\sqrt2,0,-1/\sqrt2$,
so $P_\pm(A)$ are the two extreme spectral projectors and their
images form a diameter pair. Neither endpoint can belong to any
of the first $d-2$ sets, since equal distance zero would put both
there. Thus at least $2s$ further sets are required, proving
\eqref{eq:cp-multi}. If the determinant vanishes identically on $W$,
omit that coordinate and use $d-1$ distances to get
$b_s(X)\ge 2s+d-1$.

\begin{lemma}\label{lem:triple}
Suppose $2\le d\le5$. If some point of $F$ has three distinct
neighbors in $F$, then $d=5$ and in a unitary basis $W$ is the
space of all traceless real symmetric matrices.
\end{lemma}
\begin{proof}
Write $P=uu^*$ for the lift of the common endpoint, and
$Q_i$ for those of its three neighbors. Write $R_i=I-P-Q_i$.
For each $A\in U$ the diagonal in the three lines $P,Q_i,R_i$
is $(a,a,-2a)$ with $a=\tr(AP)$ independent of $i$.

First, $a$ vanishes identically on $U$. Otherwise, for $A$ in
the kernel of this functional both $L_P(A)$ and $L_{Q_i}(A)$
vanish. In fact, each image space has dimension at most one and
contains a matrix with nonzero diagonal, while these compressions
have zero diagonal. Thus the only possible nonzero entries of $A$
are between $P$ and $Q_i$. This for two distinct $Q_i$ forces
$A=0$, contradicting $\dim U=8-d\ge3$.

For each $i$ choose a unit vector $r_i$ in $R_i$. The values
$u^*Ar_i$, as $A$ varies in $U$, span at most a real line in
$\C$ by exceptionality of $Q_i$. Consider the real vector space
of complex linear functionals on $P^\perp$ given by
\[
 \mathcal L=\{z\mapsto u^*Az:A\in U\}.
\]
Evaluation at $r_1,r_2$ is injective on $\mathcal L$, so its real
dimension is at most two. Each $A$ is determined by this functional
and $L_P(A)$ since $a=0$. Thus
\[
 3\le\dim U\le\dim_{\R}\mathcal L+\dim_{\R} L_P(U)\le2+1 .
\]
Equality holds throughout, giving $d=5$.

Choose a nonzero $B$ spanning $L_P(U)$. In an orthonormal basis
of $P^\perp$ it is purely imaginary. Indeed if $f,g$ are unit
eigenvectors for the opposite eigenvalues, use
$(f+g)/\sqrt2$ and $i(f-g)/\sqrt2$. Its null rays, meaning those
with $z^*Bz=0$, are exactly the rays with real representatives,
since the equation is $\operatorname{Im}(\overline z_1z_2)=0$.
All $R_i$ are null rays because $\tr(AR_i)=-2a=0$.
Choose the $r_i$ real in this basis. Then $r_3=c_1r_1+c_2r_2$
with both coefficients real and nonzero.

The evaluation map on $r_1,r_2$ identifies $\mathcal L$ with
the full product of two real lines $\ell_1,\ell_2\subset\C$ by
the dimension equality. Its values at $r_3$ therefore fill
$c_1\ell_1+c_2\ell_2$, which has dimension at most one.
Hence $\ell_1=\ell_2$. Changing the phase of $u$ makes this
line purely imaginary. All entries of $A\in U$ in the resulting
basis are now purely imaginary. The space of such Hermitian
matrices has real dimension three, so it equals $U$. Its orthogonal
complement in $V$ is precisely the claimed real space.
\end{proof}

\paragraph{The upper bound.}
If no point of $F$ has three neighbors in $F$, apply
\eqref{eq:reduce} to $F,\varnothing$ and then to $X,F$ to get
$b_D(X)\le d+1$. In the remaining case of Lemma~\ref{lem:triple},
every diameter difference $P-Q$ is a real symmetric matrix,
and $P,Q$ project onto its simple positive and negative eigenlines.
They are therefore real. All diameter endpoints lie in the
centered real projector set, which admits six strict pieces by
Theorem~\ref{thm:realplane}. Apply \eqref{eq:reduce} to $X$ with
this real set in place of $F$ to obtain $b_D(X)\le6=d+1$.
Finally any projection onto a line is covered by the two halves
of its enclosing interval, each of strictly smaller diameter.

\paragraph{A typical projection.}
We now prove $b(X)=d$ for almost every $W$ with $2\le d\le5$.
Use smooth volume on the real Grassmannian $G$ of $d$-planes
in $V$. Put $c=8-d$, so $\dim G=dc$. For $k=1,2,3$ consider the
incidence space of
\[
 (P,Q_1,\ldots,Q_k,W),\qquad P,Q_i\in\mathcal P,\quad
 PQ_i=0,\quad Q_i\ne Q_j\ (i\ne j),\quad P-Q_i\in W.
\]
The $k$ differences are real linearly independent. A relation
among them has coefficients summing to zero by pairing with $P$.
It would therefore give an affine dependence among at most three
distinct points on the sphere of projectors in $P^\perp$, which
is impossible.

For $k>d$ the incidence space is empty. Otherwise it is a smooth
manifold of dimension
\[
 4+2k+(d-k)c .
\]
Indeed $P$ ranges over a complex projective plane, and each $Q_i$
over a complex projective line, subject only to the open condition
of distinctness. After that choice $W$ contains the span of the
$k$ differences, so the remaining choice is a $(d-k)$-plane in
an $(8-k)$-space. Local orthonormal frames obtained by Gram--Schmidt
give these product charts, with the Grassmannian coordinates
given by graphs of linear maps.

By Sard's theorem \cite{Sard} applied to projection onto $G$, almost
every $W$ is a regular value for all three maps. The dimensions of
the nonempty fibers for $k=1,2,3$ are therefore respectively
\[
 6-c=d-2,\qquad 8-2c=2d-8,\qquad 10-3c=3d-14 .
\]
Negative dimension means that the fiber is empty.
In particular the third fiber has dimension at most one. If three
distinct neighbors occurred at any $P$, the affine equations on
the sphere in $P^\perp$ would cut out at least a circle. By varying
the three $Q_i$ independently in disjoint arcs we would obtain a
three-dimensional submanifold of the fiber. Thus every point
has at most two neighbors.

The ordered tuples of $k$ distinct neighbors of a common point
in $X$ are exactly the images of the corresponding fibers under
$(P,Q_1,\ldots,Q_k,W)\mapsto(\pi(Q_1),\ldots,\pi(Q_k))$,
by uniqueness of the lifts. They are covered by countably many
Lipschitz images of bounded parameter sets of the indicated
dimensions, by restricting smooth charts to compact coordinate
cubes. Theorem~\ref{thm:strata}, with empty exceptional set, bounds
$b_s(X)$ by the largest of $s$ and $(k+1)s$ plus the parameter
dimension for each nonempty family of $k$-tuples. Hence
\[
 b_s(X)\le
 \begin{cases}
 2s+d-2,&d=2,3,\\
 \max\{2s+d-2,3s+2d-8\},&d=4,5.
 \end{cases}
\]
Taking $s=1$ gives $b(X)\le d$. Together with \eqref{eq:cp-multi}
this proves the generic equality. The locus $b(X)=d$ is open.
Indeed a compact strict cover by $d$ pieces pulls back to a compact
cover of $C$ whose images still have diameter below $\sqrt2$ for
all nearby projections, by uniform continuity. Full measure implies
density.

\paragraph{Sharpness of the upper bound.}
For $d=2,3$ take any $d$-plane in the space of traceless Hermitian
matrices supported on a fixed complex two-plane. Their determinants
vanish, so the strengthened form of \eqref{eq:cp-multi} gives
$b(X)\ge d+1$. For $d=4,5$ take any $d$-plane in the traceless
real symmetric space. Projection onto $W$ first projects onto
that real space and then onto $W$. In particular $X$ contains
the projection of the real projector set. By Theorem~\ref{thm:realplane} this subset has the same diameter and requires $d+1$
parts. This completes the proof of Theorem~\ref{thm:all}.
\hfill$\square$

\paragraph{Linear contractions.}
The following observation applies to arbitrary compact sets.
Let $T$ be a linear contraction on a finite-dimensional Euclidean
domain, possibly with a different Euclidean target. Its subspace
of equality is
\[
 W=\{v:\|Tv\|=\|v\|\}=\ker(I-T^*T),
\]
where the second equality uses positive semidefiniteness.
If $Z$ is compact with positive diameter and
$\diam\pi_W(Z)=\diam Z$, then
\[
 \diam T(Z)=\diam Z,\qquad b(T(Z))=b(\pi_W(Z)).
\]
Indeed, for either image, a pair of original points retains the
original diameter exactly when it is a diameter pair of $Z$ with
difference in $W$. Pull any strict cover of either image back to
$Z$, take closures there and send the pieces to the other image.
The closures preserve the strict bounds in the first image by
continuity. In the second image the pieces are compact and contain
no diameter pair. This gives both inequalities and preserves any
prescribed covering multiplicity.

\begin{corollary}
For every linear contraction $T$ on $V$ with equality subspace $W$
of dimension $2\le d\le8$, the image $T(C)$ has diameter $\sqrt2$
and $b(T(C))=b(\pi_W(C))\le d+1$, with equality in the bound for
$6\le d\le8$.
\end{corollary}

\section{Arbitrary affine images of the complex projective plane}
\label{sec:affine-cp}

Keep $V,\mathcal P,C$ from Section~\ref{sec:cp}.
The following extension uses the upper bound in Theorem~\ref{thm:all}
on a subspace determined by the diameter after applying the map.

\begin{theorem}\label{thm:affine-cp}
Let $X$ be any affine image of $C$ of positive affine dimension $d$.
Then $b(X)\le d+1$, and this is sharp for every $1\le d\le8$.
If the linear part $T$ of the map satisfies
$\diam X<\sqrt2\,\|T\|_{\rm op}$, then also $b(X)\le6$.
\end{theorem}

\begin{proof}
Discard a translation and write $x(P)=T(P-I/3)$, $X=T(C)$.
Here $d=\operatorname{rank}T$ since $C$ affinely spans $V$.
Put
\[
 D=\diam X,\qquad \delta=D^2/2,\qquad
 F=\delta I_V-T^*T,\qquad K=\ker F.
\]
Every nonzero singular matrix in $V$ is a nonzero multiple of
$P-Q$ for orthogonal $P,Q\in\mathcal P$, by the spectral theorem.
Consequently
\begin{equation}\label{eq:singular-positive}
 \langle Z,FZ\rangle\ge0\qquad (Z\in V,\ \det Z=0).
\end{equation}
The operator $F$ itself may have a negative eigenvalue.

\paragraph{A scalar on each oriented diameter pair.}
Suppose $x=x(P)$ and $y=x(Q)$ are at distance $D$.
The functional $z\mapsto\langle x-y,z\rangle$ on $X$ attains
its maximum at $x$ and its minimum at $y$, by Cauchy--Schwarz
and the diameter bound. Thus $P,Q$ project onto a top and a bottom
eigenline of $A=T^*(x-y)$, respectively. The difference of the
two extreme eigenvalues is $D^2>0$, so $PQ=0$.
Writing $Z=P-Q$, we obtain
\begin{equation}\label{eq:pair-scalar}
 FZ=\lambda(x,y)(P+Q-2I/3),\qquad
 \lambda(x,y)=3\bigl(\delta-\lambda_{\max}(A)\bigr).
\end{equation}
Indeed $FZ=\delta Z-A$ is traceless and has the same eigenvalue
on the two lines. In particular $\lambda$ is continuous on oriented
diameter pairs, independent of the lifts and changes sign on reversal.

Suppose now that $x$ has two distinct neighbors $y=x(Q)$ and
$y'=x(Q')$. Use the same lift $P$ of $x$ for both. Pairing
\eqref{eq:pair-scalar} with $P-Q'$ and using self-adjointness
of $F$ gives
\[
 \lambda(x,y)(1-\tr(QQ'))=\lambda(x,y')(1-\tr(QQ')).
\]
The factor is positive. Subtracting the two vector equations gives
$F(Q-Q')=-\lambda(x,y)(Q-Q')$.
Since $Q-Q'$ is singular, \eqref{eq:singular-positive} yields
$\lambda(x,y)\le0$.

Let $E$ be the closure in $X$ of points with at least two neighbors.
The sign inequality holds for every edge starting in $E$.
Indeed, if such a point has just one neighbor, take a sequence
of points with at least two neighbors converging to it and choose
one neighbor of each. Any subsequential limit of the chosen neighbors
must be that unique neighbor, so continuity gives the inequality.
Reversal now forces $\lambda(x,y)=0$ for every diameter pair
in $E$. In particular
\begin{equation}\label{eq:branch-kernel}
 x(P),x(Q)\in E,\quad \|x(P)-x(Q)\|=D
 \quad\Longrightarrow\quad PQ=0,\quad P-Q\in K .
\end{equation}

\paragraph{Covering the closed subset.}
If $E$ contains no diameter pair then $b_D(E)\le1$.
Otherwise, let $W\subseteq K$ be any linear subspace containing
all the differences in \eqref{eq:branch-kernel}, for example $K$
itself. Then $\pi_W(C)$ has diameter $\sqrt2$.
Pull back a compact strict cover of this projection to $C$,
intersect with $T^{-1}(E)$ and apply $T$. The resulting compact
pieces cover $E$ and contain no diameter pair by
\eqref{eq:branch-kernel}. Thus Theorem~\ref{thm:all} yields
\[
 b_D(E)\le b(\pi_W(C))\le 1+\dim W\le1+d ,
\]
since $T^*T$ equals $\delta I_V$ on $K$ and $\delta>0$.
Theorem~\ref{thm:branch} proves $b(X)\le d+1$.
Sharpness follows from the orthogonal examples in
Theorem~\ref{thm:all}.

\paragraph{When the operator norm bound is strict.}
Suppose $D<\sqrt2\,\|T\|_{\rm op}$, so some $B\in V$ satisfies
$\langle B,FB\rangle<0$. We claim that
\[
 W_0=\{Z\in K:\det Z=0\}
\]
is a linear subspace. At a nonzero $Z\in W_0$ the determinant
hypersurface in $V$ is smooth. Indeed the derivative of the
determinant in the direction $H$ is a nonzero multiple of
$\tr(RH)$, where $R$ projects onto the kernel line of $Z$,
as is seen in an eigenbasis. By \eqref{eq:singular-positive}
the form $\langle H,FH\rangle$ is nonnegative on the tangent space.
To see this, substitute a smooth curve $Z+tH+O(t^2)$ on the
hypersurface and use $FZ=0$. Every element of $K$ is tangent,
since otherwise adding a multiple of that element to $B$ would
give a tangent vector with negative value. For any nonzero
$Z,Z'\in W_0$ the cubic $\det(sZ+tZ')$ therefore has both pure
coefficients and both mixed coefficients zero, by the derivatives
at $Z$ and $Z'$. This proves the claim.

Every all-singular linear subspace of $V$ has dimension at most
four. For a nonzero such subspace choose a unitary basis and scale
a member to $Z=\operatorname{diag}(1,-1,0)$. For every other member
$H$, the coefficients of $t$ and $t^2$ in $\det(Z+tH)$ show that
\[
 H=\begin{pmatrix}M&v\\v^*&0\end{pmatrix},\qquad
 \tr M=0,\qquad |v_1|=|v_2|.
\]
The image of $H\mapsto v$ has real dimension at most two, since
the first complex coordinate determines the second on this linear
image. Its kernel has dimension at most three. If a nonzero $v$
occurs, fix such an $H$. For any kernel member with top block $N$,
the identity
$\det\left(\begin{smallmatrix}M+tN&v\\v^*&0\end{smallmatrix}\right)
=v^*(M+tN)v=0$ gives $v^*Nv=0$. This is a nontrivial real
linear constraint on traceless Hermitian $N$ of order two,
so the kernel has dimension at most two in this case.

Taking $W=W_0$ above now gives $b_D(E)\le5$. Outside $E$ the degree
is at most one. The set of possible single neighbors lies in $X$,
which admits four parameters by the usual affine charts on
$\C P^2$, restricted to countably many compact cubes and composed
with $x$. Theorem~\ref{thm:strata} gives $b(X)\le6$.
\end{proof}

\begin{corollary}\label{cor:affine-cp-equality}
For $6\le d\le8$ an affine image as in Theorem~\ref{thm:affine-cp}
has $b(X)=d+1$ if and only if all nonzero singular values of $T$
are equal.
\end{corollary}
\begin{proof}
If $b(X)=d+1$ then $D=\sqrt2\,\|T\|_{\rm op}$.
Thus $T/\|T\|_{\rm op}$ is a contraction with equality space
$K$ as above, and a diameter pair gives a difference $P-Q\in K$
of orthogonal projectors. By the contraction argument of
Section~\ref{sec:cp} and Theorem~\ref{thm:all},
$d+1=b(\pi_K(C))\le\dim K+1$, forcing $\dim K=d$.
Conversely, if all nonzero singular values agree then $T$ is
orthogonal projection onto a $d$-plane followed by a similarity
onto its image, and Theorem~\ref{thm:all} gives equality.
\end{proof}

\section{Multiple covers of projector images}\label{sec:projector-multiple}

Recall that $b_s(Y)=b_{s,\diam Y}(Y)$ for a set of positive diameter.
For images of projectors there are two lower bounds. One counts
mutually orthogonal lines, and the other uses the dimension of the
subspace on which the map preserves lengths.

\begin{proposition}\label{prop:projector-multiple}
In the notation and under the hypotheses of
Proposition~\ref{prop:trace-general}, for every integer $s\ge1$,
\[
 b_s(Y)\ge\max\{ks,2s+m-1\}.
\]
If $T$ strictly shortens each nonzero vector in $W^\perp$, then
$b_s(Y)$ equals the corresponding number for orthogonal projection
onto $W$.
\end{proposition}
\begin{proof}
Start with $I/k$ and use the decomposition at fixed $H$-value in
Proposition~\ref{prop:trace-general}. Choose one projector $P$
in the decomposition and repeat with $(I-P)/(k-1)$. At each step
normalize the projection onto the remaining orthogonal complement.
Its $H$-value is still zero, and all terms of its decomposition
are supported on its range. This gives $k$ orthogonal rays with
projectors of zero $H$-value. Their images have all distances
$\sqrt2$, requiring $ks$ labels.

For the dimension bound we adapt the Borsuk--Ulam argument of
Hujter and L\'angi \cite[Theorem 4]{HL} to the spectral mixtures
in Section~\ref{sec:trace}. Suppose $n=2s+m-2$ labels suffice.
Assign each ray exactly $s$ distinct labels covering its image.
In the two mixtures at $A\in S^{m-1}\subset W$, let
$p_i^\pm(A)$ be the probabilities that a sampled ray carries label
$i$. These are continuous, interchange at antipodes and each
list sums to $s$. As the net radius tends to zero,
\[
 \sup_A p_i^+(A)p_i^-(A)\longrightarrow0 .
\]
Indeed, for independent draws the product is the probability of
sharing label $i$. On this event the squared distance deficit from
$2$ is bounded below by the uniform strict gap of the finite cover,
whereas its expectation tends uniformly to zero by the proof of
Proposition~\ref{prop:trace-general}.

For each net take a common zero of the first $m-1$ differences
$p_i^+-p_i^-$ by Borsuk--Ulam, with no conditions if $m=1$.
Pass to a subsequential limit of the two probability lists.
Each still sums to $s$, and their supports are disjoint.
The first $m-1$ entries agree and thus vanish in both lists.
The remaining $2s-1$ positions cannot accommodate two disjoint
lists of total mass $2s$ with entries at most one.
The last assertion follows from the contraction argument of
Section~\ref{sec:cp}.
\end{proof}

In particular, in Corollary~\ref{cor:complex-body} we have
\[
 b_s(C)=b_s(S)=b_s(K)\ge\max\{3s,2s+d-1\}.
\]
Indeed the closure of the points of $K$ with at least two diameter
neighbors lies in $C$. Apply Theorem~\ref{thm:branch} to $K$
and use the lower bound on $C$.

\begin{corollary}\label{cor:affine-cp-multiple}
In Theorem~\ref{thm:affine-cp}, suppose
$D=\diam X<\sqrt2\,\|T\|_{\rm op}$. With
$r=\dim W_0\le\min\{4,d-1\}$ as in its proof, we have
\[
 2s+\max\{0,r-1\}\le b_s(X)\le 2s+r.
\]
In particular $b_s(X)/s$ tends to two.
\end{corollary}
\begin{proof}
Use the notation of the proof of Theorem~\ref{thm:affine-cp},
translating $X$ so that $x(P)=T(P-I/3)$.
A diameter pair requires $2s$ labels. If $r\ge1$, each unit
$Z\in W_0$ has eigenvalues $1/\sqrt2,0,-1/\sqrt2$.
The continuous map $Z\mapsto x(Z^2+Z/\sqrt2)$ takes opposite
points of this sphere to a diameter pair, since the two projectors
differ by $\sqrt2 Z$. Pulling back a compact strict $s$-fold
cover gives a compact $s$-fold cover of $S^{r-1}$ with no antipodal
pair in a class. Such a cover requires at least $2s+r-1$ labels
by the distance-function argument of Section~\ref{sec:cp}, using
$r-1$ distances and omitting the determinant coordinate.

Let $U$ be the compact set of diameter endpoints in $X$.
By the argument following \eqref{eq:pair-scalar},
$\lambda(x,y)$ depends only on $x$ for $x\in U$ and $y$ a neighbor.
The resulting $\lambda(x)$ is continuous since projection from
the compact space of oriented diameter pairs onto $U$ is a quotient
map. Define
\[
 g(x(P))=\pi_{W_0}(P-I/3)=\delta^{-1}\pi_{W_0}T^*x(P).
\]
The identity follows from $T^*T=\delta I_V$ on $W_0$.
If $x(P),x(Q)$ are neighbors with $\lambda(x(P))\ne0$,
then \eqref{eq:pair-scalar} gives $P+Q-2I/3\perp W_0$.
If $\lambda(x(P))=0$ then $P-Q\in W_0$, so the two projections
under $g$ are at distance $\sqrt2$. They are antipodes since
$\|g(x)\|\le1/\sqrt2$ by the unit eigenvalue calculation above.
Thus $x\mapsto(\lambda(x),g(x))$ is nonzero throughout $U$ and
sends neighbors to opposite vectors. Normalize to obtain a continuous
map to $S^r$. Theorem~\ref{thm:branch} gives $2s+r$ labels on this
sphere, since each point has just one neighbor. Pull back the compact
classes to $U$, thicken slightly in $X$ while preserving strict
diameter, and add to every class the compact remainder outside
the open thickened sets. This remainder contains no diameter endpoint.

Finally, if $r=d$, then $T$ vanishes on $W_0^\perp$ by rank and
$T^*T=\delta I_V$ on $W_0$, contradicting the strict inequality.
Hence $r\le d-1$.
\end{proof}

The upper bound $2s+4$ occurs. For $q\in\mathbb C^3$ with
$\|q\|=1$, the affine projector image
\[
 q\longmapsto
 (2\overline q_1q_2,2\overline q_1q_3,2|q_1|^2-1)
 \in\mathbb C^2\times\R
\]
is the unit sphere $S^4$. Indeed the squared norm is one, and
the last coordinate fixes $|q_1|$, leaving every direction in the
first four coordinates available away from the poles. The last
coordinate alone has linear part of norm $2\sqrt{2/3}>\sqrt2$,
so $D=2<\sqrt2\,\|T\|_{\rm op}$. The same sphere bounds used
above give $b_s(S^4)=2s+4$.

\subsection{Convex hulls}
Every conclusion in this paper about the Borsuk number of a
compact projector image applies unchanged to any set between the
image and its convex hull. More generally, let $Z$ be compact of
diameter $D>0$ in Euclidean space. Its convex hull is compact,
with the same diameter. Every diameter endpoint of the hull is
extreme by the ball argument and therefore belongs to $Z$.
Take a compact strict cover of $Z$ and enlarge the pieces slightly
in the hull, retaining the strict bounds. These cover a neighborhood
of $Z$. The compact remainder outside the interior of their union
contains no diameter endpoint and can be added to every piece.
This proves the assertion by restriction. For multiple covers use
the interior of the set covered at least $s$ times instead.
In particular the results give partitions of the corresponding
images of positive semidefinite matrices of trace one, by spectral
decomposition.

\appendix
\section{Five parts in four dimensions at small and large circumradius}
\label{sec:radii}

The following computer-assisted result extends two ranges in
Xiang's Theorems 1.1 and 1.2 \cite{XiangRadii}. For large radii
we average the constraints before bounding their coefficients.
For small radii we use the topology of the tangent bundle of the
two-sphere to rule out a uniformly large set of bad phases.
Here and throughout this appendix all terminating decimals are exact.

\begin{theorem}\label{thm:radii}
Let $X\subset\R^4$ be bounded, with diameter $D>0$ and circumradius
$R$. Put $r=R^2/D^2$. Then $b(X)\le5$ in each of the following cases.
\begin{enumerate}
\item $r\ge0.36626$.
\item Four points of the closed convex hull of $X$ have squared
circumradius at least $0.36405D^2$.
\item $r\le0.3092204$.
\end{enumerate}
In the first two cases the pieces may each have squared diameter
at most $0.9999999D^2$.
\end{theorem}

The corresponding thresholds in \cite{XiangRadii} are $0.36635$,
$0.3641$ and $0.30922$. The four-point hypothesis concerns the
radius of the quadruple itself. The radius conditions alone leave
$0.3092204<r<0.36626$ untreated. Scale to $D=1$ and take the
closed convex hull, preserving both diameter and circumradius.
At the end, assign overlaps in a cover to the first piece containing
each point and restrict to the original set.

\subsection{Large radii and the four-point condition}

We use the contact reduction and the rational polytope test of
\cite[Sections 2--4]{XiangRadii}. We describe the changes to their
inputs and justify the extra inequalities.
In the horizontal three-space $\sum_{i=1}^4 x_i=0$ sort the
coordinates in decreasing order, permuting the four anchors along
with them. Let $P$ be projection onto this space in $\R^4$ and put
$X_j=P(e_1+\cdots+e_j)$, $z_j=x_j-x_{j+1}$ for $1\le j\le3$.
Then $x=\sum_j z_jX_j$. Write $t$ for the vertical coordinate,
$q=\|x\|^2+t^2$, and $B$ for the matrix of horizontal anchor
columns in Xiang's polar frame. For a rectangle
$[l,u]\times[a,b]$ in squared radius and face height,
the average of the four unit-ball constraints with weights $w_k$
uniform on the last $k$ indices gives
\[
 q+\sum_{j=1}^3 C_{kj}z_j+(a+b)t\le1-l+(b-a)L_t,
 \qquad C_{kj}\le-2X_j^{\mathsf T}Bw_k .
\]
Here $k=1,2,3$ and $L_t=0.61$ bounds $|t|$ when $a<b$.

\paragraph{Joint coefficient bounds.}
In the degree-six expansion of $\sqrt2 X_j^{\mathsf T}Bw_k$
in \cite[Section 3]{XiangRadii}, each nonconstant term uses an
ordered product from six independent draws. The distribution
depends on the six squared-distance deficits of the anchors.
Each draw is an edge matrix or zero. Conditional on the count
vector $c$ of the seven types, average over all orderings and
denote the nonconstant sum by $P_{kj}(c)$. Write
$U_{kj}=\max_c P_{kj}(c)$ and let $E_{kj}$ be the scalar tail
bound there. Before downward rounding the lower coefficient is
\[
 -\sqrt2\bigl(X_j^{\mathsf T}w_k+U_{kj}+E_{kj}\bigr).
\]
For $\xi\in\{1/10,1/4,1/2\}$ use the weights
$\xi w_1+(1-\xi)w_2$. Since both series use the same draws and
each term is affine in the weights, conditioning gives the bound
\[
 U_{\xi j}=\max_c\{\xi P_{1j}(c)+(1-\xi)P_{2j}(c)\}.
\]
Keep the weighted sum of the two tail bounds. Therefore to the
weighted sum of the two rounded coefficients we can add
\[
 10^{-7}\left\lfloor10^7(\sqrt2)_{\rm lo}
 \bigl(\xi U_{1j}+(1-\xi)U_{2j}-U_{\xi j}\bigr)\right\rfloor ,
\]
where $(\sqrt2)_{\rm lo}=10^{-10}\lfloor10^{10}\sqrt2\rfloor$.
The bracket is nonnegative by maximizing the two summands separately.
This proves validity of all three additional ball inequalities.

\paragraph{Four anchors.}
Let $S_*=0.36405$. Recenter at the minimum ball of the four
points in the second hypothesis. Its squared radius $S$ is in
$[S_*,3/8]$. Since $S>1/3$ all four are supporting contacts by
the variance inequality of \cite[Section 2]{XiangRadii}.
Their positive center weights are at least $1-3(1-2S_*)$,
and $3/8-S_*<(1-3(1-2S_*))^2$. Thus the sum of the six deficits
is below one as required in the four-anchor reduction.
The center-weighted ball inequalities give $q\le1-S$.
The vertical range has length at most one, so orient the vertical
axis to give $t\ge-1/2$. Use $(l,u,a,b)=(S_*,3/8,0,0)$,
the six averaged inequalities, and neither the fifth-contact
constraint nor $q\le u$. Use the score coefficients
\[
 \theta=(0.45379091,0.44534610,0.24497089,0.00350339).
\]
The central class satisfies $t\ge\sum_{j=1}^3\theta_jz_j+\theta_4$.
For the reverse inequality use the original index of a largest
horizontal coordinate, allowing ties for the check.

\paragraph{Five contacts.}
For $r\ge0.36635$ the diameter bound $0.999983828$ in
\cite[Theorem 1.1]{XiangRadii} suffices. On $[0.36626,0.36635]$
a minimal system of supporting contacts has four or five members,
since for $k$ contacts the variance inequality gives $2r\le1-1/k$.
Four give the preceding case. For five choose the face opposite a
contact of least weight $\mu$. The face argument in
\cite[Section 2]{XiangRadii} still applies, since the convex quadratic
\[
 (1-2\mu)(3/8-0.36626)+3\mu^2/8
\]
is below $2/75$ at $\mu=0,1/5$. Thus the face has squared minimum
radius $r-h^2$, where $h$ is the distance from the center to its
affine span and $16h^2\le r$. If $h\le0.047$ then
$r-h^2\ge0.364051>S_*$. Heights $h\ge0.152$ are impossible.

For the intervening heights take rows $0$ through $51$ of Xiang's
large-radius table, starting the numbering at zero. Replace the
radius interval throughout by $[0.36626,0.36635]$. Bisect the
height intervals in rows $0,1,19,26,41$ and use the score of row
$4$ also in rows $2,3$. Keep all other scores. Here the constraints
include the fifth ball and $q\le u$ as in \cite[Section 3]{XiangRadii}.

The initial box is $0\le z_j\le1$, $|t|\le1$, with $t\ge-1/2$
for four anchors. Indeed $q\le1-S_*<3/4$ in both cases and the
nonnegative inner products of the $X_j$ give
$\|x\|^2\ge z_j^2\|X_j\|^2\ge3z_j^2/4$.

The rational verification in \code{tools/d4/verify.py} checks the
scalar preconditions and coverage by these 57 closed rectangles.
For each rectangle and for the separate four-anchor test, it bounds
the two closed score regions by rational polytopes using supporting
planes of the convex quadratic constraints. Rearrangement bounds the
squared distance by reversing the sorted coordinates of one point,
except that a common largest coordinate stays matched in a peripheral
class. Each resulting bound is convex in either argument with the
other fixed. The check enumerates the vertices, tests completeness
and verifies a bound below $0.9999999$ on every vertex pair, including
the diagonal. This proves the first two assertions.

\subsection{Small radii and three phases}

Use the three-phase method of Pullagurla \cite{PullRadii} in the
form of \cite[Sections 5--6]{XiangRadii}. Translate the circumcenter
to the origin and use $r_0=0.3092204$ as the squared radius of the
enclosing ball. The five closed cones of a regular unit simplex
consist of the points maximizing inner product with a specified
vertex among the five. Each is generated by the negatives of
the other four vertices. A bad orientation has a diameter pair
in one cone. Xiang's localization labels such a pair by the cone
and a division of its four generators into two unordered pairs.
There are fifteen labels.

\paragraph{Endpoint coordinates.}
For clarity we specify the data passed to the numerical tests.
Set $M=1/(2r_0)-1$. In a frame adapted to the label, the first
two axes span the plane of the two pair bisectors. The two endpoint
types have the form $tU$ and $tV$ with separate parameters, where
\[
\begin{aligned}
 W&=9-30s+30s^2+15d^2+15f^2,\qquad
 \nu^2=((2-5s)^2+15f^2)/W,\\
 U&=(C,Z,P_1,P_2)=(3-5s,\sqrt5\,s,\sqrt{15}\,d,\sqrt{15}\,f)/\sqrt W,\\
 V&=\mathcal JU=((-2C+\sqrt5 Z)/3,(\sqrt5 C+2Z)/3,-P_2,-P_1).
\end{aligned}
\]
An endpoint is admissible if
\[
 0\le s\le1/10,\quad |d|\le(1-s)/3,\quad |f|\le s,\quad
 \nu\ge M,\quad 0\le t\le\sqrt{r_0},\quad
 t^2+r_0+2t\sqrt{r_0}\,\nu\ge1 .
\]
Here $\nu$ is nonnegative. The localization proof of
\cite[Section 5]{XiangRadii} applies at $r_0$ because
$M^2>3/8$, $3M/2>0.92$, and
$4-20s+40s^2-M^2(9-30s+45s^2)$ is convex and negative at
$s=1/10,1/4$. These are the numerical conditions for the two
leading pairs to exist and be disjoint.

Write $R_q$ for rotation by $q$ in the first two axes, fixing
the other two. For independently admissible $x=tU$ and $y=t'V'$
put $F_{xy}(q)=\|x-R_q y\|^2$. The following finite tests use
\[
 h_*=0.139642,\qquad \beta_*=0.112011,\qquad
 \delta_*=0.027631,\qquad h_*=\beta_*+\delta_* .
\]
\begin{enumerate}
\item $F_{xy}(q)>1$ for $0.175\le q\le1.5$.
\item $F_{xy}(q)>1.059$ for $0.45\le q\le1.42$.
\item For four admissible endpoints $x_1,y_3,x_2,y_2$ of alternating
types with $d_1\ge |d_3|$ and $\|x_2-y_2\|\ge1$, at least one of
$F_{x_1y_3}(h_*)$, $F_{x_2y_3}(\delta_*)$,
$F_{x_1y_2}(\beta_*)$ exceeds one.
\end{enumerate}

\paragraph{Checking the changes of parameters.}
Set $k(q)=(2\cos q+\sqrt5\sin q)/3$, $l=k'$. Direct expansion gives
\[
 -\langle U,R_q V'\rangle
 =k(CC'-ZZ')-l(CZ'+ZC')+P_1P_2'+P_2P_1'.
\]
For the first two tests take absolute values of $d,f,d',f'$ and
bound the last two products below by $-|P_1P_2'|-|P_2P_1'|$.
Admissibility and the other terms are unchanged by the sign choices.
For the first test we use Xiang's interval calculation at the new
radius. For the second use $k\ge0.9$, $l\le0.43$ on $[0.45,0.8]$
and $k\ge0.836$, $l\le0.042$ on $[0.8,1.42]$. Indeed $k>0$,
$k''=-k$ and $l$ decreases. The endpoint bounds follow by alternating
Taylor estimates through powers ten and eleven for cosine and sine,
using $2.23606<\sqrt5<2.23607$. These one-sided bounds suffice
since $C\ge3\nu/2>0.92$ and $0\le Z\le0.09$ by
$\sqrt W\ge3-5s$. Also $\nu\le2/3$ and $t\ge0.53$ since
$0.53^2+0.31+2(0.53)(0.557)(2/3)<1$.

The function $F_{xy}$ increases on $[0,0.175]$. On $[0,0.14]$
we have $l\ge0.64$ and
\[
 F'_{xy}=2tt'\{l(CC'-ZZ')+k(CZ'+ZC')\}
 \ge2(0.53)^2(0.64)(0.92^2-0.09^2)>0.30.
\]
If the three cross distances in the third test were at most one,
then at the original angles their squared values would be at most
$1-e_i$, respectively, where
\[
 (h_0,\delta,\beta)=(0.13962,0.02762,0.112),\qquad
 (e_1,e_2,e_3)=10^{-8}(660,330,330).
\]

We keep the old trigonometric data in the subdivision certificate
of \cite[Section 6]{XiangRadii}. A distance leaf now tests
$F_{x_1y_3}(0.13962)>1-e_1$, bisecting endpoint boxes if necessary.
At a quadratic leaf let $G_i$ for $i\le3$ be one minus the respective
squared cross distances at the old angles, and
$G_4=\|x_2-y_2\|^2-1$. With the stored nonnegative multipliers
$\lambda_i$, the supposed configuration would give
\[
 G_4+\sum_{i=1}^3\lambda_iG_i\ge\sum_{i=1}^3\lambda_i e_i.
\]
The same positive semidefinite certificate bounds the left side
above by a constant plus four separate quadratic functions of the
endpoints, including the trigonometric error allowance. The verifier
distributes the new allowance among the four maxima, rounds increments
down, rechecks each bound and tests that their sum with the constant
is strictly below the right side.

The script \code{tools/d4small/verify.py} removes 31 infeasibility
leaves and their parent splits, testing the surviving siblings on the
full parent boxes. It moves two splits of $d_1$ from $0.0445897$
to $0.0447000$. The check starts at the root and uses integer
arithmetic throughout. There are 1,653 leaves in the first test,
311 and 46,399 on the two subintervals of the second, and 178,555
tree nodes with 29,560,414 three-dimensional leaves in the third.

\paragraph{Bad phases on tangent circles.}
Fix a label and the fourth axis of its frame. In the orthogonal
three-space let the third axis $p$ vary on $S^2$. The first axis
lies on the unit tangent circle at $p$ and orientation fixes the
second. Let $E_p$ consist of the phases on this circle for which
an admissible pair at distance one belongs, in the given frame,
to the compact set under consideration. This enlarges the bad set.
The incidence set of such frames is compact by projection from
the compact frame and endpoint data.

Two phases in $E_p$ cannot have circular separation in $[0.175,1.5]$.
Indeed, compare the first-type endpoint of the earlier phase to the second-type
endpoint of the later phase along the shorter arc. Thus separation
below $0.175$ is an equivalence relation, since $2(0.175)<1.5$.
Each class is compact and lies on an arc of span less than $0.175$,
as seen by lifting about any member and comparing the extremes.
Gaps between successive classes exceed $1.5$.

Each class has measure at most $h_*$ in radians. To see this, put
its extremes at $0,H$ and suppose $H>h_*$. Choose the first-type
endpoint $x_1$ at zero and second-type endpoint $R_H y_3$ at $H$.
We may arrange $d_1\ge|d_3|$ by reflecting with $\mathcal J R_{-H}$
if necessary to exchange the extremes and types, then simultaneously
negating the last two coordinates if needed. This uses
$\mathcal J R_q\mathcal J=R_{-q}$. Apply each isometry to the
entire configuration. The reflection takes an intermediate phase
$m$ to $H-m$ and preserves arc length. In the resulting coordinates a phase
$m\in[\beta_*,H-\delta_*]$ in the class would give endpoints
$R_m x_2,R_m y_2$ at distance one. The three cross distances at
angles $H,H-m,m$ are at most one, so monotonicity contradicts
the third test. The class measure is at most
$\beta_*+\delta_*=h_*$. There are at most four classes, and
four leave total measure at most $2\pi-6$. Hence $|E_p|\le3h_*$.

\paragraph{Matching nearby triples.}
Call $p$ high when $|E_p|>0.365$. A high circle has exactly three
classes, each of measure greater than $0.365-2h_*$, with each gap
shorter than $2\pi-3-0.365$. Suppose two high points lie within
spherical distance $0.06$ of the same point $p$. Transport their
frames to $p$ by shortest rotations. No two phases, one from each
transported set, can have circular separation in $[0.45,1.42]$.
Indeed, compare endpoints of opposite types in the order of the
shorter arc. Their original squared distance was at most one.
The two rotations can be applied successively with total angle
at most $0.12$. While the squared distance is at least one, the
absolute derivative per unit angle is bounded by
\[
 2\sqrt{\|x\|^2\|y\|^2-(x\cdot y)^2}
 \le 2\sqrt{r_0^2-(1/2-r_0)^2}=\sqrt{4r_0-1}<0.49 .
\]
Here the moving endpoint has perpendicular velocity of norm at most
its own norm. The final squared distance is at most
$1+0.12(0.49)<1.059$, contradicting the second test.

Every class in the first transported set has a point within $0.45$
of the second set. Otherwise the whole class lies in one gap of
the second set with clearance exceeding $1.42$ on each side, since
its span is less than $0.175$. This contradicts
\[
 2(1.42)+0.365-2h_*>2\pi-3-0.365 .
\]
A matched pair of classes has every cross separation below $0.45$
by the forbidden interval and $0.45+2(0.175)<1.42$.
Two classes cannot match the same one since $2(0.45)+0.175<1.5$.
This gives a bijection.

\paragraph{A cap without high points.}
If the open caps of radius $0.06$ about high points covered $S^2$,
take a finite subcover. Choose a unit tangent vector in each of the
three classes at each center and transport the triple continuously
over its cap by shortest rotation. View each oriented tangent plane
as a complex line. The tensor product of the three vectors is a
local unit section of its third tensor power. In an oriented
orthonormal frame its coordinate is the product of the three complex
coordinates. On overlaps the products differ in argument by at most
$3(0.45)<\pi/2$ by the bijection. Weight each section by the
positive part of $0.06$ minus distance from its center and extend
by zero. Their sum is continuous and has positive real inner product
with any active unit section, hence never vanishes.

This is impossible. In complex stereographic charts related by
$w=1/z$, tangent coordinates transform by $-1/z^2$. On the equator
the third tensor power has transition $-1/z^6$. Each nonvanishing
coordinate function would extend without zeros across its disk
and have winding number zero, whereas their ratio has winding number
of absolute value six.

There is therefore an open cap of radius $0.06$ containing no high
point. Its area fraction is $(1-\cos(0.06))/2>0.000899$.
The average length of the compact phase sets satisfies
\[
 \operatorname{avg}_p |E_p|
 \le(1-0.000899)3h_*+0.000899(0.365)
 =0.418877520526<2\pi/15 .
\]
This holds for every fixed fourth axis. Haar averaging over frames
and the union bound over the fifteen labels give an orientation
with no bad label. Each of the five closed cones then meets the
compact set in a set of diameter strictly below one. This proves
the last assertion of Theorem~\ref{thm:radii}.

\paragraph{Why the measure estimate matters.}
For $0.3<r<1/3$ put $c=\sqrt{1-1/(4r)}$. In the bisector plane
of one cone choose orthonormal $a,b$ with $a$ pointing to its
simplex vertex. The two opposite pair bisectors are
$a/\sqrt6\pm\sqrt{5/6}\,b$. Consider the triangle
\[
 x,y=\sqrt r(ca\pm\sqrt{1-c^2}\,b),\qquad z=-\sqrt r\,a .
\]
It contains zero, so its circumradius is $\sqrt r$. We have
$\|x-y\|=1$ and $\|x-z\|^2=\|y-z\|^2=2r(1+c)<1$.
Since $c>1/\sqrt6$, both $x$ and $y$ are positive combinations
of $a$ and their respective bisectors, strictly inside the same
cone. An open set of orientations thus fails for this fixed triangle.

\clearpage
\section{Numerical inputs for the chord bounds}\label{sec:inputs}
The radius column is $10^8r$. Write $A,B$ for the integer multipliers
of $g(M)/10^6$ defining $\alpha,R$ in Section~\ref{sec:check}.
For ordinary partitions use $N$ and the radius in
Table~\ref{tab:bounds}. Dimensions $40,50,62$ require no multipliers.
For the limiting column use $r=0$ and the last two entries below.
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
$d$&$A$&$B$&$A$ (limit)&$B$ (limit)\\
\midrule
14&397057&862273&362404&813971\\
15&397492&867500&365738&819548\\
16&399470&874444&369239&825294\\
17&401481&880838&372700&830851\\
18&404111&887718&376295&836563\\
19&406783&894270&379918&842270\\
20&409443&900492&383425&847727\\
21&412037&906347&387461&854103\\
22&415542&913430&390839&859279\\
23&417962&918591&394865&865595\\
24&421407&925256&398024&870403\\
25&424823&931756&&\\
26&428182&938053&&\\
27&431455&944115&&\\
28&434619&949934&&\\
29&437648&955440&&\\
30&442409&963799&&\\
31&445216&968823&&\\
\bottomrule
\end{tabular}
\end{center}
The next five blocks give the remaining inputs for
Table~\ref{tab:apps}. The last column counts individual directions
for multiple covers and antipodal pairs for illumination.
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
\multicolumn{5}{c}{Two-fold covers}\\
$d$&$10^8r$&$A$&$B$&Trials\\
\midrule
14&1713936&392621&855232&1766\\
15&1579097&394798&862916&2371\\
16&1429773&396430&868919&3160\\
17&1356772&399269&876549&4182\\
18&1264979&402081&883561&5504\\
19&1183324&404915&890261&7208\\
20&1110593&407719&896611&9396\\
21&1045175&410439&902587&12199\\
22&986979&414069&909843&15776\\
23&933472&416589&915117&20344\\
24&884763&420116&921896&26157\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}{rrrrr}
\toprule
\multicolumn{5}{c}{Three-fold covers}\\
$d$&$10^8r$&$A$&$B$&Trials\\
\midrule
14&1579359&390129&851391&1948\\
15&1460554&392544&859162&2600\\
16&1359804&395067&866490&3442\\
17&1267170&397477&873130&4536\\
18&1184887&400437&880254&5947\\
19&1111493&403400&887048&7759\\
20&1045513&406312&893492&10082\\
21&986128&409132&899553&13051\\
22&932414&412454&906264&16838\\
23&883629&415430&912220&21658\\
24&839123&419027&919083&27781\\
\bottomrule
\end{tabular}\par\medskip
\begin{tabular}{rrrrr}
\toprule
\multicolumn{5}{c}{Ten-fold covers}\\
$d$&$10^8r$&$A$&$B$&Trials\\
\midrule
14&1162115&382566&840242&2909\\
15&1087324&385187&847345&3812\\
16&1020176&388089&854481&4970\\
17&960370&391448&862019&6451\\
18&906432&394180&868220&8339\\
19&857603&397415&875015&10743\\
20&813203&401220&882565&13795\\
21&772809&404473&889016&17664\\
22&735887&407426&894845&22561\\
23&701953&411256&902011&28747\\
24&671114&415064&909057&36552\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}{rrrrr}
\toprule
\multicolumn{5}{c}{100-fold covers}\\
$d$&$10^8r$&$A$&$B$&Trials\\
\midrule
14&492984&370616&823977&10611\\
15&468697&374125&831009&13458\\
16&446667&377541&837608&17021\\
17&426528&380815&843759&21475\\
18&408434&384493&850483&27031\\
19&391495&388091&856942&33964\\
20&375893&391863&863613&42601\\
21&361476&394920&868961&53351\\
22&348115&399012&876042&66720\\
23&335707&402057&881277&83332\\
24&324150&405978&887976&103959\\
\bottomrule
\end{tabular}\par\medskip
\begin{tabular}{rrrrr}
\toprule
\multicolumn{5}{c}{Illumination}\\
$d$&$10^8r$&$A$&$B$&Trials\\
\midrule
14&2149562&393167&798526&1369\\
15&1960054&394333&806091&1856\\
16&1797864&396206&813818&2493\\
17&1657707&398291&821140&3325\\
18&1535559&400094&827441&4404\\
19&1428306&402764&834616&5801\\
20&1333499&405019&840741&7603\\
21&1249189&408157&847956&9920\\
22&1173802&410326&853360&12890\\
23&1106060&413471&860097&16690\\
24&1044910&416612&866655&21540\\
\bottomrule
\end{tabular}\par\medskip
\end{center}

\section*{Verification and provenance}
\addcontentsline{toc}{section}{Verification and provenance}
The Lean development accompanying this article proves
Theorem~\ref{thm:axis} and Theorem~\ref{thm:main} for all the stated
dimensions. It imports Chen's formal proof of
Proposition~\ref{prop:chen} \cite{ChenLean}. The main declaration
\code{BorsukParity.borsuk_parity} uses $k=d-3$. For any bounded set of
positive diameter in Euclidean space of dimension $k+3$, with $k\ge6$,
it gives pairwise disjoint sets with the required union and strict
diameter bounds. Empty parts are allowed. The axiom check reports only
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The Lean file \code{BorsukParity/Middle.lean} also checks the two
distance inequalities for the middle of three chords and the
uniqueness conclusion in Section~\ref{sec:drop}.

The remaining theorems are not formalized. Python checks the
generator products in Section~\ref{sec:omit}, the arithmetic of all
three tables and the graph enumeration in Theorem~\ref{thm:four}.
The projector results need no computation. A symbolic check of the
matrix example in Section~\ref{sec:drop} is included. The two radius
tests in Appendix~\ref{sec:radii} use exact certificates, with the
small-radius check also requiring a C compiler.
The files and instructions are at
\url{https://github.com/sashakolpakov/borsuk-parity}.

OpenAI Codex was used for finding the constructions, developing and
checking proofs, preparing the Lean code and writing the manuscript.
This work is distributed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.

\phantomsection

\end{document}